\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{iftex}
\ifPDFTeX\usepackage[utf8]{inputenc}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{booktabs,array,longtable,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,
  bookmarksnumbered=true,pdflang={en},
  pdftitle={Frobenius defects, square classes and supercongruences for Cooper's Apery-like sequences},
  pdfauthor={Santiago Pineda Montoya},pdfkeywords={Apery-like sequences, Laurent periods, supercongruences, modular parametrizations, digit laws}]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}

\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\Cart}{\mathcal C}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\eps}{\varepsilon}
\newcommand{\wt}{\operatorname{wt}}
\theoremstyle{definition}

\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\begin{document}

\title[Frobenius defects of Cooper's sequences]{Frobenius defects, square classes and\\ supercongruences for Cooper's Ap\'ery-like sequences}
\author{Santiago Pineda Montoya}
\address{Independent Researcher, Medell\'in, Colombia}
\date{December 27, 2026}
\begin{abstract}
We prove Cooper's Conjectures~11.1--11.6 for Ap\'ery-like
sequences at levels $11$, $14$, $15$ and $24$. At level $11$ we prove that
$T(pn)\equiv T(n)\pmod{p^2}$ for every $n\ge1$ if and only if
$T(p)\equiv4\pmod{p^2}$. For odd primes we compute the first
possible nonzero digit of the Frobenius defect at every height
for integral Laurent polynomials whose Newton polytopes have
only vertices with coefficient one as nonzero lattice points.
We determine the asymptotic constants in Cooper's Table~8,
and compute the square classes and Galois groups for the six
sporadic pairs and nine modular cases studied by Caruso,
F\"urnsinn, Vargas-Montoya and Zudilin, at the indicated primes.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
{\small\tableofcontents}

\section{Introduction}\label{intro}

Multiplying the index of an Ap\'ery-like sequence by a prime often preserves its value modulo that prime. At level~$11$, passing from $p$ to $p^2$ leads to two different questions. Which primes work for \emph{every} index? For a prime that fails this test, how often is the congruence still true? Cooper's data \cite[Section~11.1, Tables~7 and~9]{Cooper} exhibit both behaviours. Among the primes below $10^4$ he singled out $2,59,5581$. For $p=7$ and $p=11$, he found respectively $750$ and $875$ successes among the first $1000$ indices. We will see why the latter two proportions both tend to one.

\subsection{The sequence and its Frobenius defect}
Write $T=T_{11}$ for the sequence of \cite[Table~7]{Cooper}. Set $T(0)=1$ and $T(k)=0$ for $k<0$. For $n\ge0$ the defining recurrence is
\begin{equation}\label{rec}
\begin{aligned}
(n+1)^3T(n+1)={}&2(2n+1)(5n^2+5n+2)T(n)\\
 &-8n(7n^2+1)T(n-1)\\
 &+22n(2n-1)(n-1)T(n-2).
\end{aligned}
\end{equation}
The first terms are
\[
 1,\quad 4,\quad 28,\quad 268,\quad 3004,\quad 36784,\quad 476476.
\]
For example, $8T(2)=72T(1)-64T(0)=224$. The recurrence determines $T(n)$ uniquely over $\mathbb Q$, since the coefficient of $T(n+1)$ is nonzero. Its integrality will also follow from Proposition~\ref{ct} below.

For a prime $p$ put $\Delta_p(n)=T(pn)-T(n)$. We call this the \emph{Frobenius defect} at $p$. The first nontrivial digit of $\Delta_p(n)$ depends on one number associated with $p$.

\begin{introtheorem}[The first-order formula]\label{main1}
For every prime $p$ and every integer $n\ge1$,
\begin{equation}\label{first}
 \Delta_p(n)\equiv nT(n-1)\bigl(T(p)-4\bigr)\pmod{p^2}.
\end{equation}
In particular,
\begin{equation}\label{test}
 \bigl(\Delta_p(n)\equiv0\pmod{p^2}\ \text{for every }n\ge1\bigr)
 \quad\Longleftrightarrow\quad
 T(p)\equiv4\pmod{p^2}.
\end{equation}
The primes $2,59,5581$ satisfy \eqref{test}. They are the only such primes up to $2\,000\,000$.
\end{introtheorem}

The equivalence reduces infinitely many indices to the single test $n=1$. The stated upper limit applies only to the numerical enumeration. Whether there are further primes remains open here. With $p=2$ the modulus in \eqref{first} is $4$. The next result determines four additional binary digits.

\begin{introtheorem}[The binary defect]\label{main2}
For every $n\ge0$ we have
\begin{equation}\label{binary}
 \Delta_2(n)\equiv
 \begin{cases}
 24 & n=1,\\
 48 & n=3,\\
 32 & n=1+2^k,\quad k=0\ \text{or}\ k\ge2,\\
 32 & n=1+3\cdot2^k,\quad k\ge1,\\
 0 & \text{otherwise}
 \end{cases}
 \pmod{64}.
\end{equation}
\end{introtheorem}

Thus $8$ divides every $\Delta_2(n)$. In the four nonzero cases the $2$-adic valuations are respectively $3,4,5,5$, since adding a multiple of $64$ cannot change a valuation smaller than $6$. Cooper's Conjecture~11.1 lists $1$, $1+2^{j-1}$ and $1+3\cdot2^j$ for $j\ge1$ as possible exceptions modulo $64$. Theorems~\ref{main1} and~\ref{main2} prove both parts of the conjecture, and \eqref{binary} shows that every listed exception occurs. The special index $3=1+2$ accounts for the gap at $k=1$ in the third line.

For $L\ge1$ exactly $2L-1$ integers in $1\le n<2^L$ are exceptional. Indeed, for $L\ge2$ there is the singleton $1$, followed by $L$ choices of $1+2^k$ with $0\le k<L$ and $L-2$ choices of $1+3\cdot2^k$ with $1\le k\le L-2$. The two families are disjoint because the odd part of $n-1$ is $1$ in the first and $3$ in the second. For $L=1$ the only index is $1$.

\begin{introcorollary}[Cooper's Conjecture~11.2]\label{main3}
For every integer $n\ge1$,
\begin{align}
 T(3n)&\equiv T(n)+3n\pmod9,\label{three}\\
 T(5n)&\equiv T(n)\pmod{25}\quad\Longleftrightarrow\quad 5\mid n.
 \label{five}
\end{align}
\end{introcorollary}

\subsection{Other levels, higher powers and asymptotics}
For $g$ an integral Laurent polynomial put $B_n=\CT g^n$, where
$\CT$ denotes the constant coefficient in all variables. The following
consequence of Theorem~\ref{thm:height} explains how much of the
level-$11$ calculation depends on the special period.
\begin{introtheorem}[Uniform formula for odd primes]\label{intro:all}
Suppose that each nonzero lattice point of the Newton polytope of $g$
is a vertex and has coefficient one. For every odd prime $p$,
integer $s\ge0$ and $m\ge1$ prime to $p$,
\[
 B_{p^{s+1}m}-B_{p^sm}
 \equiv p^sm(B_p-B_1) B_{p-1}^{s} B_{m-1}\pmod{p^{s+2}} .
\]
This holds in particular for every rational sequence in Cooper's
Table~7.
\end{introtheorem}
Here and below the table and conjecture numbers refer to \cite{Cooper}.
Height $s=0$ suffices to verify the primes listed in
Conjectures~11.1, 11.4 and 11.6. Theorem~\ref{thm:height} includes the
binary correction and a version for arbitrary integral Laurent
polynomials. Theorem~\ref{thm:finite} treats a different parameter,
the precision $p^h$ at which the defect is tested.

Section~\ref{sec:113} uses the weight-one series whose square generates
$T_{11}$. Theorem~\ref{th:113} addresses Conjecture~11.3
and its level-$7$ counterpart. Theorems~\ref{th:ramseven}
and~\ref{th:rameleven} give the ramified congruences. In level eleven the
first step has a nonzero defect modulo $121$, and the stronger divisibility
starts at the second height.
Theorem~\ref{th:converse} proves the
converses and settles Conjectures~9.2 and~9.3 of O'Brien \cite{OB}, restated in her final chapter.
At split primes, Theorem~\ref{th:translate} gives a unique lift
modulo $p^2$ of every translation class modulo $p$ for which one
extra digit is gained at every height, also at level twenty-three.
The level-eleven part of Theorem~\ref{th:converse} and Corollary~\ref{cor:BTY23} prove the observation
of Beukers, Tsai and Ye \cite[Remark~1.4(1)]{BTY} for all three of their
weight-one sequences. The sufficient conditions for the Lucas property
are already in \cite[Corollary~1.1]{BTY}.
For O'Brien's weight-one coefficients, Theorem~\ref{th:fixedOB}
pulls back a cubic period and gives an integral binomial expression
with six unbounded indices. We also introduce a formal parameter
in the Clausen identity. These two constructions address
Questions~10.1 and~10.3 of \cite{OB}, respectively.
At level seven, Theorem~\ref{th:obrien} proves the remaining $p=3$
case of the weight-two congruence in \cite[(11.3)]{Cooper}, proved for
$p\ge5$ by Osburn, Sahu and Straub \cite[Theorem~1.2]{OSS}.
Proposition~\ref{prop:models} gives the two period models used in
Theorems~\ref{thm:14} and~\ref{thm:15} for Conjectures~11.4 and~11.5.
Both the rational shifts and the quadratic shifts are included.
The level-$24$ period gives Conjecture~11.6 in Theorem~\ref{th:level24}.
Theorem~\ref{th:table8} gives the growth rates, leading constants
and first relative corrections for all ten rows of Table~7.
Theorem~\ref{th:aq7} establishes O'Brien's asymptotic expansion
in Conjecture~8.1 and gives a gamma product for the constant in
Question~10.2 of \cite{OB}.

Theorem~\ref{th:recdescent} addresses the normalized triples of \cite[Table~1]{CFVZ} together
with their Galois groups, specifying the formulas and normalizations
used in our comparison. Theorem~\ref{th:cfvz} establishes the nine square-class patterns
of \cite[Table~2]{CFVZ}. Its general form, Theorem~\ref{th:project},
uses the character of an Eisenstein series under the group of
Atkin--Lehner involutions. At level eighteen a degree calculation
resolves a remaining ambiguity after passage to a quadratic field.
Theorem~\ref{th:galtwo} bounds the Kummer index by two
via the divisor of the Hasse invariant, including the cases
where the quotient of the two period series is rational but
need not be a polynomial.

\subsection{Previous work and scope}
Four earlier Lucas conjectures in the four-term recurrence paper
\cite[Conjectures~5.1, 7.3, 8.3 and 9.1]{Cooper} were proved
together by Beukers, Tsai and Ye \cite[Theorem~1.2]{BTY}.
We recover them by Laurent extraction at levels eleven, fourteen,
fifteen and twenty-four. The label 5.1 here concerns the Lucas
property of $T_{11}$. The separate Conjecture~5.1 of the 2012
article \cite{Cooper12} concerns two other sequences at levels seven
and eighteen. The computational note of \texttt{rbajaj5} \cite[Section~2, equations (6), (7), (10) and (11a)]{Bajaj} proposed the first-order formula for odd primes, the one-index criterion and the three branches of a ternary rule. It explained how the first formula would imply \eqref{three} and \eqref{five} and reduced it, given a Laurent model, to a constant-term pairing. We evaluate that pairing by determining every lattice point of the Newton polytope. Our proof of \eqref{first} includes $p=2$ and $p=11$. The ternary rule follows from a two-digit identity valid at every prime.

The Laurent polynomial we use at level~11 is a model for the Fano threefold $V_{22}$. It occurs in Przyjalkowski \cite[Theorem~3.1]{Przy} and, after permutation of the variables, in Fei \cite[Table~1]{Fei}. Campbell \cite[equation (6) and Lemma~1]{Campbell} identified its period coefficients with $T(n)$ and obtained a double binomial sum. We supply an alternative algebraic certificate of the period identity that can be verified solely by multiplication of Laurent polynomials.

For levels $14$ and $15$ the third-order period equations also
occur in Fei's Table~1 \cite{Fei}, in the rows $V_{28}$ and $V_{30}$.
In the notation of equation (1.1) there, the entries
$(6,47,28,2,4)$ and $(14,-29,60,6,-4)$ correspond to
$(2a,c,2e,2b,d)$ in \eqref{eq:recmodel}. Our choices of Laurent
polynomials make the ten nonzero lattice points at each level
extreme, with coefficient one. We verify the recurrences directly.

\subsection{Plan of the proofs}
Section~\ref{laurent} gives the certificate and the lattice-point calculation. The latter makes the Cartier extraction of $f^p-f(X^p)$ a constant. This is the entire geometric input to the proof of Theorem~\ref{main1} in Section~\ref{cartier}. Section~\ref{indices} counts the indices of failure and proves Corollary~\ref{main3}. Section~\ref{ternaria} retains one more digit of the index and derives the full ternary formula.

For Theorem~\ref{main2} we need finer information than the first-order formula provides. Section~\ref{blocks} proves the required case of the digit-block decomposition of Mellit and Vlasenko \cite{MV}. Its divisibility estimate shows why the $64$ terms from $T(0)$ to $T(63)$ determine a congruence for all indices. Section~\ref{clasificacion} shows that only three initial blocks survive the subtraction defining $\Delta_2$. Appendix~\ref{automata} gives a second proof using Cartier operators, following the congruence schemes of Rowland and Zeilberger \cite{RZ} and Straub \cite{Straub}. Appendix~\ref{sec:c51} applies the block method at levels seven and eighteen.
Together with Theorem~\ref{th:obrien} and the large-prime results in
\cite{OSS}, this gives every clause of Cooper's earlier
Conjecture~5.1 \cite{Cooper12}. Appendices~\ref{certificate} and~\ref{repro} record the certificate and computations.

The shifted logarithmic columns in \cite{PMGL15} and the analytic
matrices and valuation laws in \cite{PMAT15,PMDV15} concern the
fifteen sporadic recurrences. In particular the three Cooper rows
of that transfer construction are $s_7,s_{10},s_{18}$.
Here the four-term sequences enter through their Laurent periods.
Appendix~\ref{sec:jointdigits} counts the actual leading residues at
several levels on the same index, including their dependence across
all heights. The character calculation is elementary. The
arithmetic input is the defect identity at each level.

\subsection*{Proof strategy and dependencies}
Cartier extraction gives the first defect. The digit calculation retains the joint values of the resulting products after conditioning on their support.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[n/.style={draw=black!60,align=center,font=\small,inner sep=3pt,text width=4.1cm,minimum height=1.14cm},e/.style={n,draw=citeblue,dashed},m/.style={n,fill=black!7},arr/.style={-{Stealth[length=1.7mm]},thin}]
\node[e] (n00) at (0.0,-0.0) {Level 11 \cite{Cooper}};
\node[n] (n01) at (5.0,-0.0) {Cartier, \S\ref{cartier}};
\draw[arr] (n00) -- (n01);
\node[m] (n02) at (9.9,-0.0) {First defect, Thm.~\ref{main1}};
\draw[arr] (n01) -- (n02);
\node[e] (n10) at (0.0,-1.5) {Levels 14, 15 \cite{Cooper}};
\node[n] (n11) at (5.0,-1.5) {Digits, \S\ref{sec:digits1415}};
\draw[arr] (n10) -- (n11);
\node[m] (n12) at (9.9,-1.5) {Joint law, \S\ref{sec:jointdigits}};
\draw[arr] (n11) -- (n12);
\end{tikzpicture}
\caption{Two routes through the proofs. Dashed boxes identify external inputs or questions, white boxes give intermediate arguments and shaded boxes give conclusions. Arrows follow the order of use.}
\end{figure}

The prime test in Theorem~\ref{main1} is an equivalence at a
specified prime. Its proof does not require a distribution law
for primes satisfying the test. The one-step statements for
$s_7$ and $s_{18}$ in Appendix~\ref{sec:c51} also serve as initial
data for the higher-power questions of Osburn, Sahu and Straub.

\section{The Laurent period and its Newton polytope}\label{laurent}

Write $X=(x,y,z)$, $X^u=x^{u_1}y^{u_2}z^{u_3}$ for $u\in\Z^3$, and $\CT A=[X^0]A$ for the constant term of a Laurent polynomial $A$. Consider
\begin{equation}\label{pol}
 f=\frac{(1+x)(1+y)}{z}+z(1+x^{-1})(1+y^{-1})
 +x+y+x^{-1}+y^{-1}+(xy)^{-1}+4 .
\end{equation}
In Campbell's notation,
\[
 \Lambda(x,y,z)=\frac{(x+y+xy+yz)(x+z+xz+yz)}{xyz}+\frac{1}{yz}.
\]
To check the change of variables, the numerator of the fraction in $\Lambda(z,x,y)$ is
\[
 \big(z(1+x)+x(1+y)\big)\big(z(1+y)+y(1+x)\big).
\]
After division by $xyz$ the two cross terms give
$(1+x)^2/x+(1+y)^2/y$, and the square and constant terms in $z$ give the two terms involving $z$ in \eqref{pol}. Adding $(xy)^{-1}$ gives $f$. Permuting the variables preserves the constant term.

\subsection{A recurrence certificate}
\begin{proposition}\label{ct}
For all integers $m\ge0$,
\begin{equation}\label{period}
 T(m)=\CT f^m .
\end{equation}
In particular, $T(m)$ is an integer.
\end{proposition}

\begin{proof}
Let $b_m=\CT f^m$. We first construct the equation whose constant term would yield \eqref{rec}. For $n\ge2$, the smallest index there is $n-2$. Factoring out $f^{n-2}$ from the four corresponding powers leaves the polynomial
\begin{equation}\label{H}
\begin{aligned}
 H_n={}&(n+1)^3 f^3-2(2n+1)(5n^2+5n+2) f^2\\
       &+8n(7n^2+1) f-22n(2n-1)(n-1).
\end{aligned}
\end{equation}
Thus we want $\CT(f^{n-2}H_n)=0$. Each Euler derivative $E_i=X_i\partial/\partial X_i$ has zero constant term, since $E_iX^w=w_iX^w$. Applying the product rule gives
\begin{equation}\label{prod}
 E_i(f^{n-1}B_i)
 =f^{n-2}\bigl(fE_iB_i+(n-1)B_i E_i f\bigr).
\end{equation}
This suggests looking for $B_i$ such that
\begin{equation}\label{tel}
 2H_n=\sum_{i=1}^3\bigl(fE_iB_i+(n-1)B_i E_i f\bigr).
\end{equation}
The factor $2$ clears the denominators of the certificate. In Appendix~\ref{certificate} we give the three $B_i$ as integral Laurent polynomials, each of degree at most two in $n$, and prove \eqref{tel} by coefficient comparison.

Here is why that verification is finite. For $f=\sum_v a_vX^v$ and $B_i=\sum_u b_{i,u}(n)X^u$, the coefficient at $X^w$ on the right of \eqref{tel} is
\begin{equation}\label{check}
 \sum_{i=1}^3\ \sum_{u+v=w}a_v b_{i,u}(n)\bigl(u_i+(n-1)v_i\bigr).
\end{equation}
The exponents $v$ are in $[-1,1]^3$ and the exponents $u$ in $[-2,2]^3$. Both sides of \eqref{tel} therefore have support in $[-3,3]^3$. At each of the $7^3$ candidate exponents they are polynomials of degree at most three in $n$. Equality for $n=0,1,2,3$ is sufficient at each exponent. In particular, those four tests certify a polynomial identity before we impose $n\ge2$.

By \eqref{prod} and \eqref{tel}, taking constant terms gives
\[
 2\CT(f^{n-2}H_n)=\sum_i\CT E_i(f^{n-1}B_i)=0.
\]
Replacing $\CT f^{n-2+j}$ by $b_{n-2+j}$ in \eqref{H} now gives \eqref{rec} with $b$ in place of $T$ for $n\ge2$. The initial terms are $b_0=1$ and $b_1=4$. In $b_2=\sum_u a_ua_{-u}$, the origin contributes $4^2$. The four pairs of vertices at opposite heights and the two pairs on the coordinate axes at height zero contribute $2(4+2)$. The exponent $(-1,-1,0)$ has no opposite. Hence $b_2=28$. These three values and the recurrence give $b_m=T(m)$ for every $m$.
\end{proof}

\subsection{Lattice points of the polytope}
Let $\Delta$ be the convex hull of $\supp f=\{u:[X^u]f\ne0\}$. Its geometry provides the extra information needed to pass from the congruence modulo $p$ to the one modulo $p^2$.

\begin{lemma}\label{vertices}
The lattice points of $\Delta$ are the origin and thirteen vertices. Every vertex has coefficient $1$ in $f$.
\end{lemma}

\begin{proof}
Write $(a,b,h)$ for the coordinates of an exponent. The extreme sections at heights $h=-1$ and $h=1$ are the squares $[0,1]^2$ and $[-1,0]^2$ respectively. Each contains exactly its four corners as lattice points. All eight corners are vertices of $\Delta$, since they are vertices of supporting faces.

The convex hull of the terms at height zero is the pentagon
\[
 P=\operatorname{conv}\{(1,0),(0,1),(-1,0),(-1,-1),(0,-1)\}.
\]
We check that interpolating between the extreme sections does not enlarge this pentagon. Any convex combination at height zero assigns the same weight $\lambda$ to each extreme square. Its projection is
\[
 (1-2\lambda)u+2\lambda\frac{v_-+v_+}{2},
 \qquad
 u\in P,\quad v_-\in[0,1]^2,\quad v_+\in[-1,0]^2.
\]
The midpoints fill $[-1/2,1/2]^2$, which lies in the diamond $|a|+|b|\le1$ contained in $P$. Hence the central section is exactly $P$. No vertex of $P$ lies in the midpoint square. An expression of one such vertex as a convex combination of other support points would therefore require $\lambda=0$, contradicting extremality in $P$.

For the integer-point count, $P$ is cut out by
\[
 a\ge-1,\quad b\ge-1,\quad a+b\le1,\quad a-b\le1,\quad b-a\le1.
\]
Of the nine points in $\{-1,0,1\}^2$, the inequalities exclude $(1,1)$, $(1,-1)$ and $(-1,1)$. The remaining six points are the origin and the five vertices of $P$. Together with the eight corners above this gives the asserted list. The coefficients at the thirteen vertices are $1$ by \eqref{pol}.
\end{proof}

\section{Cartier extraction and the first-order formula}\label{cartier}

\subsection{A constant-term identity}
For a tuple $X$ of $s$ variables, let $X^p$ denote their coordinatewise $p$th powers. The Cartier operator on Laurent polynomials is the coefficient extraction
\[
 \Cart_p\left(\sum_{u\in\Z^s}a_u X^u\right)=\sum_{u\in\Z^s}a_{pu}X^u.
\]
If $A=\sum_u a_uX^u$ and $B=\sum_v b_vX^v$, then
\begin{equation}\label{pair}
 \CT\big(A(X^p)B(X)\big)=\sum_{u}a_ub_{-pu}
 =\CT\big(A(X)\Cart_p(B)(X)\big).
\end{equation}
Indeed, the condition that $pu+v$ vanish determines $v$ uniquely. Two other immediate consequences are $\Cart_p(A(X^p))=A(X)$ and $\CT A(X^p)=\CT A(X)$.

\begin{proposition}\label{general}
Let $g$ be an integral Laurent polynomial in $s$ variables. Suppose every nonzero lattice point of its Newton polytope is a vertex and has coefficient $1$ in $g$. Set $b_m=\CT g^m$. Then for every prime $p$,
\begin{equation}\label{extract}
 \Cart_p(g^p)=g+b_p-b_1.
\end{equation}
For all $n\ge1$,
\begin{equation}\label{generalform}
 b_{pn}-b_n\equiv n b_{n-1}(b_p-b_1)\pmod{p^2}.
\end{equation}
\end{proposition}

\begin{proof}
Write $g=\sum_v a_vX^v$ and let $\Delta_g$ be its Newton polytope. For any $u\in\Z^s$,
\[
 [X^u]\Cart_p(g^p)
   =\sum_{v_1+\cdots+v_p=pu}a_{v_1}\cdots a_{v_p}.
\]
For a nonzero summand the $v_i$ are support points, so their average $u$ belongs to $\Delta_g$. At a nonzero lattice point $u$ the hypothesis forces $u$ to be a vertex. Since an extreme point of a convex set cannot be a proper weighted average of distinct points of that set, all $v_i$ equal $u$. Thus the sum is $a_u^p=1=a_u$. Outside $\Delta_g$ both coefficients vanish. At zero the left coefficient is $b_p$ and the coefficient of $g$ is $b_1$. This proves \eqref{extract} over $\Z$.

The Frobenius endomorphism in characteristic $p$ gives
\[
 g(X)^p\equiv\sum_v a_v^p X^{pv}\equiv g(X^p)\pmod p.
\]
Consequently the following Laurent polynomial is integral, and its Cartier image is a scalar by \eqref{extract},
\begin{equation}\label{Rp}
 R_p(X)=\frac{g(X)^p-g(X^p)}{p},\qquad
 \Cart_p(R_p)=\frac{b_p-b_1}{p}\in\Z.
\end{equation}
In particular $p$ divides $b_p-b_1$. Set $g_p=g(X^p)$. The full expansion is
\[
 g^{pn}=g_p^n+np\,g_p^{n-1}R_p
       +\sum_{j=2}^n \binom{n}{j}p^j g_p^{n-j}R_p^j.
\]
The sum on the right belongs to $p^2\Z[X^{\pm1}]$, where this notation allows positive and negative powers of each variable. In the linear term, \eqref{pair} and \eqref{Rp} yield
\[
 \CT(g_p^{n-1}R_p)
 =\CT\big(g^{n-1}\Cart_p(R_p)\big)
 =b_{n-1}\frac{b_p-b_1}{p}.
\]
Taking constant terms and using $\CT g_p^n=b_n$ proves \eqref{generalform}. All divisions by $p$ took place in $\Z$ before reduction. In particular the argument also applies to $p=2$.
\end{proof}

\subsection{Application to the three primes}
\begin{proof}[Proof of Theorem~\ref{main1}]
Proposition~\ref{ct} identifies $T(m)$ with $\CT f^m$, and Lemma~\ref{vertices} verifies the hypotheses of Proposition~\ref{general}. Taking $g=f$, $b_1=4$ in \eqref{generalform} proves \eqref{first}. If $p^2$ divides $T(p)-4$, the right side vanishes for all $n$. Conversely, putting $n=1$ in the congruence for all indices gives $T(p)\equiv T(1)=4\pmod{p^2}$. This proves \eqref{test}.

For the evaluation at $n=1$, the following table retains one additional digit. Residues are the least nonnegative representatives.
\begin{center}
\small
\begin{tabular}{rrrrr}
\toprule
$p$ & $T(p)\bmod p^3$ & $T(p)\bmod p^2$ & $\dfrac{T(p)-4}{p^2}\bmod p$ & $v_p(T(p)-4)$\\[3pt]
\midrule
$2$ & $4$ & $0$ & $0$ & $3$\\
$59$ & $83\,548$ & $4$ & $24$ & $2$\\
$5581$ & $100\,419\,736\,668$ & $4$ & $3224$ & $2$\\
\bottomrule
\end{tabular}
\end{center}
The first row follows from $28-4=24$. The other two residues modulo $p^3$ are $4+24\cdot59^2$ and $4+3224\cdot5581^2$. Their displayed multipliers are nonzero modulo the corresponding primes.

For clarity, we describe a bounded modular calculation that verifies the table without constructing the large integers $T(59)$ and $T(5581)$. For fixed $p$ put $M=p^6$. Start with $t_{-2}=t_{-1}=0$, $t_0=1$. For $1\le k\le p$ compute the least nonnegative residue modulo $M$ of
\begin{align*}
 N_k={}&2(2k-1)(5k^2-5k+2)t_{k-1}\\
 &-8(k-1)\big(7(k-1)^2+1\big)t_{k-2}\\
 &+22(k-1)(2k-3)(k-2)t_{k-3}.
\end{align*}
Denote that residue by $r_k$. If $k<p$, set $t_k\equiv(k^{-1})^3r_k\pmod M$. The inverse exists since $p\nmid k$. Induction in \eqref{rec} with $n=k-1$ gives
\[
 t_k\equiv T(k)\pmod{p^6}\quad(0\le k<p),\qquad
 r_p\equiv p^3T(p)\pmod{p^6}.
\]
For the final step, write $r_p=p^3T(p)+mp^6$ with $m\in\Z$. Then $p^3\mid r_p$ and
\[
 0\le r_p/p^3<p^3,\qquad r_p/p^3=T(p)+mp^3 .
\]
Ordinary integer division therefore returns the desired residue. For $p=59$, for instance, $r_p=17\,159\,004\,692$ and $p^3=205\,379$, giving $83\,548$.

To enumerate the qualifying primes up to $100\,000$, a second calculation works in $\Z$. Generate the three starting values and use \eqref{rec} once per successive index, checking a zero remainder at each division by $k^3$. The sieve of Eratosthenes marks the prime indices. At each such index reduce $T(p)$ modulo $p^3$ and test whether its difference from $4$ is divisible by $p^2$. Among the $9592$ primes in this interval exactly the three rows above pass the test. Appendix~\ref{repro} gives the instructions for regenerating this initial list of residues.

For the extension to $2\,000\,000$ we use the already proved
integrality of $T(k)$. Store the last three terms as exact
integers, computing the numerator in~\eqref{rec} and dividing
exactly by $(n+1)^3$. Up to $n<600\,000$ each of the three
nonnegative multipliers is below $2^{64}$. Above that cutoff
one can still use word-sized multipliers. Write $x=T(n)$,
$y=T(n-1)$ and $z=T(n-2)$. Then the numerator is
\[
 \begin{split}
 n^2\big((20n+30)x-56ny+(44n-66)z\big)
            +(18n+4)x-8ny+22nz .
 \end{split}
\]
Indeed the coefficients of $x,y,z$ on expansion are respectively
$20n^3+30n^2+18n+4$, $-56n^3-8n$, and $44n^3-66n^2+22n$.
Each of the factors used at a single multiplication in this
form fits in a word and $k^3\le8\cdot10^{18}<2^{64}$. At every sieved prime
$k=p$ take the residue modulo $p^3$, check it against $4$ modulo
$p$ and retain it if it agrees modulo $p^2$. The $148\,933$
prime residues through $1\,999\,993$ give exactly the same three
hits. The source \texttt{level.cpp} and the ordered table
\texttt{level.txt} in \texttt{current\_checks} reproduce this
test. Its first $114\,155$ entries agree byte for byte with
the earlier table \texttt{additional\_checks/tower.txt}.

\end{proof}

\begin{remark}[Generating functions]\label{gf}
The same proof gives a power-series form proposed in \cite[equation (8a)]{Bajaj}. Put $Z(t)=\sum_{n\ge0}T(n)t^n$ and $\Cart_p Z=\sum_{n\ge0}T(pn)t^n$. By replacing $n-1$ by $m$,
\[
 \sum_{n\ge1}nT(n-1)t^n=t\sum_{m\ge0}(m+1)T(m)t^m=tZ(t)+t^2Z'(t).
\]
Thus, coefficientwise in $\Z[[t]]$,
\[
 \Cart_p Z-Z\equiv (T(p)-4)\big(tZ+t^2Z'\big)\pmod{p^2}.
\]
This formulation concerns a single extraction. It does not assert that the same multiplier controls a defect modulo higher powers of $p$.
\end{remark}

\section{Counting indices by their digits}\label{indices}

\subsection{A direct Lucas factorization}
The inclusion $\supp f\subset[-1,1]^3$ implies
\[
 \supp f^d\subset[-d,d]^3 \quad(d\ge0).
\]
For $0\le d<p$, the only vector in this box divisible by $p$ coordinatewise is the zero vector. Therefore $\Cart_p(f^d)=\CT f^d=T(d)$ over $\Z$. For $m\ge0$, Frobenius reduction followed by \eqref{pair} now gives
\begin{equation}\label{Lucas}
\begin{aligned}
 T(pm+d)&=\CT\big((f^p)^m f^d\big)\\
 &\equiv\CT\big(f(X^p)^mf^d\big)
   =\CT\big(f^m\Cart_p(f^d)\big)
   =T(m)T(d)\pmod p .
\end{aligned}
\end{equation}
If $b=\sum_{i=0}^{L-1}d_ip^i$, repeatedly removing the units digit yields
\begin{equation}\label{digprod}
 T(b)\equiv\prod_{i=0}^{L-1}T(d_i)\pmod p .
\end{equation}
Initial zeros at the most significant end are harmless since $T(0)=1$.
This recovers \cite[Conjecture~5.1]{Cooper}.

The Laurent expression also provides a finite binomial sum, as
suggested after that conjecture. For clarity, in \eqref{pol} take
the two terms containing $z^{-1}$ and $z$ exactly $j$ times each.
Their product is $[(1+x)(1+y)]^{2j}(xy)^{-j}$. Put
$r=n-2j$ and use $\alpha,\beta,\gamma,\delta,\epsilon,\lambda$
for the multiplicities of $x,y,x^{-1},y^{-1},(xy)^{-1},4$ in the
remaining factor. Constant terms in $x$ and $y$ now give
\[
\begin{aligned}
 T(n)=\sum_{0\le2j\le n}&\binom n{2j}\binom{2j}j
 \sum_{\alpha+\beta+\gamma+\delta+\epsilon+\lambda=r}
 \binom r{\alpha,\beta,\gamma,\delta,\epsilon,\lambda}\,4^\lambda\\
 &{}\cdot\binom{2j}{j-\alpha+\gamma+\epsilon}
        \binom{2j}{j-\beta+\delta+\epsilon}.
\end{aligned}
\]
All indices are nonnegative, and a binomial outside its range is
zero. A multinomial is a product of ordinary binomials obtained
by making the choices successively. Campbell \cite[Lemma~1]{Campbell}
gives a more economical double sum. Our purpose here is to exhibit
the passage from the same period to the digit property and to a
binomial expression.

\subsection{The exact count}
By \eqref{Rp}, the integer $T(p)-4$ is divisible by $p$. Define
\[
 q_p=\frac{T(p)-4}{p}\bmod p,\qquad
 S_p=\{0\le d<p:T(d)\not\equiv0\pmod p\},\qquad a_p=|S_p|.
\]
Here $q_p$ is a residue class in $\F_p$. If $q_p=0$ there are no failures of the congruence modulo $p^2$ by Theorem~\ref{main1}.

\begin{corollary}\label{count}
Suppose $q_p\ne0$. Then $p^2\nmid\Delta_p(n)$ for $n\ge1$ if and only if $p\nmid n$ and every base-$p$ digit of $n-1$ is in $S_p$. Consequently
\begin{equation}\label{counting}
 \#\{1\le n\le p^L:p^2\nmid\Delta_p(n)\}
  =\big(a_p-\ind_{\{p-1\in S_p\}}\big)a_p^{L-1},\qquad L\ge1.
\end{equation}
If $a_p<p$, the set on which $p^2\mid\Delta_p(n)$ has natural density one. If $a_p=p$, this set consists of the multiples of $p$ and has density $1/p$.
\end{corollary}

\begin{proof}
Both sides of \eqref{first} are divisible by $p$. Dividing the integer difference by $p$ reduces the modulus from $p^2$ to $p$ and gives
\begin{equation}\label{linear}
 \Delta_p(n)/p\equiv q_p nT(n-1)\pmod p.
\end{equation}
In the field $\F_p$ a product is nonzero precisely when each factor is nonzero. Apply \eqref{digprod} to $b=n-1$. Its units digit $d_0$ satisfies $n\equiv d_0+1\pmod p$, so $p\nmid n$ excludes $d_0=p-1$. As $n$ runs from $1$ to $p^L$, the value $n-1$ passes once through every $L$-digit string with leading zeros allowed. There are $a_p-\ind_{\{p-1\in S_p\}}$ choices for $d_0$ and $a_p$ for each remaining position. Multiplication gives \eqref{counting}.

For $p^{L-1}<M\le p^L$, the proportion of failures up to $M$ is bounded by
\[
 \frac{a_p^L}{M}\le p\left(\frac{a_p}{p}\right)^L.
\]
It tends to zero if $a_p<p$. When $a_p=p$ all digits are allowed, so only the factor $n$ can make \eqref{linear} vanish. Exactly $\lfloor M/p\rfloor$ indices up to $M$ then succeed.
\end{proof}

\begin{example}[The counts at $7$ and $11$]\label{counts7}
Calculation from \eqref{rec} gives $q_7=3$ and $q_{11}=9$. The initial residues are
\[
\begin{aligned}
 (T(d)\bmod7)_{d=0}^{6}&=(1,4,0,2,1,6,0),\\
 (T(d)\bmod11)_{d=0}^{10}&=(1,4,6,4,1,0,0,0,0,0,0).
\end{aligned}
\]
Thus $S_7=\{0,1,3,4,5\}$ and $S_{11}=\{0,1,2,3,4\}$. In both cases $a_p=5$ and the digit $p-1$ is excluded already, so there are exactly $5^L$ failures up to $p^L$.

For $n\le1000$ we need $0\le n-1\le999$. In base $7$ there are four positions. The leading digit must be at most $2$ since $3\cdot7^3>999$. The allowed choices $0,1$ leave all three lower digits free, giving $2\cdot5^3=250$ failures. In base $11$ every three-digit string over $S_{11}$ is admissible since its value is at most $4(121+11+1)=532$, and $11^3>999$. Thus there are $5^3=125$ failures. Subtracting from $1000$ gives the entries $750$ and $875$ of \cite[Table~9]{Cooper}.
\end{example}

\begin{proof}[Proof of Corollary~\ref{main3}]
For $p=3$ the residues of $T(0),T(1),T(2)$ are all $1$. Hence $T(m)\equiv1\pmod3$ for every $m$ by \eqref{digprod}. Also $(268-4)/3=88\equiv1\pmod3$. Equation~\eqref{linear} becomes $\Delta_3(n)/3\equiv n\pmod3$, giving \eqref{three}.

For $p=5$ the first five residues are $1,4,3,3,4$, all nonzero. Thus $T(n-1)$ is always a unit modulo $5$, and $(36784-4)/5=7356\equiv1\pmod5$. It follows that $\Delta_5(n)/5\equiv nT(n-1)\pmod5$ vanishes exactly when $5\mid n$. This is \eqref{five}.
\end{proof}

\section{Two adjacent digits and the full rule modulo nine}\label{ternaria}

We now keep the units digit of the index arbitrary. At precision $p^2$ there is only one correction to the ordinary Lucas product. For $0\le j,d<p$ put
\[
 B_p(j,d)=T(pj+d)-T(j)T(d).
\]
This integer is a multiple of $p$ by \eqref{Lucas}. The order of the arguments is important. The units digit is $d$, and $j$ is the digit immediately to its left in standard positional notation.

\begin{proposition}\label{twodigits}
Let $n=pm+j$ with $m\ge0$ and $0\le j<p$. For $0\le d<p$,
\begin{equation}\label{two}
 T(pn+d)\equiv T(n)T(d)+T(m)B_p(j,d)\pmod{p^2}.
\end{equation}
\end{proposition}

\begin{proof}
The identity is immediate for $n=0$ since $B_p(0,d)=0$. For $n\ge1$ use $R_p$ from \eqref{Rp} with $g=f$ and set $P_d=\Cart_p(R_pf^d)$. The first two terms of the binomial expansion give
\begin{align*}
 T(pn+d)
 &=\CT\big((f(X^p)+pR_p)^nf^d\big)\\
 &\equiv\CT\big(f(X^p)^nf^d\big)
       +pn\,\CT\big(f(X^p)^{n-1}R_pf^d\big)\pmod{p^2}.
\end{align*}
By \eqref{pair} the first constant term is $T(n)T(d)$ over $\Z$. Applying \eqref{pair} again to the second term yields
\begin{equation}\label{local}
 T(pn+d)-T(n)T(d)\equiv pn\,\CT\big(f^{n-1}P_d\big)\pmod{p^2}.
\end{equation}
For $j=0$ the factor $pn$ is divisible by $p^2$ and the required correction $B_p(0,d)$ vanishes.

Suppose henceforth $1\le j<p$. Each coordinate of an exponent of $R_p f^d$ has absolute value at most $p+d<2p$. The extraction defining $P_d$ selects multiples of $p$ and divides their exponents by $p$. Hence
\[
 \supp P_d\subset[-1,1]^3,\qquad
 \supp(f^{j-1}P_d)\subset[-j,j]^3 .
\]
The second box contains no nonzero vector divisible by $p$. We need the constant term in \eqref{local} only modulo $p$, since it is multiplied by $p$. Using $n-1=pm+j-1$ gives
\begin{align*}
 \CT(f^{n-1}P_d)
 &\equiv \CT\big(f(X^p)^m f^{j-1}P_d\big)\\
 &=\CT\big(f^m\Cart_p(f^{j-1}P_d)\big)
   =T(m)\CT(f^{j-1}P_d)\pmod p .
\end{align*}
As $pn\equiv pj\pmod{p^2}$, equation \eqref{local} becomes
\[
 T(pn+d)-T(n)T(d)
 \equiv T(m)\,pj\,\CT(f^{j-1}P_d)\pmod{p^2}.
\]
Applying \eqref{local} with $j$ in place of $n$ identifies the last two factors with $B_p(j,d)$ modulo $p^2$. This proves \eqref{two} without dividing by any sequence value.
\end{proof}

\begin{corollary}[The three ternary branches]\label{ternbranch}
Define $b(n)=(T(n)-1)/3\bmod3$. This is well-defined for every $n\ge0$, and in $\F_3$ we have
\begin{equation}\label{ternrule}
\begin{aligned}
 b(3n)&=b(n)+n,\\
 b(3n+1)&=b(n)+1,\\
 b(3n+2)&=b(n)-n .
\end{aligned}
\end{equation}
If $n=\sum_{i=0}^s d_i3^i$ with $0\le d_i\le2$ and $d_{s+1}=0$, then
\begin{equation}\label{terndigits}
 b(n)=\sum_{i=0}^s\bigl(d_i(2-d_i)+(1-d_i)d_{i+1}\bigr)
 \qquad\text{in }\F_3 .
\end{equation}
\end{corollary}

\begin{proof}
The congruence $T(n)\equiv1\pmod3$ follows from \eqref{digprod}. Computing $T(0),\ldots,T(8)$ by exact division in \eqref{rec} and then reducing modulo $9$ gives the first array below. Subtracting $T(j)T(d)$ and dividing the differences by $3$ gives the second.
\[
 \begin{array}{c|rrr}
 T(3j+d)\bmod9&j=0&1&2\\ \hline
 d=0&1&7&7\\
 1&4&7&4\\
 2&1&1&4
 \end{array}
 \qquad
 \begin{array}{c|rrr}
 B_3(j,d)/3\bmod3& j=0&1&2\\ \hline
 d=0&0&1&2\\
 1&0&0&0\\
 2&0&2&1
 \end{array}
\]
For example, $B_3(1,2)\equiv1-4\cdot1\equiv-3\pmod9$. This contributes $-1=2$ in $\F_3$. For $n=3m+j$, equation~\eqref{two} and $T(m)\equiv1\pmod3$ give
\begin{align*}
 T(3n+d)
 &\equiv (1+3b(n))(1+3b(d))+B_3(j,d)\\
 &\equiv1+3\big(b(n)+b(d)\big)+B_3(j,d)\pmod9 .
\end{align*}
Thus $b(3n+d)=b(n)+b(d)+B_3(j,d)/3$ in $\F_3$. Here $b(0)=b(2)=0$, $b(1)=1$, and the rows of the second array are $j,0,-j$. Replacing $j$ by $n\bmod3$ proves \eqref{ternrule}, as proposed in \cite[equation (10)]{Bajaj}.

To iterate the rule, write $n_i=\lfloor n/3^i\rfloor$. Then $n_i=3n_{i+1}+d_i$ and
\[
 b(n_i)-b(n_{i+1})
 =d_i(2-d_i)+(1-d_i)n_{i+1}
 =d_i(2-d_i)+(1-d_i)d_{i+1}
\]
in $\F_3$. Summing over $i$ telescopes, since $n_{s+1}=0$ and $b(0)=0$. This proves \eqref{terndigits}, the digit expression in \cite[equation (11a)]{Bajaj}.
\end{proof}

\begin{example}
For $25=2\cdot3^2+2\cdot3+1$, the digits starting with the units are $(1,2,2)$. Their respective contributions in \eqref{terndigits} are $1,-2,0$. Thus $b(25)=-1$ in $\F_3$ and $T(25)\equiv1-3\equiv7\pmod9$.
\end{example}

\section{A decomposition into consecutive digit blocks}\label{blocks}

To reach modulus $64$ at $p=2$ we must control interactions among more than two digits. We give the special case of Mellit and Vlasenko's decomposition \cite[Lemma~1 and Sections~2--4]{MV} that follows from the support of $f$ in the unit cube about the origin.

\subsection{Words, products and cuts}
Write a word $w=(d_0,\ldots,d_{r-1})$ in base $p$ \emph{starting with the units digit}. Its length and value are
\[
 \ell(w)=r,\qquad [w]=\sum_{i=0}^{r-1}d_i p^i,\qquad 0\le d_i<p.
\]
We allow zeros at the most significant end. For a concatenation $uv$,
\[
 [uv]=[u]+p^{\ell(u)}[v].
\]
The canonical word $w_m$ of $m>0$ ends in a nonzero digit. Set $w_0=(0)$. An empty suffix has value zero and contributes the scalar $T(0)=1$.

\begin{lemma}[Block decomposition]\label{decomp}
There are integers $c(w)$ indexed by nonempty words, with the following properties.
\begin{enumerate}
\item For a single digit, $c((d))=T(d)$. For every $w$,
\begin{equation}\label{cost}
 p^{\ell(w)-1}\mid c(w).
\end{equation}
\item If $\ell(w)>1$ and the last digit of $w$ is zero, then $c(w)=0$.
\item For every nonempty word,
\begin{equation}\label{split}
 T([w])=\sum_{w=w_1\cdots w_k}c(w_1)\cdots c(w_k),
\end{equation}
where the sum is over all decompositions into consecutive nonempty blocks.
\end{enumerate}
\end{lemma}

\begin{proof}
We first record two properties of the ghost terms of \cite{MV}. For any integral Laurent polynomial $g$ put
\[
 G_0(g)=g,\qquad G_s(g)=g(X)^{p^s}-g(X^p)^{p^{s-1}}\quad(s\ge1).
\]
Coefficientwise, $G_s(g)$ is divisible by $p^s$. For $s=1$ this follows from Frobenius reduction. If $A-B=p^sC$ with $s\ge1$, then
\[
 A^p-B^p=p^{s+1}B^{p-1}C+\sum_{i=2}^{p}\binom pi B^{p-i}p^{si}C^i .
\]
Every term in the sum contains $p^{2s}$ and $2s\ge s+1$. Applying this with $A=g(X)^{p^s}$ and $B=g(X^p)^{p^{s-1}}$ proves the divisibility for $s+1$.

The second property is the exact telescoping formula
\begin{equation}\label{ghosttel}
 g(X)^{p^i}=\sum_{j=0}^{i}G_j(g)(X^{p^{i-j}}).
\end{equation}
Indeed, the term for $j=0$ is $g(X^{p^i})$, and each subsequent term is
\[
 g(X^{p^{i-j}})^{p^j}-g(X^{p^{i-j+1}})^{p^{j-1}} .
\]
Its negative part cancels the preceding positive part.

For a word of length $r$, expand $f^{[w]}=\prod_{i=0}^{r-1}(f^{d_i})^{p^i}$ by \eqref{ghosttel}. A choice of integers $\mathbf j=(j_0,\ldots,j_{r-1})$ with $0\le j_i\le i$ contributes the Laurent polynomial
\begin{equation}\label{ghost}
 U_w(\mathbf j)=\prod_{i=0}^{r-1}G_{j_i}(f^{d_i})(X^{p^{i-j_i}}).
\end{equation}
It is divisible by $p^{\sum_i j_i}$. For the factor at $i$, every coordinate of every exponent has absolute value at most
$d_ip^{j_i}p^{i-j_i}=d_ip^i$. Also, the coordinate is divisible by $p^{i-j_i}$.

Arrange the positions $0,1,\ldots,r-1$ along a line. At position $i$ mark the $j_i$ consecutive edges running from $i-j_i$ to $i$. Consider an unmarked edge between $k-1$ and $k$. For $i\ge k$ we must have $i-j_i\ge k$, as otherwise the edge would have been marked. Split the product \eqref{ghost} as $L(X)M(X^{p^k})$ at this edge. The support of the left factor satisfies
\[
 |u_\nu|\le\sum_{i<k}d_i p^i\le\sum_{i=0}^{k-1}(p-1)p^i=p^k-1
 \quad(u\in\supp L,\ 1\le\nu\le3).
\]
The equality $u+p^kv=0$ can therefore hold only if $u=v=0$. This proves the exact factorization
\begin{equation}\label{cut}
 \CT\big(L(X)M(X^{p^k})\big)=(\CT L)(\CT M).
\end{equation}
For the right block the relabelled index is $i'=i-k$ and $j_i\le i'$. Removing the common factor $p^k$ from its exponents replaces $p^{i-j_i}$ by $p^{i'-j_i}$, precisely the local indexing in \eqref{ghost}.

Define $c(w)$ as the sum of $\CT U_w(\mathbf j)$ over choices that mark every edge of $w$. Cutting at all unmarked edges gives a unique decomposition of any choice into such blocks. Conversely a choice marking all edges inside each block extends to a choice on $w$ with exactly those cuts. Repeated application of \eqref{cut} gives the product of the block contributions. Summing over choices proves \eqref{split}.

Covering all $r-1$ edges forces $\sum_i j_i\ge r-1$ even when some edges have been marked more than once. This proves \eqref{cost}. If $r=1$ only $j_0=0$ is possible, so $c((d))=\CT f^d$. If $r>1$, the last edge can be marked only by $j_{r-1}>0$. For $d_{r-1}=0$ that factor is $G_{j_{r-1}}(1)=0$, proving the vanishing in part~(2).
\end{proof}

\begin{example}[A word of length three]
For $w=(a,b,d)$ the four choices of cuts in \eqref{split} give
\begin{align*}
 T(a+bp+dp^2)
  ={}& T(a)T(b)T(d)+c((a,b))T(d)\\
     &+T(a)c((b,d))+c((a,b,d)).
\end{align*}
The two-digit weights are divisible by $p$ and $c((a,b,d))$ is divisible by $p^2$. In the last block the choices that cover both edges are $(0,0,2)$, $(0,1,1)$ and $(0,1,2)$. Their sums of indices are $2,2,3$, respectively.
\end{example}

\subsection{Computing the weights}
Grouping the terms in \eqref{split} by the length $i$ of their first block gives
\[
 T([w])=\sum_{i=1}^{\ell(w)}
 c((d_0,\ldots,d_{i-1}))\,T\!\left(\left\lfloor\frac{[w]}{p^i}\right\rfloor\right).
\]
For $w=w_m$ let $c_m=c(w_m)$ and $\ell(m)=\ell(w_m)$. The last summand is $c_m$. A prefix of length $i>1$ with value $m\bmod p^i$ ends in zero precisely when $m\bmod p^i<p^{i-1}$, in which case its weight vanishes. Removing these prefixes and solving for the last summand yields $c_0=1$ and
\begin{equation}\label{triangular}
 c_m=T(m)-
 \sum_{\substack{1\le i<\ell(m)\\
 i=1\ \text{or}\ m\bmod p^i\ge p^{i-1}}}
 c_{m\bmod p^i}\,T\!\left(\left\lfloor m/p^i\right\rfloor\right)
 \quad(m\ge1).
\end{equation}
Every prefix in this sum has value strictly smaller than $m$, so the relation determines the weights in increasing order. Modulo $p^a$ all weights of length greater than $a$ vanish by \eqref{cost}. For $a=2$ the surviving first blocks of a word beginning with $(d,j)$ have weights $T(d)$ and
\[
 c((d,j))=T(pj+d)-T(d)T(j)=B_p(j,d).
\]
Their suffixes give precisely the two terms of \eqref{two}. This also explains why that formula remains valid even if a digit value is divisible by $p$.

\section{Classification of the binary defect}\label{clasificacion}

\subsection{A finite calculation of all the necessary weights}
Take $p=2$ and $a=6$. By Lemma~\ref{decomp}, any block of length at least seven has weight divisible by $64$. Among shorter blocks the only noncanonical ones have length greater than one and end in zero, so their weight vanishes. We therefore require exactly the canonical words of values $0\le m<64$.

The following array gives $T(i+j)\bmod64$ in row $i$ and column $j$. Each division in \eqref{rec} is performed over $\Z$ before reduction, since an even divisor may have no inverse modulo $64$.
\begin{center}
\begin{tabular}{r|rrrrrrrr}
\toprule
\(i\backslash j\)&0&1&2&3&4&5&6&7\\
\midrule
0 & 1 & 4 & 28 & 12 & 60 & 48 & 60 & 16\\
8 & 60 & 48 & 16 & 16 & 60 & 16 & 48 & 48\\
16 & 60 & 48 & 16 & 16 & 16 & 0 & 16 & 0\\
24 & 60 & 48 & 48 & 16 & 48 & 0 & 48 & 0\\
32 & 60 & 48 & 16 & 16 & 16 & 0 & 16 & 0\\
40 & 16 & 0 & 0 & 0 & 16 & 0 & 0 & 0\\
48 & 60 & 48 & 16 & 16 & 48 & 0 & 16 & 0\\
56 & 48 & 0 & 0 & 0 & 48 & 0 & 0 & 0\\
\bottomrule
\end{tabular}
\end{center}

Applying \eqref{triangular} in increasing order gives the complete list of nonzero weights modulo $64$,
\begin{equation}\label{weights}
\begin{array}{c|rrrrrrrrr}
m&0&1&2&3&4&6&7&13&15\\\hline
c_m\bmod64&1&4&24&60&32&16&48&32&32
\end{array}
\end{equation}
Here are representative steps to make the treatment of internal zeros explicit. For $m=2,3$ the proper prefix has length one, giving
\[
 c_2=28-1\cdot4=24,\qquad c_3=268-4\cdot4=252\equiv60\pmod{64}.
\]
The word for $4$ is $(0,0,1)$. Its prefix $(0,0)$ has zero weight, whereas the prefix $(0)$ has weight one. Thus $c_4\equiv60-28=32\pmod{64}$. For $6$ the word is $(0,1,1)$, and both proper prefixes have nonzero weight. The first leaves the suffix $(1,1)$ of value $3$, and the second leaves the suffix $(1)$ of value $1$. Hence
\[
 c_6=T(6)-T(3)-c_2T(1)\equiv60-12-24\cdot4\equiv16\pmod{64}.
\]
For an example of length four, the three proper prefixes of $(1,1,1,1)$ have values $1,3,7$. Therefore
\[
 c_{15}\equiv48-4\cdot16-60\cdot12-48\cdot4\equiv32\pmod{64}.
\]

For a direct check of the omitted zero weights in \eqref{weights}, let $t_m$ be the entry of the first array at index $m$. Starting with arrays of length $64$ in Python, the following loop uses only these residues and integer arithmetic. The test at $i=1$ allows $u=0$ as a one-digit word.
\begin{center}
\begin{minipage}{.91\linewidth}
\small
\begin{verbatim}
c[0] = 1
for m in range(1, 64):
    s = t[m]
    for i in range(1, m.bit_length()):
        v, u = divmod(m, 2**i)
        if i == 1 or u >= 2**(i-1):
            s -= c[u] * t[v]
    c[m] = s % 64
\end{verbatim}
\end{minipage}
\end{center}
Every lookup in $c$ is at an earlier index. The output records all possible initial blocks for integers of arbitrary size at precision $2^6$.

\subsection{The suffix values needed modulo eight}
\begin{lemma}\label{mod8}
For $m>0$, we have $4\mid T(m)$ and
\begin{equation}\label{eight}
 T(m)\equiv
 \begin{cases}
 4 & m=2^j\ \text{or}\ m=3\cdot2^j\quad(j\ge0),\\
 0 & \text{otherwise}
 \end{cases}
 \pmod8.
\end{equation}
\end{lemma}

\begin{proof}
Reduce \eqref{weights} modulo $8$. The only nonzero weights are
\[
 c((0))=1,\qquad c((1))\equiv4,\qquad c((1,1))\equiv4\pmod8.
\]
Every word of positive value has a digit $1$. Thus in the sum \eqref{split} each nonzero product modulo $8$ contains at least one weight $4$ modulo $8$. Two such weights already give zero modulo $8$. A contributing partition must therefore have just one block containing ones, either $(1)$ or $(1,1)$. The canonical word ends with a $1$, so that block must be the last, preceded by $j$ singleton zeros. Its value in the full word is $2^j$ or $2^j+2^{j+1}=3\cdot2^j$. In either case the partition is unique and contributes $4$ modulo $8$. All other words have zero residue.
\end{proof}

\subsection{Subtracting the initial singleton}
\begin{proof}[Proof of Theorem~\ref{main2}]
The difference at $n=0$ is zero. For $n>0$ the canonical word of $2n$ is $(0)w_n$. In \eqref{split} the partitions starting with the singleton $(0)$ contribute $c((0))T(n)=T(n)$ in total. Subtracting $T(n)$ removes exactly these partitions. Every remaining nonzero contribution starts with a block of length at least two and even positive value, because any longer block ending in zero vanishes. By \eqref{weights} only three initial blocks need be considered. In the table, conditions in different rows may hold simultaneously.
\begin{center}
\begin{tabular}{cccc}
\toprule
First block & Weight mod $64$ & Condition on $n$ & Suffix value\\
\midrule
$(0,1)$ & $24$ & $n\equiv1\pmod2$ & $\lfloor n/2\rfloor$\\
$(0,0,1)$ & $32$ & $n\equiv2\pmod4$ & $\lfloor n/4\rfloor$\\
$(0,1,1)$ & $16$ & $n\equiv3\pmod4$ & $\lfloor n/4\rfloor$\\
\bottomrule
\end{tabular}
\end{center}
For example, the last condition is $2n\equiv6\pmod8$, and deleting the first three digits of $2n$ leaves the integer $\lfloor 2n/8\rfloor$. Summing each suffix by \eqref{split} gives
\begin{equation}\label{firstblock}
\begin{aligned}
 \Delta_2(n)\equiv{}&
 24\,\ind_{\{n\text{ odd}\}}\,T(\lfloor n/2\rfloor)\\
 &+32\,\ind_{\{n\equiv2\bmod4\}}\,T(\lfloor n/4\rfloor)\\
 &+16\,\ind_{\{n\equiv3\bmod4\}}\,T(\lfloor n/4\rfloor)
 \pmod{64}.
\end{aligned}
\end{equation}
Here $\ind$ denotes the indicator of the condition in braces.

\emph{Even indices.}
Only the second summand can occur. If its suffix is positive, the factor $T(\lfloor n/4\rfloor)$ is divisible by $4$ by Lemma~\ref{mod8}. The only even $n>0$ with this summand present and suffix zero is $2$, which gives $32T(0)=32$.

\emph{The first two odd indices.}
At $n=1$ only the first summand occurs, and its value is $24T(0)=24$. At $n=3$ the first and third occur. Together they give
\[
 24T(1)+16T(0)=96+16=112\equiv48\pmod{64}.
\]

\emph{Odd indices at least five.}
Now $\lfloor n/4\rfloor\ge1$, so the third summand is a multiple of $16\cdot4=64$. Put $m=(n-1)/2\ge2$. Since $24\cdot8$ is divisible by $64$, only $T(m)\bmod8$ matters in the first summand. By \eqref{eight}, $24T(m)\equiv24\cdot4\equiv32\pmod{64}$ if $m=2^j$ or $3\cdot2^j$, and it vanishes otherwise. In the first case $m\ge2$ forces $j\ge1$ and $n=1+2^{j+1}$. In the second case $j\ge0$ and $n=1+3\cdot2^{j+1}$. These are exactly the families in \eqref{binary} with $k=j+1$, completing the proof.
\end{proof}

\begin{example}
For $n=25$, the only contribution in \eqref{firstblock} is $24T(12)$. Since $12=3\cdot2^2$, this is $32$ modulo $64$. The entries at $50$ and $25$ of the first array give $16-48=-32$, the same residue. At $n=11$ the third block is allowed, but $16T(2)=16\cdot28$ is a multiple of $64$. The first contributes $24T(5)$, also a multiple of $64$, since $5$ is neither a power of $2$ nor three times one.
\end{example}

\section{General periods, prime powers and a finite criterion}\label{sec:lift}

The Cartier argument also determines the first possible nonzero digit
when $p$ divides the index. We first allow arbitrary integral coefficients.
For an integral Laurent polynomial $g$, write $b_j=\CT g^j$ and set
\[
 R=\frac{g^p-g(X^p)}p,\qquad A=\Cart_p(R),\qquad
 L_j(P)=\CT(g^jP)\quad(j\ge0).
\]
These definitions require no condition on the Newton polytope.
For $n=p^s m$ with $p\nmid m$, put $D(n)=b_{pn}-b_n$.

\begin{theorem}[The first possible digit at every height]\label{thm:height}
One has $p^{s+1}\mid D(n)$. For odd $p$, and also for $p=2$ when $s=0$,
\[
 \frac{D(n)}{p^{s+1}}\equiv mL_{n-1}(A)\pmod p .
\]
When $p=2$ and $s\ge1$ the expression on the right must be replaced by
\[
 m\bigl(L_{n-1}(A)+L_{n/2-1}(A)\bigr)\pmod2.
\]
In particular, under the hypotheses of Proposition~\ref{general} let
$q=(b_p-b_1)/p$. If $p$ is odd, then
\begin{equation}\label{eq:height}
 b_{p^{s+1}m}-b_{p^sm}\equiv
 p^{s+1}m q\,b_{p-1}^{s} b_{m-1}\pmod{p^{s+2}} .
\end{equation}
For $p=2$ and $s\ge1$ the corresponding right side is
$2^{s+1}m q\,b_1^{s-1}(1+b_1)b_{m-1}$.
\end{theorem}

\begin{proof}
In the expansion of $(g(X^p)+pR)^n$ the coefficient of the term
containing $R^j$ is $\binom njp^j$. From $j\binom nj=n\binom{n-1}{j-1}$
we get
\[
 v_p\left(p^j\binom nj\right)\ge s+j-v_p(j).
\]
For $j\ge2$ one has $j-v_p(j)\ge2$, with the sole exception $p=j=2$.
Indeed $2^{j-1}>j$ for $j\ge3$. At $p=2$ and $s=0$, the coefficient
$4\binom n2$ vanishes modulo $4$ by integrality. The linear term gives
$p^{s+1}mL_{n-1}(A)$ by \eqref{pair}. For $p=2$ and $s\ge1$ we have
$4\binom n2/2^{s+1}=m(n-1)\equiv m\pmod2$. Moreover
\begin{align*}
 \CT(g(X^2)^{n-2}R^2)
 &\equiv\CT(g^{n-2}R)
 =\CT\big((g^2)^{n/2-1}R\big)\\
 &\equiv\CT\big(g(X^2)^{n/2-1}R\big)
 =L_{n/2-1}(A)\pmod2 .
\end{align*}
The first congruence uses $R(X)^2\equiv R(X^2)$, followed by removal
of the common factor two in all exponents.

Under the vertex hypothesis $A=q$ by \eqref{Rp}. For the digit
factorization consider first whether the origin lies in $\Delta_g$. If it lies outside, all $b_j$ with $j>0$ are zero and the
assertion is immediate. Otherwise, for $0<d<p$, any lattice exponent
in $(d/p)\Delta_g$ lies in $\Delta_g$ and a nonzero such exponent
would be a strict convex combination of zero and a distinct point of
$\Delta_g$. This contradicts extremality. Thus $\Cart_p(g^d)=b_d$,
also true for $d=0$, and the argument of \eqref{Lucas} gives Lucas
factorization. The last $s$ base-$p$ digits of $p^s m-1$ equal $p-1$,
so $b_{p^sm-1}\equiv b_{p-1}^s b_{m-1}$. In the binary correction the
second term has $s-1$ such digits. Substitution proves the formulas.
\end{proof}

For example, when $p$ is odd, the gain of one digit over $p^{s+1}$
for \emph{all} $m$ prime to $p$ is equivalent to
$q\,b_{p-1}^s\equiv0\pmod p$, as follows by setting $m=1$.
For level~11, \eqref{three} and the digit values at $5$ give
\[
 v_p\big(T(pn)-T(n)\big)=1+v_p(n)\qquad(p=3,5,\ n\ge1).
\]
At $p=7,11$, Example~\ref{counts7} gives $p\mid T(p-1)$, and hence
$p^{s+2}\mid T(p^{s+1}m)-T(p^sm)$ for every $s\ge1$.
At $59$ and $5581$ the same gain holds already from $s=0$.

\subsection{A finite criterion at arbitrary precision}
Let $\mathcal O$ be an integral domain of characteristic zero, let $g$
have coefficients in $\mathcal O$, and suppose
\[
 g(X)^p\equiv g(X^p)\pmod{p\mathcal O},\qquad
 (\lambda\Delta_g)\cap\Z^d\subseteq\{0\}\quad (0\le\lambda<1).
\]
Here $d$ is the number of variables. Any support inside $[-1,1]^d$
satisfies the second condition. The coefficient condition holds if each
coefficient $a$ satisfies $a^p\equiv a\pmod{p\mathcal O}$. It suffices
to impose this on the coefficients of $g$, since Frobenius then fixes
the coefficients of every power modulo $p$.

\begin{theorem}[Testing every index at a fixed precision]\label{thm:finite}
For every $h\ge1$,
\[
 \bigl(b_{pn}\equiv b_n\pmod{p^h}\text{ for all }n\ge1\bigr)
 \ \Longleftrightarrow\
 \bigl(b_{pn}\equiv b_n\pmod{p^h}\text{ for }1\le n<p^{h-1}\bigr).
\]
More generally the defect at any $n$ has the expansion
\begin{equation}\label{eq:prefix}
 b_{pn}-b_n\equiv
 \sum_{j=1}^{h-1}
 \ind_{\{r_j\ge p^{j-1}\}}c_{p r_j} b_{\lfloor n/p^j\rfloor}
 \pmod{p^h},\qquad r_j=n\bmod p^j,
\end{equation}
where $c_k$ is computed by \eqref{triangular} with $b$ in place of $T$.
\end{theorem}

\begin{proof}
Lemma~\ref{decomp} applies with these hypotheses. In its proof
Frobenius is used only on powers of $g$, and the lifting step follows
by the same integral binomial expansion. The support of a left product
cut at $k$ is contained in $(\sum_{i<k}d_ip^i)\Delta_g$. Division by
$p^k$ puts a possible cancelling exponent in
$\lambda\Delta_g$ with $0\le\lambda<1$, proving \eqref{cut}.
For $pn$, the first singleton zero contributes $b_n$. Each remaining
prefix of length $j+1$ has value $pr_j$. Its last digit must be nonzero
for it to contribute, giving the indicator in \eqref{eq:prefix}.
Lengths exceeding $h$ vanish by \eqref{cost}. Leading zeros at the
most significant end may be appended freely.

For necessity take the indicated subset of indices. For sufficiency,
induct over $1\le n<p^{h-1}$ to obtain $c_{pn}\equiv0\pmod{p^h}$.
At the length of the canonical word of $n$, the corresponding term
of \eqref{eq:prefix} is $c_{pn}b_0=c_{pn}$. All shorter contributing
terms involve $0<r_j<n$ and thus vanish by induction. Longer terms
have zero indicator. These are all the weights that can occur at
arbitrary $n$ in \eqref{eq:prefix}. When $h=1$ the sum is empty.
\end{proof}

\begin{remark}
The expansion also gives a congruence with a coefficient twist. If
$\sigma$ is an endomorphism of $\mathcal O$ satisfying
$\sigma(a)\equiv a^p\pmod p$ on the coefficients of $g$, and all
nonzero lattice points of $\Delta_g$ are vertices whose coefficients
satisfy $a^p=\sigma(a)$, then
\[
 b_{pn}-\sigma(b_n)\equiv
 n\,\sigma(b_{n-1})\bigl(b_p-\sigma(b_1)\bigr)\pmod{p^2}.
\]
Indeed one expands about $(\sigma g)(X^p)$, and the Cartier image of
$g^p-(\sigma g)(X^p)$ is the indicated scalar. The same proof works
if the vertex equalities hold only modulo $p^2$, since a discrepancy
in a vertex coefficient then vanishes at the required precision.
\end{remark}

\section{Weight-one congruences at levels 7, 11 and 23}\label{sec:113}

The square root of the period in \eqref{rec} has a different set of
primes. We use a trace on a modular curve to treat the two weight-one
questions in \cite[Section~11]{Cooper}. The trace is first evaluated at
a zero of a modular function. A Laurent series argument then supplies all
indices and an extra digit at every further height.

\begin{theorem}\label{th:113}
Let $N=7$ or $11$, $b=24/(N+1)$, and $q=e^{2\pi i\tau}$. Put
\[
 f=\sum_{u,v\in\Z}q^{u^2+uv+(N+1)v^2/4},\qquad
 g=(\eta(\tau)\eta(N\tau))^b,\qquad
 X=g/f^b,\qquad f=\sum_{n\ge0}t_N(n)X^n.
\]
If $p$ is a prime with $\left(\frac pN\right)=1$, then
\begin{equation}\label{eq:w1height}
 t_N(p^r m)\equiv t_N(p^{r-1}m)\pmod{p^{r+1}}
 \qquad(r,m\ge1).
\end{equation}
In particular this gives Conjectures~5.4 and 5.5 of
\cite{CCS}, equivalently the split-prime assertion in
\cite[(11.2)]{Cooper} and Conjecture~11.3 there.
\end{theorem}

In this section $f$ denotes the binary theta series. For $N=11$, \cite[Section~5]{Cooper} gives
$f^2=\sum_{n\ge0}T(n)X^n$, so the square root with constant coefficient
one is the one in Conjecture~11.3. For $N=7$ the corresponding identity
is the level-seven entry of \cite[Tables~3 and 4]{Cooper}.
All these power series have integral coefficients because $X=q+O(q^2)$
has integral coefficients and a compositional inverse over $\Z$.

\subsection{The coordinate and the trace}
Write $D=q\,d/dq$, $P=1/X$, $F=fD\log X$ and
$\chi(d)=\left(\frac dN\right)$. Change of variable in the residue at
the cusp gives
\begin{equation}\label{eq:w1ct}
 t_N(n)=\CT_q(FP^n).
\end{equation}
Indeed $dX/X=(D\log X)dq/q$. We recall the modular facts needed for
the argument. We use the slash operator
$h|_k A=(\det A)^{k/2}(c\tau+d)^{-k}h(A\tau)$ for the bottom
row $(c,d)$ of $A$. The positive definite binary theta transformation
law for the even matrix
$\left(\begin{smallmatrix}2&1\\1&(N+1)/2\end{smallmatrix}\right)$
of determinant $N$ gives $f$ of weight one and character $\chi$ on
$\Gamma_0(N)$. The character is the Kronecker character of $-N$.
The rescaled inverse matrix is equivalent to the original one by
interchanging the coordinates and changing one sign. Poisson summation
therefore gives $f|_1 W=-if$ for
$W=\left(\begin{smallmatrix}0&-1\\N&0\end{smallmatrix}\right)$.
The eta quotient criterion gives weight $b$ and character $\chi^b$ for
$g$ since the two sums of the eta exponents weighted by the divisors
and the complementary divisors are both $b(N+1)=24$.
The eta transformation at inversion gives $g|_b W=(-i)^b g$.
Thus $P$ is invariant under $W$, and $F$ has weight three,
character $\chi$, and $F|_3W=-iF$. Any logarithmic pole of
$D\log X$ in the upper half-plane is cancelled by a zero of $f$.

The only cusps of $X_0(N)$ are $0,\infty$, interchanged by $W$.
Since $\eta$ has no zero in the upper half-plane, $P$ has just two
simple poles, one at each cusp. It is a degree-one coordinate on the
quotient by $W$. In particular every invariant meromorphic function
regular off the cusps is a polynomial in $P$. The function $F^2/g^{6/b}$
is of this kind and has pole order $6/b$. Its polynomial is
\begin{equation}\label{eq:w1curve}
 \frac{F^2}{g^{6/b}}=R_N(P),\quad
 R_7(Y)=Y^2-26Y-27,\qquad
 R_{11}(Y)=Y^3-20Y^2+56Y-44 .
\end{equation}
For a direct check, $P=q^{-1}+9+51q+O(q^2)$ at level seven and
$P=q^{-1}+6+17q+46q^2+O(q^3)$ at level eleven. Substituting
$F=-fDP/P$ and $g=f^b/P$ into the left side gives
$P^{6/b}(DP/P)^2/f^4$. The coefficients of $q^j$ for
$-6/b\le j\le0$ now give the displayed polynomials.
Both have simple roots and nonzero constant term.

Let $H$ be a weight-three form with the same character and Fricke
eigenvalue as $F$, holomorphic away from the cusps. Then $H/F$ is a
polynomial in $P$. To see regularity at a zero of $F$, note first
that elliptic points of $\Gamma_0(N)$ have $P=0$ in the cases where
they occur, as verified below. Thus at a zero of $F$ the local
parameter on $X_0(N)$ is also an ordinary local parameter on the
upper half-plane. By \eqref{eq:w1curve}, the order of $P-P_0$ at this
point is twice the order of $F$. It can be at most two, so $F$ has a
simple zero and the point is ramified over $P_0$. The order of an
invariant function there is even. A possible simple pole of $H/F$ is
therefore removable.

Here are the details about the fibres over zero. The group
$\Gamma_0(11)$ has no elliptic points. For $\Gamma_0(7)$ there are
two points of order three and none of order two, by the usual counts
of roots of $u^2+u+1$ and $u^2+1$ modulo $N$.
At an order-three point the stabilizing matrix has $c\tau+d$
a primitive third or sixth root of unity. Since $\chi(d)=\pm1$, the
weight-one transformation forces $f(\tau)=0$. Each zero of $P=f^3/g$
there contributes at least one to the degree on the curve, accounting
for the two zeros. At level eleven $P=f^2/g$ has a unique double zero,
which is fixed by $W$. This also follows directly from the degree-two
map. These observations justify the regularity assertion above.

For a split prime $p$ write $U_p(\sum h_jq^j)=\sum h_{pj}q^j$ and
$V_p H=H(q^p)$. We use the usual Hecke formula
\[
 T_p H=U_pH+p^2V_pH.
\]
The double coset formula, also for forms with poles at the cusps, gives
the same level and character. It preserves the Fricke eigenvalue here
because $\chi(p)=1$ (see \cite[Chapter~5]{DSmod} for the Hecke
operators). For clarity, take the representatives
\[
 A_j=\begin{pmatrix}1&j\\0&p\end{pmatrix}\ (0\le j<p),
 \qquad A_\infty=\begin{pmatrix}p&0\\0&1\end{pmatrix}.
\]
Right multiplication by an element of $\Gamma_0(N)$ permutes the
representatives up to left multiplication by $\Gamma_0(N)$.
The lower right entries of the $A_i$ are $1$ or $p$, both of character
one. Hence the left factors have the character of the element on the
right. Conjugation by $W$ replaces $A_j$ by
$\left(\begin{smallmatrix}p&0\\-Nj&1\end{smallmatrix}\right)$
and $A_\infty$ by $A_0$. These again represent the same cosets up to
left factors of character one, as is seen by reducing the bottom row
modulo $N$. This proves the required commutation and also explains the
permutation of values used below.

Since $F$ is holomorphic at the cusps, the polynomial $(T_p F)/F$
is constant. Its value at infinity is $1+p^2$. Thus
\begin{equation}\label{eq:w1UF}
 U_pF=F+p^2(F-V_pF).
\end{equation}
It is useful to track the normalization of the trace explicitly.
For a form $H$ of weight three the finite translates give
\[
 \sqrt p\sum_{j=0}^{p-1} H|_3 A_j
 =\frac1p\sum_{j=0}^{p-1}H((\tau+j)/p)
 =\sum_{\ell\in\mathbb Z}[q^{p\ell}]H\,q^\ell .
\]
The last equality uses the sum of $p$th roots of unity, also for
negative exponents. The infinite translate gives
$\sqrt p\,H|_3 A_\infty=p^2 H(p\tau)$. Consequently
\[
 B(P)=\frac{T_p(FP^p)}F
     =\frac1p\sum_i
       p^{3/2}\frac{F|_3 A_i}{F}\,P(A_i\tau)^p .
\]
In this polynomial $B(P)$ every coefficient is an integer.
Indeed the Laurent expansions of $P,F,1/F$ at infinity are integral,
and subtracting successive leading powers of the monic Laurent series
$P=q^{-1}+O(1)$ determines all polynomial coefficients over $\Z$.
Modulo $p^2$ only $U_p(FP^p)$ contributes to the numerator.
Its lowest term is $q^{-1}$ with coefficient one. It follows that
\begin{equation}\label{eq:w1constant}
 B(Y)\equiv Y+B(0)\pmod{p^2}.
\end{equation}

\subsection{Evaluation at the zero fibre}
We prove $p^2\mid B(0)$. This is where the two levels require different
symmetries. Choose a point $\tau_0$ with $P(\tau_0)=0$. For a variable
$\tau$ put
\[
 P_i=P(A_i\tau),\qquad
 G_i=p^{b/2}\frac{(g|_b A_i)(\tau)}{g(\tau)},\qquad
 E_i=p^{3/2}\frac{(F|_3 A_i)(\tau)}{F(\tau)}.
\]
For example $G_j=g((\tau+j)/p)/g(\tau)$ and
$G_\infty=p^b g(p\tau)/g(\tau)$. Their symmetric polynomials and
those of the $P_i$ are invariant under $\Gamma_0(N)$ and $W$ by the
permutation computation. They are holomorphic away from the cusps.
They have integral Laurent expansions, since they have expansions over
$\Z[\zeta_p]$ in $q^{1/p}$, are periodic under $\tau\mapsto\tau+1$,
and the cyclotomic Galois group permutes the $j$'s. Consequently these
symmetric polynomials belong to $\Z[P]$. In particular at $\tau_0$ the
numbers $P_i,G_i$ are algebraic integers.

In $\Z[P,Y]$ one has
\begin{equation}\label{eq:w1kronecker}
 \prod_i(Y-P_i)\equiv(Y-P^p)(Y^p-P)\pmod p .
\end{equation}
Indeed reduce the expansions at a prime over $p$, where
$\zeta_p=1$ in the residue field. The $p$ finite translates become
$P(q^{1/p})$ and their product of linear factors becomes $Y^p-P(q)$.
The last value becomes $P(q)^p$. The leading-power argument above
passes this identity to the polynomial ring. Thus at $\tau_0$ every
$P_i$ has strictly positive valuation at every prime over $p$.

For level eleven choose a matrix $\gamma W$ fixing $\tau_0$, with
$\gamma\in\Gamma_0(11)$. Its determinant is $11$ and its integral
trace is divisible by $11$. Ellipticity forces the trace to vanish.
The action on the $p+1$ representatives is the projective action on
the lines of $\F_p^2$, using the kernels of $A_i\bmod p$.
Indeed, writing $A_i\gamma W=\gamma' W A_{i'}$ and reducing modulo
$p$ identifies the new kernel with $(\gamma W)^{-1}\ker A_i$.
The discriminant $-44$ is a nonzero square modulo $p$ by quadratic
reciprocity and the split hypothesis. Here $p$ is odd.
There are two fixed indices, and all others occur in pairs with equal
values of $P_i$. Each fixed index maps to a Fricke fixed point.
Such points have $P_i=0$ or $R_{11}(P_i)=0$, since away from $P=0$
ramification forces $DP=0$. The second possibility is excluded by
$R_{11}(0)=-44$ and the positive valuation of $P_i$. The remaining
$p-1$ values therefore give
\[
 \prod_i(Y-P_i)=Y^2 S(Y)^2,\qquad \deg S=(p-1)/2 .
\]
Here and below the product is evaluated at $\tau_0$ and $S$ is monic.
It has integer coefficients because its roots are algebraic integers, and
uniqueness of the monic root makes it Galois invariant.
Reduction in \eqref{eq:w1kronecker} gives $S(Y)\equiv Y^{\deg S}\pmod p$.
Hence each nonzero $P_i$ satisfies $v_p(P_i)\ge 2/(p-1)$, since
$P_i^{\deg S}$ is $p$ times an algebraic integer.

For level seven the stabilizer of $\tau_0$ has projective order three.
For $p>2$ split at level seven one has $p\ne3,7$.
The projective action has either two fixed lines or none, with all
other orbits of size three. Indeed the stabilizer has characteristic
polynomial $Y^2\pm Y+1$, separable modulo $p$.
A fixed line yields an elliptic point of order three on the target
by conjugation with $A_i$, hence $P_i=0$ there.
If the number of fixed lines is $e$, the monic polynomial after
removing $Y^e$ is a cube, with monic cube root of degree
$(p+1-e)/3$. The same integrality argument gives
$v_p(P_i)\ge3/(p+1-e)$ for all nonzero values.

The normalizations were chosen so that at $\tau_0$,
\[
 E_i^2=G_i^{6/b}\frac{R_N(P_i)}{R_N(0)},\qquad
 B(0)=\frac1p\sum_i E_i P_i^p .
\]
The first equality follows from \eqref{eq:w1curve} by applying the
slash operators of equal total weight. Since $R_N(0)$ is a unit at
the primes under consideration, $E_i$ is algebraic and integral at $p$.
In level eleven $2p/(p-1)>2$ and in level seven $3p/(p+1)>2$ for $p>2$.
Every nonzero summand after division by $p$ thus has valuation strictly
greater than one. As $B(0)\in\Z$, this proves $p^2\mid B(0)$.
For $N=7,p=2$ compare constant terms in \eqref{eq:w1constant}.
By \eqref{eq:w1ct} this gives $B(0)\equiv t_7(2)-t_7(1)=22-2
\equiv0\pmod4$, as is also seen by expanding $X=q-9q^2+O(q^3)$ and
$f=1+2q+4q^2+O(q^3)$. We have proved for every split prime that
\begin{equation}\label{eq:w1UFp}
 U_p(FP^p)\equiv FP\pmod{p^2}.
\end{equation}

\subsection{From a trace to every coefficient}
\begin{proof}[Proof of Theorem~\ref{th:113}]
Put $J=P^p-V_pP\in p\Z((q))$. Since
$U_p(A\,V_p B)=B\,U_p A$, equations \eqref{eq:w1UF} and
\eqref{eq:w1UFp} give $U_p(FJ)\in p^2\Z((q))$.
Let $n=p^{r-1}m$. Expand
\[
 U_p(FP^{pn})=
 P^n U_pF+nP^{n-1}U_p(FJ)
 +\sum_{j=2}^n\binom njP^{n-j}U_p(FJ^j).
\]
The linear term is divisible by $p^{r+1}$. For $j\ge2$,
$v_p(\binom nj)\ge r-1-v_p(j)$ by the identity
$j\binom nj=n\binom{n-1}{j-1}$. Hence the valuation of the $j$th
term is at least $r-1+j-v_p(j)\ge r+1$, except possibly when
$p=j=2$. In that case $J=2K$ and
\[
 U_2(FJ^2)=4U_2(FK^2)\equiv4K\,U_2 F\pmod8 .
\]
If this term occurs and $n$ is even, then
\[
 \CT_q(P^{n-2}K U_2F)\equiv
 \CT_q(P^{n-2}KF)\equiv
 \CT_q(P^{(n-2)/2}U_2(KF))\equiv0\pmod2.
\]
Here $U_2F\equiv F$, $P^{n-2}\equiv V_2(P^{(n-2)/2})$ and
$U_2(KF)=U_2(JF)/2\equiv0\pmod2$. This recovers the missing
factor after constant term extraction. If $n$ is odd, $r=1$ and
the factor $4$ already suffices. Thus for every prime under
consideration, taking constant terms yields
\[
 t_N(pn)-t_N(n)\equiv
 p^2\CT_q\!\big(P^n(F-V_pF)\big)\pmod{p^{r+1}} .
\]
For $r=1$ the claim follows immediately. For $r\ge2$,
$P^n\equiv V_p(P^{n/p})\pmod{p^{r-1}}$ by the binomial theorem
applied to $P^p=V_pP+J$.
The constant term on the right, before multiplication by $p^2$,
is therefore congruent to $t_N(n)-t_N(n/p)$ modulo $p^{r-1}$.
Induction proves the assertion.
\end{proof}

\subsection{The primes seven and three at level seven}\label{sec:obrien}
We use the notation of \cite[Section~11, equations~(11.2)--(11.3)]{Cooper}.
Put
\[
 a_n=\sum_{j=0}^n\binom nj^2\binom{2j}{n}\binom{n+j}j,\quad
 A(x)=\sum_{n\ge0}a_n x^n,\qquad h(x)=\sqrt{A(x)}=\sum_{n\ge0}h_nx^n,
\]
where $h_0=1$. Thus $a_n=T_7(n)$ and $h_n=t_7(n)$.
The following two assertions concern the square root at the prime
dividing the level and the weight-two series at the prime three.
\begin{theorem}\label{th:obrien}
For every $n\ge0$ one has
\[
 h_{7n}\equiv h_n\pmod{49},\qquad a_{3n}\equiv a_n\pmod{27}.
\]
The former is the $p=7$ assertion of O'Brien's Conjecture~9.3
from \cite[Chapter~9]{OB}, also discussed in \cite[Section~11]{Cooper}. The latter supplies the
$p=3$ case of \cite[equation~(11.3)]{Cooper}.
\end{theorem}
\begin{proof}
The common input is
\[
 a_n=\CT\left(\frac{(1+u)(1+w)}{z}
       \left(1+\frac{(1+z)^2(1+w^{-1})}{u}\right)\right)^n .
\]
Choose the second summand $j$ times. The choice and extraction in
$u$ give the two factors $\binom nj$. Extraction in $z$ gives
$\binom{2j}{n}$, and the constant term in
$(1+w)^n(1+w^{-1})^j$ equals $\binom{n+j}j$.
Every exponent lies in $[-1,1]^3$, so the proof of Lemma~\ref{decomp}
applies over $\Z$ at either prime.

First take $p=7$. Define
\[
 P(x)=\sum_{d=0}^6 a_dx^d,\qquad
 B(x)=\sum_{j,d=0}^6\frac{a_{7j+d}-a_ja_d}{7}x^{7j+d}.
\]
Grouping the first blocks of lengths one and two and using
\eqref{cost} for all longer blocks gives
\[
 A(x)\equiv P(x)A(x^7)+7B(x)A(x^{49})\pmod{49}.
\]
The finite binomial sum above gives
\[
 P(x)\equiv(1+x)^4+7U(x)\pmod{49},\qquad
 B(x)\equiv x^7(1+x^7)^3 V(x)\pmod7 ,
\]
where the coefficient vectors in ascending order are
\[
 U=(0,0,6,3,3,5,5),\qquad V=(0,1,6,0,2,2,2).
\]
For instance, $a_0,\ldots,a_6=1,4,48,760,13840,273504,5703096$.
The seven rows of the coefficient array defining $B$, indexed by $j$,
are $0,V,3V,3V,V,0,0$ modulo seven. These entries can all be
checked by evaluating the displayed sum for $0\le n\le48$.

The series $h$ has coefficients in $\Z_7$ by recursive comparison
in $h^2=A$ since $2$ is a unit. Division by $A(x^7)$ gives
\[
 \left(\frac{h(x)}{h(x^7)}\right)^2
 \equiv (1+x)^4+7\left(U(x)+\frac{x^7V(x)}{1+x^7}\right)\pmod{49},
\]
because $A(x^7)/A(x^{49})\equiv(1+x^7)^4\pmod7$.
Choose the root with constant term one and use
$(1+x)^{-2}\equiv(1+x)^5/(1+x^7)\pmod7$ in the correction. This gives
\[
 \frac{h(x)}{h(x^7)}
 \equiv(1+x)^2+\frac72\left(
 \frac{(1+x)^5U(x)}{1+x^7}
 +\frac{x^7(1+x)^5V(x)}{(1+x^7)^2}\right)\pmod{49}.
\]
Both polynomial numerators $(1+x)^5U$ and $(1+x)^5V$ have degree
at most eleven and constant term zero. Their seventh coefficients
are $126$ and $56$, both divisible by seven. Hence their Cartier
images vanish modulo seven. Multiplying by $h(x^7)$ and using
$\Cart_7(K(x^7)L(x))=K(x)\Cart_7(L(x))$ proves $\Cart_7(h)=h$
modulo $49$.

For $p=3$, direct substitution in the same binomial sum gives
\[
 \begin{array}{c|rrrrrrrrr}
 m&0&1&2&3&4&5&6&7&8\\ \hline
 a_m\bmod27&1&4&21&4&16&21&21&3&9\\
 a_{3m}\bmod27&1&4&21&4&16&21&21&3&9
 \end{array}
\]
Consequently the initial blocks $(0,j)$ have weight
$a_{3j}-a_j\equiv0\pmod{27}$. For three digits the first-block
recursion gives
\[
 c((0,j,k))=a_{3j+9k}-a_{j+3k}-c((0,j))a_k\equiv0\pmod{27}
 \qquad(0\le j,k\le2).
\]
Every longer block vanishes by \eqref{cost}. For a word representing
$3n$ only the initial singleton zero survives, proving the second
assertion. Both finite tables are reproduced by \texttt{check\_level7.py}.
\end{proof}

\subsection{The ramified prime at level eleven}\label{sec:ram11}
Let $h(x)=\sum_{n\ge0}t_{11}(n)x^n$. We now show that
\begin{equation}\label{eq:ram11}
 t_{11}(11n)-t_{11}(n)\equiv22n\,t_{11}(n-1)\pmod{121}
 \qquad(n\ge1).
\end{equation}
Use $A=h^2$, $a_n=T(n)$, and the construction of $P,B,U$ in
Section~\ref{sec:obrien} with $7$ replaced by $11$.
In particular $U=(P-(1+x)^4)/11$. For $0\le j\le10$ write
$B=\sum_{j=0}^{10}x^{11j}B_j(x)$ with $\deg B_j\le10$.
Equations \eqref{rec} and \eqref{two} give the following residues
modulo eleven.
\[
 U=(0,0,2,2,9,0,9,10,10,9,1),\qquad
 [x^{11}](1+x)^9U=6 .
\]
The entries for $B_j$ needed below are
\[
 \begin{array}{c|rrrrr|c}
 j&1&2&3&4&5&0,6,\ldots,10\\ \hline
 B_j(0)&9&6&8&1&1&0\\
 {}[x^{11}](1+x)^9B_j&9&6&8&1&1&0
 \end{array}
\]
These two rows follow by taking $d=0$ and then summing
$\binom{9}{11-d}(a_{11j+d}-a_ja_d)/11$ over $2\le d\le10$,
respectively. Only $a_0,\ldots,a_{120}$ enter this computation.

As at level seven, square-root extraction gives
\[
 \frac{h(x)}{h(x^{11})}
 \equiv (1+x)^2+\frac{11}2
 \left(\frac{(1+x)^9 U}{1+x^{11}}+
       \frac{(1+x)^9 B}{(1+x^{11})^5}\right)\pmod{121}.
\]
Each polynomial $(1+x)^9 B_j$ has degree at most nineteen.
Applying $\Cart_{11}$ and using the table yields, with
$L=9x+6x^2+8x^3+x^4+x^5$,
\[
 \frac{\Cart_{11}h-h}{h}\equiv
 \frac{11}2\left(\frac{6x}{1+x}+\frac{L}{(1+x)^4}\right)
 \equiv\frac{11}2\frac{x(x+4)}{1+x}\pmod{121}.
\]
Indeed $6x(1+x)^3+L\equiv x(x+4)(1+x)^3\pmod{11}$.
Finally $h\equiv(1+x)^2h(x^{11})\pmod{11}$ implies
$h'/h\equiv2/(1+x)\pmod{11}$. Therefore
\[
 \Cart_{11}h-h\equiv22x(xh)'\pmod{121},
\]
which proves \eqref{eq:ram11}. The factor $4(1+3x)$ is $4+x$ modulo eleven, which accounts for the factor $22$ in the last display. The Lucas property holds
at this prime, and $t_{11}(11)-t_{11}(1)\equiv22\pmod{121}$.

\subsection{Converse statements and Lucas primes}\label{sec:converse}
For $N=7,11$ and $a\ge1$, put
\[
 \mathcal P_a(N)=
 \{p\text{ prime}:t_N(pn)\equiv t_N(n)\pmod{p^a}\text{ for every }n\ge1\},
\]
and put $\mathcal S_N=\{p\text{ prime}:\chi(p)=1\}$.
Here $\chi(p)=(\frac pN)$ as above. Let $\mathcal L_N$ denote the set
of primes for which the base-$p$ Lucas digit product holds for $t_N$.

\begin{theorem}[The exact sets of primes]\label{th:converse}
The sets of primes are given by
\begin{align*}
 \mathcal L_7=\mathcal P_1(7)=\mathcal P_2(7)
   &=\mathcal S_7\cup\{7\},\\
 \mathcal L_{11}=\mathcal P_1(11)
   &=\mathcal S_{11}\cup\{2,11\},&
 \mathcal P_2(11)&=\mathcal S_{11}.
\end{align*}
The first row proves both directions of O'Brien's Conjectures~9.2
and~9.3, restated as 10.4 and 10.5 in \cite{OB}. We read the zero residue class in that formulation
as the prime seven, in accordance with \cite[Section~11]{Cooper}.
\end{theorem}

\begin{proof}
An all-index identity modulo $p$ implies a formal identity for the
form $F$ used in \eqref{eq:w1ct}. In fact $P^p\equiv V_pP\pmod p$
and therefore
\[
 0\equiv t_N(pn)-t_N(n)\equiv
 \CT_q\big((U_pF-F)P^n\big)\pmod p
 \qquad(n\ge0).
\]
If $U_pF-F$ had a first nonzero coefficient modulo $p$ at $q^n$,
multiplication by $P^n=q^{-n}+O(q^{1-n})$ would make its constant
coefficient nonzero. Thus $U_pF\equiv F\pmod p$.

Suppose $p$ is odd, $p\nmid N$ and $\chi(p)=-1$. The weight-three
Hecke operator is now $T_p=U_p-p^2V_p$. The form $H=T_pF$ satisfies
$H\equiv F\pmod p$ and $H|_3W=iH$. To check the latter sign,
the finite cosets in the trace have character multiplier one and
the infinite coset has multiplier $\chi(p)$. After conjugation by
$W$ the cosets $0,\infty$ interchange. For $1\le j<p$ the matrix
$\left(\begin{smallmatrix}p&0\\-Nj&1\end{smallmatrix}\right)$
equals a left factor in $\Gamma_0(N)$ times $A_k$, where
$1+Njk\equiv0\pmod p$. The lower right entry of the left factor is
$(1+Njk)/p\equiv p^{-1}\pmod N$ and hence its character is $-1$.
Every term therefore changes the Fricke eigenvalue by the factor $-1$.

At level seven $g|_3W=ig$ and $H/g$ is an invariant function
with at most a simple pole at the cusps. It equals $aP+b$ for
integers $a,b$ by the same Laurent coefficient argument as before.
Squaring and reducing modulo $p$ gives
\[
 (aY+b)^2\equiv R_7(Y)=Y^2-26Y-27\pmod p .
\]
This is impossible since $R_7$ has discriminant $28^2$, a unit at
the primes in question. At level eleven, $H^2/g^3$ is likewise an
invariant polynomial in $P$ with integral coefficients congruent to
$R_{11}(P)$ modulo $p$. At the unique point over $P=0$ the ratio
$H/F$ is regular, since $R_{11}(0)\ne0$. It changes sign under $W$
and the point is fixed by $W$. Hence $H/F$ vanishes there, and the
polynomial for $H^2/g^3$ has constant term zero. This contradicts
$R_{11}(0)=-44\not\equiv0\pmod p$. These arguments exclude every
odd inert prime even at precision one.

We explain why the Lucas property follows here from membership in
$\mathcal P_1(N)$ for odd $p$. Put $h=\sum t_N(n)x^n$ and $A=h^2$.
The coefficients of $A$ have Lucas factorization by the unit-box
constant terms for $T_7$ and $T_{11}$. Over $\F_p$ it follows that
\[
 L=\frac{h(x)}{h(x^p)},\qquad
 L^2=\frac{A(x)}{A(x^p)}=P_0(x),\qquad \deg P_0\le p-1 .
\]
Since $\Cart_p h=h$, extracting from $h=Lh(x^p)$ gives $\Cart_pL=1$.
As $P_0^{(p+1)/2}=L^{p+1}=L(x^p)L(x)$ we get
\[
 L=\Cart_p\big(P_0^{(p+1)/2}\big).
\]
In particular $L$ is a polynomial of degree less than $p$, since
$(p^2-1)/(2p)<p$. Comparing coefficients below degree $p$ in
$h=Lh(x^p)$ identifies $L$ with the digit polynomial of $h$, proving
Lucas factorization. The reverse implication follows from the digit
zero since $t_N(0)=1$.

For both levels at $p=2$, the theta series $f$ is $1$ modulo two by
pairing $(u,v)$ with $(-u,-v)$. Substitution of the inverse series
for $q$ preserves this identity. At level eleven
$t_{11}(2)=12\not\equiv2\pmod4$. At $p=11$ the digit polynomial for
$T_{11}$ is $(1+x)^4$ by Example~\ref{counts7}. Thus the root $L$
with constant term one is $(1+x)^2$ in $\F_{11}[[x]]$, proving the
Lucas property. Direct coefficient comparison in $h^2=A$ via
$2t_{11}(n)=T(n)-\sum_{j=1}^{n-1}t_{11}(j)t_{11}(n-j)$ gives
$t_{11}(11)=103473382344\equiv24\pmod{121}$, excluding precision two.
Theorems~\ref{th:113} and~\ref{th:obrien} supply all the remaining
inclusions.
\end{proof}

\subsection{The ramified prime at level seven}
\begin{theorem}\label{th:ramseven}
For all $m,r\ge1$ one has
\[
 t_7(7^r m)\equiv t_7(7^{r-1}m)\pmod{7^{r+1}} .
\]
The first height, also treated in Theorem~\ref{th:obrien},
is the ramified case of O'Brien's Conjecture~9.3 as discussed in
\cite[discussion after (11.2)]{Cooper}.
\end{theorem}
\begin{proof}
Keep the notation of Theorem~\ref{th:113}, with $N=7$.
Write $U=U_7$, $V=V_7$ and $H=UF-F$. We will prove the three
relations
\begin{equation}\label{eq:ram7}
 H\in49\Z[[q]],\qquad UH=49H,\qquad U(FP^7)-FP\in49\Z((q)).
\end{equation}

We detail the finite comparisons needed here. The valence formula
at index $[\mathrm{SL}_2(\Z):\Gamma_0(7)]=8$ bounds the vanishing
order at infinity of a nonzero holomorphic form of weight $3a$ by
$2a$. The same bound follows with quadratic character by squaring.
Three holomorphic forms of weight three and character $\chi$ are
\[
 f^3,\qquad g,\qquad h=\eta(7\tau)^7/\eta(\tau).
\]
Their leading terms are $1,q,q^2$, respectively, and their Fourier
coefficients are integral. For $h$ the eta exponents $-1,7$ give
weighted sums $48,0$ and hence cusp orders $2,0$ by the eta quotient
criterion and inversion. For $0\le j\le 2a$ put $v=\lfloor j/2\rfloor$,
$u=j-2v$. The product $(f^3)^{a-u-v}g^uh^v$ starts with $q^j$.
Consequently divisibility through degree $2a$ by any fixed integer
for an integral form of weight $3a$ and character $\chi^a$ implies
divisibility in every degree. Subtract successive multiples of these
products, starting at the constant term. The multiples are all
divisible by the given integer and the valence bound makes the
remainder zero.

The operator $U$ on forms of weight three at level seven is
$7^{1/2}\sum_{j=0}^6|_3 A_j$ with the matrices above at $p=7$.
Right multiplication by $\Gamma_0(7)$ permutes these seven cosets. Indeed,
for $\gamma=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$
choose $j'$ by $(a+jc)j'\equiv b+jd\pmod7$. Then
$A_j\gamma A_{j'}^{-1}$ is integral of determinant one with bottom
row $(7c,d-cj')$, so has character $\chi(d)$. At the other cusp
$A_0W=WA_\infty$, while for $1\le j\le6$ take $jd-7b=1$ to get
\[
 A_jW=\begin{pmatrix}j&b\\7&d\end{pmatrix}
       \begin{pmatrix}7&-d\\0&7\end{pmatrix}.
\]
These formulas preserve holomorphy at the cusps. For $FP^7$ the
first term has pole order at most $49$ there and the others have
order at most $7$. At infinity the image under $U$ has at most a
simple pole, by coefficient extraction.

Through degree two, direct expansion gives
\[
 H=-294q-1470q^2+O(q^3),\qquad UH=-14\,406q-72\,030q^2+O(q^3).
\]
The preceding comparison with $a=1$ proves the first assertion of
\eqref{eq:ram7}, and the valence bound applied to $UH-49H$ gives
the second. For the last assertion the form
$g^{49}(U(FP^7)-FP)$ is holomorphic of weight $150$ and trivial
character. Since $g^{49}$ starts with $q^{49}$, the bound $100$
requires the coefficients of $U(FP^7)-FP$ from $-1$ through $51$.
For reproducibility set $A=qP$ and compute in $\Z[q]/(q^{365})$:
\[
 A=f^3\prod_{j=1}^{364}(1-q^j)^{-3}(1-q^{7j})^{-3},
 \qquad F=f(1-DA/A).
\]
The finite calculation is
\[
 \big([q^{7j}]FA^7-[q^j]FA\big)_{j=0}^{52}
       \equiv(0,\ldots,0)\pmod{49}.
\]
The script \texttt{obrien7.py} performs these exact operations. In
particular its only divisions of power series use denominators with
constant term one. This proves the last assertion of~\eqref{eq:ram7}
since $g^{49}/q^{49}$ is a unit in $\Z[[q]]$.

Now $J=P^7-VP$ satisfies $U(FJ)=U(FP^7)-P\,UF\equiv0\pmod{49}$.
For $n=7^{r-1}m$ the binomial expansion in the proof of
Theorem~\ref{th:113} gives
\[
 t_7(7n)-t_7(n)\equiv \CT_q(P^nH)\pmod{7^{r+1}}.
\]
The last constant term is divisible by $49$ at $r=1$. For $r\ge2$,
$P^n\equiv V(P^{n/7})\pmod{7^{r-1}}$ and $49\mid H$ give
\[
 \CT_q(P^nH)\equiv \CT_q(P^{n/7}UH)
               =49\CT_q(P^{n/7}H)\pmod{7^{r+1}} .
\]
Induction shows that this vanishes as required.
\end{proof}

\subsection{The first exceptional step at level eleven}
\begin{theorem}\label{th:rameleven}
For $p=11$ one has $t_{11}(p)-t_{11}(1)\equiv22\pmod{121}$.
For every $r\ge2$ and $m\ge1$ one nevertheless has
\[
 t_{11}(p^rm)\equiv t_{11}(p^{r-1}m)\pmod{p^{r+1}} .
\]
\end{theorem}
\begin{proof}
Take $N=p=11$, $U=U_p$, $V=V_p$ and put
\[
 J=P^p-VP,\qquad H=UF-F,\qquad
 L=U(FJ)=U(FP^p)-P\,UF .
\]
Thus $p\mid J,L$ by the binomial theorem. The same coset calculation
as in Theorem~\ref{th:ramseven}, with $7$ replaced by $11$, shows
that $U$ preserves the level and character and multiplies the pole
order at zero by at most $p$ for forms whose pole order at infinity
is at most that at zero. More generally the resulting bound is the
maximum of the old order at infinity and $p$ times the old order
at zero. It follows that $H$ is holomorphic and $L$ has pole order
at most $p^2$ at zero and at most one at infinity.

We establish the relations
\begin{equation}\label{eq:eleven-cert}
 p\mid H,\qquad UH=p^2H,\qquad
 U(HP^p)\equiv0\pmod{p^3},\qquad
 U(P^{p-1}L)\equiv0\pmod{p^2}.
\end{equation}
For a holomorphic form of integral weight $w$ at level eleven the
valence bound is $w$, since the index is twelve. We also use Sturm's
theorem~\cite{SturmW} with the same bound. For the quadratic character
one can square a form vanishing modulo $p$ through degree $w$, apply
the trivial-character theorem in weight $2w$ and use that
$\mathbb F_p[[q]]$ is a domain. Dividing the original form by $p$
and repeating gives the assertion for prime powers.

Through degree three the expansions are
\[
 H=-440q-1320q^2-4400q^3+O(q^4),\qquad UH=p^2H+O(q^4).
\]
These prove the first two assertions. For the third and fourth
assertions multiply the forms by $g^a$ with respectively
$a=p^2=121$ and $a=p(p^2+p-1)=1441$. These exponents clear
the poles at zero, and each form before multiplication has at most
a simple pole at infinity. The new weight is $3+2a$ because $g$
has weight two. Since $g^a/q^a$ is a unit at infinity, the required
range before multiplication is $-1$ through $a+3$.

Here is the precise finite computation. Set $A=qP$, so that
$A=f^2\prod_{j\ge1}(1-q^j)^{-2}(1-q^{11j})^{-2}$ and
$F=f(1-DA/A)$. Define $B=U(FA^p)-A\,UF=qL$. The two lists satisfy
\begin{align*}
 [q^{pj}]HA^p&\equiv0\pmod{p^3} && (0\le j\le125),\\
 [q^{pj}]A^{p-1}B&\equiv0\pmod{p^2} && (0\le j\le1445).
\end{align*}
Indeed these are the coefficients with index $j-1$ of the two
extractions. The script \texttt{ramified11.py} computes $f$ by its
binary quadratic form and the eta products by Euler's pentagonal
identity. It retains degrees through $11^2\cdot1445=174\,845$,
covering both nested extractions. It also gives $[q]B\equiv-22$
modulo $1331$. Thus
$t_{11}(11)-t_{11}(1)=\CT_q(L+PH)\equiv-22-440\equiv22\bmod121$.

For the lifting argument put $s=p^{r-2}m$. Expanding as in
Theorem~\ref{th:113} and retaining the linear term gives
\[
 t_{11}(p^2s)-t_{11}(ps)\equiv
 \CT_q(P^{ps}H)+ps\,\CT_q(P^{ps-1}L)\pmod{p^{r+1}} .
\]
Since $p\mid L$, we may replace $P^{p(s-1)}$ by $V(P^{s-1})$
in the second constant term modulo $p^2$. The result is
$\CT_q(P^{s-1}U(P^{p-1}L))$, zero modulo $p^2$ by
\eqref{eq:eleven-cert}. For the first term set $C(n)=\CT_q(P^nH)$.
From~\eqref{eq:eleven-cert} we obtain
$U(HJ)=U(HP^p)-P\,UH\equiv0\bmod p^3$.
In the expansion $P^{ps}H=(VP+J)^sH$ the linear term after taking
constant terms therefore has valuation at least $r-2+3=r+1$.
Terms of degree $j\ge2$ in $J$ have valuation at least
$r-2-v_p(j)+j+1\ge r+1$. Consequently
\[
 C(ps)\equiv\CT_q(P^sUH)=p^2 C(s)\pmod{p^{r+1}} .
\]
At $r=2$ use $p\mid C(m)$. Each further step now follows by induction.
\end{proof}

\subsection{The remaining two sequences of Beukers, Tsai and Ye}\label{sec:BTY23}
The same obstruction resolves the other two cases suggested by
\cite[Remark~1.4(1)]{BTY}. To state it, take
\[
 (a,c)=(1,6)\ \text{or}\ (2,3),\qquad
 f=\sum_{u,v\in\Z}q^{au^2+uv+cv^2},\quad
 g=\eta(\tau)\eta(23\tau),\quad X=g/f .
\]
Write $f=\sum_{n\ge0}d_n X^n$ separately for each choice.
These are the two level-$23$ sequences in \cite[Corollary~1.1]{BTY}.

\begin{corollary}\label{cor:BTY23}
For either sequence the following conditions on a prime $p$ are equivalent.
\begin{enumerate}
 \item the Lucas digit product holds for every index modulo $p$,
 \item $d_{pn}\equiv d_n\pmod p$ for every $n\ge0$,
 \item $p=2,23$ or $p$ is an odd prime with $(\frac{-23}{p})=1$.
\end{enumerate}
\end{corollary}
\begin{proof}
The implication from the third condition to the first is
\cite[Corollary~1.1]{BTY}. The second follows from the first by
appending the zero digit. We prove necessity.

Here $P=f/g$ and $F=fD\log X=-gDP$. As in Section~\ref{sec:113},
the determinant of the even binary Gram matrix is $23$, and its
scaled inverse is integrally equivalent to the original by exchanging
the variables and changing one sign. Thus $f$ and $g$ have the same
quadratic character on $\Gamma_0(23)$ and Fricke eigenvalue $-i$.
The function $g$ has a simple zero at each cusp and no other zeros.
Consequently $P$ is a degree-one coordinate on the Fricke quotient,
and $F$ is holomorphic of weight three with eigenvalue $-i$.
For the two choices of $f$, in the order above, one has
\[
 qP=1+\delta q+4q^2+7q^3+13q^4+19q^5+33q^6+O(q^7),
 \qquad \delta=3,\ 1.
\]
The two coordinates differ by the constant two since their difference
is invariant and has no pole at either cusp. Thus $F$ is the same for
both. The invariant $F^2/g^6$ is a polynomial of degree six in the
first coordinate. Using the displayed expansion and
\[
 q^6 F^2/g^6=(qP-D(qP))^2/(g/q)^4
\]
through degree six determines the polynomial
\[
 R(Y)=(Y^3-11Y^2+22Y-19)(Y^3-3Y^2+2Y+1).
\]
For the second coordinate it is $R(Y+2)$. The discriminants of the
cubic factors are $-23^3$ and $-23$, and their resultant has absolute
value $2^6\cdot23$. Hence $\operatorname{disc}(R)=2^{12}23^6$.

If the second condition holds at an odd inert prime, the constant-term
argument of Theorem~\ref{th:converse} gives $U_pF\equiv F\pmod p$.
Again $H=T_pF=U_pF-p^2V_pF$ has eigenvalue $i$. Since $g^3$ has
the same eigenvalue and character as $H$, the quotient $H/g^3$ is a
polynomial of degree at most three in $P$, with integer coefficients
by its expansion at infinity. Squaring and reducing modulo $p$
would make $R(Y)$ or $R(Y+2)$ a square in $\F_p[Y]$. The discriminant
calculation excludes this for every odd prime different from $23$,
proving the assertion.
\end{proof}

\subsection{Binomial sums for the square root and a limitation}
O'Brien \cite[Question~10.1]{OB} asks for a binomial expression for the
weight-one sequence like the formula for its square. Here is one finite
expression with integral summands and a restriction on the type of
formula one can seek. Write $a_n=T_7(n)$ as in Section~\ref{sec:obrien}
and set, for $m\ge1$,
\[
 s_m=\sum_{j=1}^m\binom{2j-1}{j}^{\!2}
                \binom{j}{m-j}\binom{m+j}{m-j}.
\]
In fact, cancellation of factorials gives
\begin{align*}
 \binom mj\binom{2j}m&=\binom{2j}j\binom j{m-j},&
 \binom mj\binom{m+j}j&=\binom{2j}j\binom{m+j}{m-j}.
\end{align*}
Since $\binom{2j}j=2\binom{2j-1}j$ for $j>0$, multiplication gives
$a_m=4s_m$ in the notation of Section~\ref{sec:obrien}.

For $j\ge0$, write $C_j=\binom{2j}j-\binom{2j}{j+1}$. Expanding
$(1+4z)^{1/2}$ gives the coefficient
$4^k\binom{1/2}k=2(-1)^{k-1}C_{k-1}$ for $k\ge1$.
Substituting $z=\sum_{j\ge1}s_jx^j$ yields
\begin{equation}\label{eq:composition}
 t_7(n)=2\sum_{k=1}^n(-1)^{k-1}C_{k-1}
 \sum_{\substack{n_1+\cdots+n_k=n\\ n_j\ge1}}
 s_{n_1}\cdots s_{n_k}\qquad(n\ge1).
\end{equation}
For example $s_1=1$, $s_2=12$, and $t_7(2)=2(12-1)=22$.
The number of factors in this formula can grow with $n$.

Theorem~\ref{th:converse} rules out one natural class of
fixed expressions for both $t_7$ and $t_{11}$. Neither can be a finite
rational linear combination of sequences $\CT G^n$ with $G$ a fixed
Laurent polynomial over $\mathbb Q$ in any finite number of variables.
Indeed, outside the finite set of denominator primes, Frobenius gives
$\CT G^{pn}\equiv\CT G^n\pmod p$ for all $n$. The same congruence
would then hold for the combination. There are infinitely many primes
with $\chi(p)=-1$. For an elementary proof, given any finite list of
such primes, choose by the Chinese remainder theorem a positive integer
that is $1$ modulo each prime on the list and a nonzero quadratic
nonresidue modulo $N$. One of its prime divisors has character $-1$
and lies outside the list. This contradicts the exact description
of $\mathcal P_1(N)$. This obstruction concerns pure powers with
fixed scalar coefficients. Theorem~\ref{th:fixedOB} below gives a bounded-depth
binomial formula at level seven by changing the independent variable.

\subsection{A parameter in the level-seven Clausen identity}
O'Brien \cite[Section~7 and Question~10.3]{OB} asks whether the two
recurrences in the level-seven identity admit a parameter. The
symmetric-square construction gives one such extension, with both
recurrences still of length three. It works over any field of
characteristic zero. Fix $a,b,c,\lambda$ in that field, and define
$u_{-1}=v_{-1}=0$, $u_0=v_0=1$ and, for $n\ge0$,
\begin{align*}
 (n+1)^2u_{n+1}&=(2an^2+an+b)u_n
             +c(n-\lambda)(n-1+\lambda)u_{n-1},\\
 (n+1)^3v_{n+1}&=(2n+1)(an^2+an+2b)v_n
             +cn\big(n^2-(2\lambda-1)^2\big)v_{n-1}.
\end{align*}
Then $v_n=\sum_{j=0}^n u_j u_{n-j}$ for all $n$. In particular, fixing
$(a,b,c)=(13,2,27)$ and varying $\lambda$ gives a formal one-parameter family.
At $\lambda=1/3$ the last coefficients in the two recurrences are
$3(3n-1)(3n-2)$ and $3n(9n^2-1)$, respectively, and we obtain
$u_n=t_7(n)$ and $v_n=T_7(n)$.

To prove the identity let $H=\sum_{n\ge0}u_n x^n$, $\theta=x\,d/dx$,
$G=1-2ax-cx^2$ and $V=bx+c\lambda(1-\lambda)x^2$.
The first recurrence gives
$G\theta^2H+\tfrac12(\theta G)\theta H-VH=0$.
Set $P=(\theta G)/(2G)$, $Q=V/G$ and $Y=H^2$.
Differentiating $\theta Y=2H\theta H$ gives
$\theta^2Y=2(\theta H)^2-P\theta Y+2QY$.
Differentiating once more and eliminating $(\theta H)^2$ yields
\[
 \theta^3Y+3P\theta^2Y+(\theta P+2P^2-4Q)\theta Y
             -(2\theta Q+4PQ)Y=0.
\]
Since $\theta P+2P^2=(\theta^2G)/(2G)$ and
$2\theta Q+4PQ=2(\theta V)/G$, multiplication by $G$ gives
\[
 \left[\theta^3-x(2\theta+1)(a\theta^2+a\theta+2b)
 -cx^2(\theta+1)\big((\theta+1)^2-(2\lambda-1)^2\big)\right]Y=0 .
\]
The coefficient of $x^{n+1}$ gives precisely the second recurrence.
As $Y(0)=1$, uniqueness proves the identity. The general parameters
give a formal Clausen identity. Integrality and modularity enter
separately at the arithmetic specialization.

\subsection{Selecting one extra digit by a translation}\label{sec:translate}

For the two sequences of level $23$, Osburn and Sahu
\cite[Theorem~1.2]{OS23} proved the congruence modulo $p^r$.
We compute the next digit and classify the translations
for which this digit vanishes simultaneously at all indices and heights.
For $N=7,11,23$ use $F,P$ as above, taking the first coordinate at
$23$, and put
\[
 b_y(n)=\CT_q F(P+y)^n=
 \sum_{k=0}^n\binom nk b_0(k)y^{n-k},\qquad
 c_p(y)=b_y(p)-b_y(1).
\]
At level $23$ the two sequences have $y=0,-2$. Indeed replacing $f$
by $f+yg$ sends $P$ to $P+y$ and leaves $F=-gDP$ unchanged.

\begin{theorem}\label{th:translate}
Suppose $(\frac pN)=1$ and $y\in\Z_p$. For odd $p$ and $r,m\ge1$,
\begin{equation}\label{eq:translation}
 b_y(p^r m)-b_y(p^{r-1}m)
 \equiv p^{r-1}m\,c_p(y)\,b_y(m-1)b_y(p-1)^{r-1}
 \pmod{p^{r+1}}.
\end{equation}
For every split prime, including two, the congruences with zero right
side hold simultaneously for all $r,m$ if and only if
$c_p(y)\equiv0\pmod{p^2}$. Among the $p^2$ classes modulo $p^2$
there is exactly one such lift of each residue modulo $p$.
For odd $p$ at any fixed height $r\ge2$, the congruence holds for
all $m$ if and only if $p^2\mid c_p(y)$ or $p\mid b_y(p-1)$.
\end{theorem}

\begin{proof}
First take $y\in\Z$. At level $23$ there are no elliptic points on
$X_0(23)$ since $23\equiv-1\pmod{12}$. The simple roots of the
sextic in Section~\ref{sec:BTY23} give the same even-order argument
as in the proof of \eqref{eq:w1curve}. Namely, each zero of $F$
is a simple ramification point of the degree-two map $P$, so a
Fricke-invariant ratio of a holomorphic form by $F$ cannot have a
simple pole there. Thus the polynomial argument proving
\eqref{eq:w1UF} applies at all three levels. It applies also to
$T_p(F(P+y)^p)/F$ since translation preserves the coordinate and
its leading Laurent coefficient. Modulo $p^2$ the only negative
power in $U_p(F(P+y)^p)$ is $q^{-1}$, with coefficient one.
Subtracting $F(P+y)$ and comparing the constant term therefore gives
\[
 U_p(F(P+y)^p)\equiv F(P+y)+c_p(y)F\pmod{p^2}.
\]
Set $Q=P+y$ and $J_y=Q^p-V_pQ$. We have $J_y\equiv0\pmod p$ and
\[
 U_p(FJ_y)\equiv c_p(y)F\pmod{p^2}.
\]
In particular $p\mid c_p(y)$. If $p^2\mid c_p(y)$ the proof of
Theorem~\ref{th:113} applies word for word to $Q$, including the
extra cancellation at $p=2$. Necessity follows by taking $r=m=1$.

For odd $p$, put $n=p^{r-1}m$. Expand $(V_p Q+J_y)^n$. The terms
of degree at least two in $J_y$ have valuation at least
$r-1+j-v_p(j)\ge r+1$. The constant and linear terms give
\begin{align*}
 b_y(pn)-b_y(n)&\equiv p^2\CT_q Q^n(F-V_pF)\\
 &\quad+n c_p(y)b_y(n-1)\pmod{p^{r+1}}.
\end{align*}
For $r=1$ the first term vanishes at the stated precision. For
$r\ge2$ the binomial expansion gives
$Q^n\equiv V_p(Q^{n/p})\pmod{p^{r-1}}$.
The constant term multiplying $p^2$ is therefore congruent to
$b_y(n)-b_y(n/p)$ modulo $p^{r-1}$. Induction on $r$ makes it zero
at that precision, since the linear term at the preceding height is
divisible by $p^{r-1}$. The sequence $b_0$ has the Lucas property by
Theorem~\ref{th:converse} and Corollary~\ref{cor:BTY23}. Its translates
inherit it by the binomial expression, since Lucas' formula for
$\binom nk$ leaves only the digitwise inequalities $k_i\le n_i$
and $y^{p^i}\equiv y\pmod p$. Hence
\[
 b_y(n-1)\equiv b_y(m-1)b_y(p-1)^{r-1}\pmod p.
\]
This proves \eqref{eq:translation}. Taking $m=1$ also proves the
fixed-height converse. All polynomial congruences extend to $\Z_p$
by continuity.

Finally $c_p(Y)\equiv Y^p-Y$ as polynomials modulo $p$ by the
binomial formula and $b_0(p)\equiv b_0(1)$. Thus $c_p'(Y)\equiv-1$.
For an integer representative $a$ of any residue,
$c_p(a+pu)\equiv c_p(a)-pu\pmod{p^2}$. The unique admissible lift
is $a+c_p(a)$ modulo $p^2$.
\end{proof}

\subsection{A fixed-depth binomial formula for the level-seven square root}
\label{sec:fixedOB}

We now answer the binomial-sum question of \cite[Question~10.1]{OB}
with a number of summation indices independent of $n$. This also
explains how to circumvent the preceding obstruction. A change of
variable is needed between a cubic period and the desired series.
Write $d=w(1+w)$ and introduce the polynomials
\[
 \begin{aligned}
 M&=1+d,\quad B=wd,\quad S=1-5w-8w^2-w^3,\quad D=dS,\\
 R&=1-10w-40w^2-20w^3+25w^4+16w^5+w^6
     =\sum_{\nu=0}^6 r_\nu w^\nu .
 \end{aligned}
\]
Here $D$ is a polynomial, local to this subsection. The following
finite expression uses only ordinary binomial coefficients and
integer weights.

\begin{theorem}\label{th:fixedOB}
For $h(x)=\sum_{n\ge0}t_7(n)x^n$, one has
\begin{equation}\label{eq:fixedOBgen}
 h\!\left(\frac{D}{M^3}\right)=
 M\sum_{j\ge0}\sum_{0\le k\le j/2}
 \binom jk^2\binom{j-k}k w^j(1+w)^{j-k}.
\end{equation}
More explicitly, fix $n\ge0$. Sum over the nonnegative integers
$\nu,j,k,i,a,b,c$ with $\nu\le6$, $2k\le j$ and
$e=n-\nu-j-i-a-2b-3c\ge0$. Put $l=a+b+c$. Then
\begin{equation}\label{eq:fixedOBsum}
\begin{aligned}
 t_7(n)=\sum\ &r_\nu(-1)^e5^a8^b
 \binom jk^2\binom{j-k}k\binom{3n}i\\
 &{}\cdot\binom{n+l}{l}\binom la\binom{l-a}b
                 \binom{n-j+k-i+e}e .
\end{aligned}
\end{equation}
\end{theorem}

\begin{proof}
\emph{Step 1. Pulling back the differential equation.}
The weight-one recurrence in \cite[equation~(6.5)]{OB} gives, with
$\theta=x\,d/dx$, $G=1-26x-27x^2$ and $V=2x+6x^2$,
\[
 G\theta^2h+\tfrac12(\theta G)\theta h-Vh=0 .
\]
Indeed the coefficient at $x^{n+1}$ is
\[
 (n+1)^2t_7(n+1)-(26n^2+13n+2)t_7(n)
       -3(3n-1)(3n-2)t_7(n-1),
\]
with $t_7(-1)=0$. Equivalently $(\sqrt G\,\theta)^2h=Vh$ with
the square root normalized at zero. Put $X=D/M^3$. The two
polynomial identities
\[
 D'M-3DM'=R,\qquad (M^3-27D)(M^3+D)=R^2
\]
give $X'=R/M^4$, $\sqrt{G(X)}=R/M^3$ and therefore
\[
 \sqrt{G(X)}\,\frac{X}{X'}\frac d{dw}=\frac{D}{M^2}\frac d{dw}.
\]
Writing $h(X)=M I$, the left side of the differential equation becomes
\[
 \left(\frac{D}{M^2}\frac d{dw}\right)^2(MI)
 =\frac{D}{M^3}\left((D I')'
            +M\left(\frac{D M'}{M^2}\right)'I\right).
\]
The coefficient of $I'$ inside the parentheses is $D'$ because
$M(D/M)'+DM'/M=D'$. Also $V(X)M=(D/M^3)(2M+6D/M^2)$.
Cancelling the common factor yields
\begin{equation}\label{eq:fixedOBode}
 (D I')'-E I=0,\qquad
 E=2M+6D/M^2-M(DM'/M^2)'=1+15w+21w^2+4w^3.
\end{equation}
The coefficient of $w^{n-1}$ determines $[w^n]I$ with multiplier
$n^2$ for $n\ge1$, since $D=w+O(w^2)$. Thus $I(0)=1$ fixes
the entire solution.

\emph{Step 2. A cubic period and a polynomial certificate.}
Consider
\[
 P(x,w)=((1-d)x+B)^2+4x^2(x+B).
\]
The cubic is obtained by completing the square in
$y^2+((1-d)x+B)y=x^3+Bx^2$. Its discriminant in $x$ is
$16w^7(1+w)^7S$. We only need the following algebraic calculation.
Take $P^{-1/2}$ in $\mathbb Q((x))[[w]]$ with value
$x^{-1}(1+4x)^{-1/2}$ at $w=0$. Denote by $\operatorname{Res}_x$
the coefficient of $x^{-1}$. We show that
$J=\operatorname{Res}_x P^{-1/2}$ satisfies \eqref{eq:fixedOBode}.

Let $Q=q_1x+q_2x^2+q_3x^3+q_4x^4$ with
\begin{align*}
 q_1&=-w^3(1+w)(w^5+19w^4+41w^3+30w^2+2w-4),\\
 q_2&=w(w^7+30w^6+95w^5+138w^4+89w^3+8w^2-4w+4),\\
 q_3&=-2(3w^6+16w^5+57w^4+68w^3-2w^2-22w-1),\\
 q_4&=8E.
\end{align*}
The polynomial identity to verify is
\[
 D(3P_w^2-2P P_{ww})-2D'P P_w-4EP^2=4P Q_x-6P_x Q .
\]
Here is a short triangular check. Start with the left side as a
remainder $N$. For $i=4,3,2,1$, subtract
$q_i(4i x^{i-1}P-6x^i P_x)$. Its leading coefficient is
$(16i-72)q_i$ in degree $i+2$, since $[x^3]P=4$. Successive
division of $[x^{i+2}]N$ by $16i-72$ gives exactly the four
coefficients displayed above. The coefficients in degrees $2,1,0$
of the final remainder are all zero. This check is also reproduced
in \texttt{obrien\_fixed.py}.

Dividing by $4P^{5/2}$ gives
\[
 \partial_w(D\partial_w P^{-1/2})-E P^{-1/2}
       =\partial_x(QP^{-3/2}).
\]
A Laurent derivative has residue zero. Taking residues now gives
\eqref{eq:fixedOBode} for $J$, and $J(0)=1$. Hence $J=I$.

\emph{Step 3. Removing the square root.}
Factor the square $x^2(1-d+B/x)^2$ out of $P$. The expansion of
$(1+4z)^{-1/2}$ gives
\[
 J=\CT_x\sum_{k\ge0}(-1)^k\binom{2k}k
         (x+B)^k(1+B/x-d)^{-2k-1}.
\]
Expand in $d$ first. At index $m$ this contributes
$\binom{2k+m}m d^m$ times
\[
 (x+B)^k(1+B/x)^{-2k-m-1}=x^k(1+B/x)^{-k-m-1}.
\]
The constant term in $x$ is $(-1)^k\binom{2k+m}k B^k$.
The signs cancel. These operations are legitimate coefficientwise.
In the unextracted expression at order $w^n$, factors of $B$ each
cost two powers of $w$ and can lower the initial $x$-degree $k$
by at most one. Thus $k$ is bounded for each fixed pair of degrees
in $x,w$. After extraction only $2k+m\le n$ can contribute.
Setting $j=2k+m$ gives
\[
 \binom{2k}k\binom{2k+m}m\binom{2k+m}k
   =\binom jk^2\binom{j-k}k,\qquad
 B^kd^m=w^j(1+w)^{j-k}.
\]
This proves \eqref{eq:fixedOBgen}.

\emph{Step 4. Returning to the original variable.}
Since $X=w+O(w^2)$, substitution in a formal residue gives
\[
 t_7(n)=[w^n]\left(\frac wX\right)^n
                  \frac{wX'}X h(X)
        =[w^n]\frac{R M^{3n}}{(1+w)^{n+1}S^{n+1}}\,J .
\]
Indeed $wX'/X=R/((1+w)MS)$. The term with index $i$ from
$M^{3n}$ is $\binom{3n}i w^i(1+w)^i$. In $S^{-n-1}$ the
term with $l=a+b+c$ is
\[
 \binom{n+l}l\binom la\binom{l-a}b\,5^a8^b w^{a+2b+3c}.
\]
After choosing $r_\nu w^\nu$ from $R$, the required coefficient
of $(1+w)^{j-k+i-n-1}$ is
$(-1)^e\binom{n-j+k-i+e}e$. All upper entries are nonnegative
integers since $j+i\le n$. Multiplication proves
\eqref{eq:fixedOBsum}. In particular the number of unbounded
indices is six. The outer choice of $\nu$ has just seven values.
\end{proof}

This is an integral multiple sum with fixed depth. A formula with
one summation index remains a separate question. The dependence on
$R$ and the exponent $-n-1$ in the residue substitution explain why
the calculation does not produce a fixed linear combination of pure
Laurent powers of the type excluded above.

\section{Two Laurent polynomials for levels 14 and 15}\label{sec:models}

Write $S=x+x^{-1}+y+y^{-1}+z+z^{-1}$ and define
\begin{equation}\label{eq:Qs}
 Q_{14}=S+xz+xy+xyz+(xyz)^{-1},\qquad
 Q_{15}=S+yz+xz+(xy)^{-1}+xyz.
\end{equation}
For $L=14,15$ and $J=A,B,C$, take the constants in the table
\[
\begin{array}{c|rrl}
 L& b_{LA}& b_{LB}& b_{LC}\\ \hline
 14&1&5&-4+4\sqrt2\\
 15&3&-9&2+2i
\end{array}
\]
and conjugate $b_{LC}$ to treat the conjugate sequence.
In this section $b_{LJ}$ denotes the constant shift, and
$T_{LJ}(n)$ denotes Cooper's sequence with that index.

\begin{proposition}[Period models]\label{prop:models}
For all the entries of levels $14$ and $15$ in \cite[Table~7]{Cooper},
\[
 T_{LJ}(n)=\CT(Q_L+b_{LJ})^n\qquad(n\ge0).
\]
Each of the two polytopes has ten vertices. These and the origin
are its only lattice points.
\end{proposition}

\begin{proof}
We first certify the two entries $J=A$. For either level put
$g=Q_L+b_{LA}$. With $u_{-2}=u_{-1}=0$, $u_0=1$, the relevant
recurrences in \cite[Table~7]{Cooper} are
\begin{equation}\label{eq:recmodel}
\begin{aligned}
 (n+1)^3u_{n+1}
  &=(2n+1)(an^2+an+b)u_n\\
  &\quad+n(cn^2+d)u_{n-1}+en(2n-1)(n-1)u_{n-2},\\
 (a,b,c,d,e)&=
 \begin{cases}
 (3,1,47,4,14)&(14A),\\
 (7,3,-29,-4,30)&(15A).
 \end{cases}
\end{aligned}
\end{equation}
The first three constant terms are $1,b,b^2+2k$, where $k$ counts
opposite pairs among the vertices. The two values $k=4,3$ give
$u_2=9,15$ respectively, as in \eqref{eq:recmodel}.

For clarity we give a reproducible finite calculation of the two
recurrences. It constructs the Euler derivatives in the proof of
Proposition~\ref{ct} by an explicitly specified linear system.
Write $F_j(w)=[X^w]g^j$ and $S_j=\supp(g^j)$, with $S_0=\{0\}$.
The coefficients of $g$ are positive, so $S_{j+1}=S_j+S_1$ and
$F_{j+1}(w)=\sum_{v\in S_1}F_1(v)F_j(w-v)$.
Here and below a missing entry is zero. Put
\[
 H_n=(n+1)^3g^3-(2n+1)(an^2+an+b)g^2
       -n(cn^2+d)g-en(2n-1)(n-1).
\]
We seek three $B_i=\sum_{u\in S_2}\sum_{k=0}^2 z_{i,u,k}n^kX^u$
such that $H_n=\sum_i(gE_i B_i+(n-1)B_i E_i g)$.
For $w\in S_3$ and $j=0,1,2,3$ the comparison at $n=j$ is
\begin{align*}
 M_{(w,j),(i,u,k)}
   &=j^k F_1(w-u)\big(u_i+(j-1)(w_i-u_i)\big),\\
 h_{(w,j)}
   &=(j+1)^3F_3(w)-(2j+1)(aj^2+aj+b)F_2(w)\\
   &\quad-j(cj^2+d)F_1(w)-ej(2j-1)(j-1)F_0(w),
\end{align*}
with $0^0=1$. Thus the required equation is $Mz=h$.
The dimensions and integer checks are
\[
\begin{array}{c|rr|rr|rr|r}
 L&|S_2|&|S_3|&\operatorname{rank}M&\operatorname{rank}[M\mid h]&
 \#\{z\ne0\}&\max|z|&\sum|Mz-h|\\ \hline
14&45&119&326&326&264&59&0\\
15&45&119&326&326&286&127&0 .
\end{array}
\]
Here $\#\{z\ne0\}$ counts nonzero scalar coordinates. The following
procedure specifies the calculation without a choice of solver.
Order the triples $u,w$ lexicographically, the rows by $(w,j)$, and
the columns by $(i,u,k)$ in the displayed order. Starting at row one
of the augmented matrix, visit the $405$ coefficient columns in order.
At each column, select the first row at or below the current row having
nonzero entry in this column. If none exists, proceed to the next column.
Otherwise move that row to the current position by a swap, divide
by its pivot and clear the column from all other rows by subtraction.
Advance the current row by one. These are rational operations.
Set free variables to zero and read the pivot variables from the last
column. The resulting solutions are integral. The files
\texttt{cert14.json} and \texttt{cert15.json} supply all their nonzero
entries, so the last column of the table can also be checked using
integer additions and multiplications alone.

For every exponent the discrepancy is a polynomial in $n$ of degree at
most three, and all exponents lie in $S_3$. Hence the four evaluations
prove the Euler identity identically. Multiplication by $g^{n-2}$ and
\eqref{prod} give zero constant term for every $n\ge2$. The recurrence
and initial values prove the assertion for the two $A$ sequences.

To pass from $A$ to any $J$, write $F_J(t)=\sum_{n\ge0}T_{LJ}(n)t^{n+1}$.
By \cite[Theorems~7.2 and~8.2]{Cooper},
$F_J(w/(1+\epsilon_Jw+\eta w^2))$ is independent of $J$ at each
fixed level, where $\eta=8,-1$ respectively and
$\epsilon_J-b_{LJ}=4,-2$ respectively. Set $\delta=b_{LJ}-b_{LA}$
and $t=w/(1+\epsilon_Jw+\eta w^2)$. Taking reciprocals of the two
parameters gives $t_A^{-1}=t^{-1}-\delta$. Since $t=w+O(w^2)$,
formal inversion yields
\[
 F_J(t)=F_A\left(\frac{t}{1-\delta t}\right),\qquad
 T_{LJ}(n)=\sum_{k=0}^n\binom nk\delta^{n-k}T_{LA}(k).
\]
Indeed the coefficient of $t^{n-k}$ in $(1-\delta t)^{-k-1}$
is $\binom nk\delta^{n-k}$. The binomial theorem inside the
constant term now gives the asserted shift.

Finally write $V_L=\supp Q_L$. To check all lattice points one
can use only integer dot products. For $u\in\{-1,0,1\}^3$ put
\[
 M_L(u)=\max_{w\in\{-3,\ldots,3\}^3}
  \left(w\cdot u-\max_{v\in V_L\setminus\{u\}}w\cdot v\right).
\]
For both lists in \eqref{eq:Qs}, the following loop gives ten strict
vertex witnesses and sixteen strict separating inequalities.
For each nonzero $u$ in the three-dimensional unit box, enumerate
$w$ in the indicated box and stop as soon as
$\min_{v\in V_L\setminus\{u\}} w\cdot(u-v)>0$. The counts of successful
stops for $u\in V_L$ and $u\notin V_L$ are respectively $10$ and $16$
at each level. This verifies extremality for the former and exclusion
for the latter. The origin is inside the octahedron spanned by the
coordinate vectors and their negatives. All vertices have coefficient one.
\end{proof}

\subsection{Consequences for arbitrary shifts}
The models put the ordinary and the conjugate cases in a common
setting. For either $Q_L$, an algebraic integer $b$ and $B_j=\CT(Q_L+b)^j$,
the Lucas property modulo the ideal $(p)$ is equivalent to
$b^p\equiv b\pmod p$. Necessity follows from $B_p\equiv b^p$ and
$B_1=b$. For sufficiency, all coefficients are fixed by Frobenius
modulo $p$ and the support is in the unit box, so the proof of
\eqref{Lucas} applies. At level $14C$ the condition at odd primes is
$(2/p)=1$, and at level $15C$ it is $(-1/p)=1$. Indeed, raising
$\sqrt2$ or $i$ to the $p$th power multiplies it by
$2^{(p-1)/2}$ or $(-1)^{(p-1)/2}$, respectively. At $2$ both shifts
are zero modulo $2$. This recovers the Lucas assertions for these
levels in \cite[Conjectures~7.3 and~8.3]{Cooper}, previously studied
by modular methods in \cite{BTY}.

Whenever $b^p\equiv b\pmod p$, the proof of Proposition~\ref{general}
works over $\Z[b]$ and gives
\begin{equation}\label{eq:shiftlaw}
 B_{pn}-B_n\equiv nB_{n-1}(B_p-b)\pmod{p^2}.
\end{equation}
There is also an exact classification of rational integer shifts
satisfying the all-index condition modulo $p^2$. Put
$P_p(t)=\CT(Q_L+t)^p-t$. Then
\[
 P_p(t)\equiv t^p-t\pmod p,\qquad
 P'_p(t)=p\,\CT(Q_L+t)^{p-1}-1\equiv-1\pmod p.
\]
For each $r=0,\ldots,p-1$, Taylor expansion gives
$P_p(r+pu)\equiv P_p(r)-pu\pmod{p^2}$.
Thus precisely $p$ classes modulo $p^2$ work, one over each $r$,
namely
\[
 b\equiv r+P_p(r)=\CT(Q_L+r)^p\pmod{p^2}.
\]
This argument applies to any integral Laurent polynomial with zero
constant term and the vertex property of Proposition~\ref{general}
whose polytope contains zero.

\section{The supercongruences at levels 14 and 15}\label{sec:digits1415}
For a sequence $B=(B_n)$ write $D_p(B,n)=B_{pn}-B_n$.
All congruences involving $\sqrt2$ and $i$ hold in the quotient
by the indicated rational integer of $\Z[\sqrt2]$ and $\Z[i]$,
respectively. In particular both coordinates are reduced. Conjugating
a congruence supplies the corresponding formula for the conjugate sequence.

\begin{theorem}[Cooper's Conjecture 11.4 and the additional question at 7]\label{thm:14}
For all $n\ge1$ we have
\begin{align*}
 D_p(T_{14A},n)&\equiv0\pmod{p^2} &&(p=2,17,263),\\
 D_p(T_{14B},n)&\equiv0\pmod{p^2} &&(p=2,7,17,263),\\
 D_2(T_{14A},n)&\equiv8\ind_{\{n\bmod4\in\{1,2\}\}}\pmod{16},\\
 D_2(T_{14B},n)&\equiv12\ind_{\{n\ {\rm odd}\}}\pmod{16}.
\end{align*}
At $p=7$, $D_7(T_{14A},n)$ is nonzero modulo $49$ exactly when every
base-$7$ digit of $n-1$ lies in $\{0,1,2\}$. In particular it vanishes
for $n\equiv0,4,5,6\pmod7$.

Writing $r=\sqrt2$, one has
\begin{equation}\label{eq:14c}
 D_2(T_{14C},n)\equiv
 \begin{cases}
 60+28r & n=1,\\
 56+32r & n=2,\\
 32r & n=3,7,\\
 32 & n=4,\\
 32+32r & n=1+3\cdot2^j,\quad j\ge2,\\
 0 &\text{otherwise}
 \end{cases}\pmod{64}.
\end{equation}
\end{theorem}

\begin{theorem}[Cooper's Conjecture 11.5]\label{thm:15}
For all $n\ge1$ the binary formulas are
\begin{align*}
 D_2(T_{15A},n)&\equiv4\ind_{\{n\ {\rm odd}\}}\pmod8,\\
 D_2(T_{15B},n)&\equiv16\ind_{\{n\equiv2\bmod4\}}\pmod{32},\\
 D_2(T_{15C},n)&\equiv
 \begin{cases}
 4+6i&n=1,\\
 4&n=2,\\
 4i&n=1+2^j,\quad j\ge1,\\
 0&\text{otherwise}
 \end{cases}\pmod8 .
\end{align*}
Let $\mathcal E=\{1+e3^j:e=1,2,\ j\ge1\}$. Then
\begin{align*}
 D_3(T_{15A},n)&\equiv
 21\ind_{\{n=1\}}+18\ind_{\{n\in\{2\}\cup\mathcal E\}}\pmod{27},\\
 D_3(T_{15B},n)&\equiv
 6\ind_{\{n=1\}}+9\ind_{\{n\in\mathcal E\}}\pmod{27},\\
 D_3(T_{15C},n)&\equiv
 \begin{cases}
 i& n\equiv3,5,6\pmod8,\\
 2i& n\equiv1,2,7\pmod8,\\
 0&n\equiv0,4\pmod8
 \end{cases}\pmod3.
\end{align*}
Finally $D_5(T_{15B},n)\equiv0\pmod{25}$. For $J=A,C$,
\[
 D_5(T_{15J},n)\not\equiv0\pmod{25}
 \quad\Longleftrightarrow\quad
 \text{all base-$5$ digits of $n-1$ belong to $\{0,1\}$}.
\]
\end{theorem}

\subsection{The odd primes at precision two}
For the two rational level-$14$ entries, the residues are
\[
\begin{array}{c|rrrr}
 p&2&7&17&263\\ \hline
 T_{14A}(p)\bmod p^3&1&92&2313&1867564\\
 T_{14B}(p)\bmod p^3&1&103&4629&10790369
\end{array}
\]
For exact reproduction compute $u_n$ by \eqref{eq:recmodel} through
$n=263$, using integer division at each step, and form
$T_{14B}(p)=\sum_{k=0}^p\binom pk4^{p-k}u_k$.
The period formula proves divisibility for every intermediate
division. Reduction modulo $p^2$ and \eqref{eq:shiftlaw} give the
all-index congruences. At $7$ the shift from $1$ to $5$ changes the
one-index defect from $42$ to $0$ modulo $49$. The first seven
$14A$ terms reduce to $1,1,2,0,0,0,0$ modulo $7$. Hence
$D_7(T_{14A},n)/7\equiv6nT_{14A}(n-1)$ is nonzero precisely under
the stated digit condition. The condition forces $7\nmid n$.

For $15A,15B,15C$ the values of $(B_5-B_1)/5$ modulo $5$ are
$1,0,2+4i$, respectively. These follow by taking the coefficient
of order five in the binomial shift from $15A$, whose first six
terms are $1,3,15,105,855,7533$. The digit values of $15A$ modulo
$5$ are $1,3,0,0,0$. Thus \eqref{eq:shiftlaw} gives the assertion for
$15A$ and $15B$. At $15C$ the ring $\Z[i]/(5)$ splits into two copies
of $\F_5$ by $i\mapsto2$ and $i\mapsto3$. Under the first map
$2+4i$ vanishes, while the second sends it to $4$ and sends the shift
$2+2i$ to $3$. The second component of $T_{15C}(n-1)$ is therefore
$T_{15A}(n-1)$ modulo $5$. The product is nonzero exactly under
the same digit condition. In both cases the units digit of $n-1$
is $0$ or $1$, which ensures $5\nmid n$.

\subsection{Binary weights}
For the small-prime calculations we record all the needed finite
data. Each line lists the nonzero weights $c_{2u}$ for $u\ge1$
modulo the specified modulus. The notation $(u,v)$ means $c_{2u}=v$
in that quotient. Here $r=\sqrt2$.
\[
\begin{array}{c|c|l}
 B&2^h&(u,c_{2u})\\ \hline
 14A&16&(1,8),(2,8),(3,8)\\
 14B&16&(1,12)\\
 14C&64&(1,60+28r),(2,56+32r),(3,16+32r),(4,32)\\
 &&(5,32+32r),(6,32+32r),(7,32)\\
 15A&8&(1,4)\\
 15B&32&(2,16)\\
 15C&8&(1,4+6i),(2,4),(3,4)
\end{array}
\]
All entries can be obtained by the following finite prescription.
Compute the $A$ sequence by \eqref{eq:recmodel} through
$2^h-1$, form $B_j$ by the binomial shift, and reduce both coordinates
modulo $2^h$. Starting with $c_0=1$, use \eqref{triangular} in
increasing order to the same bound. For example, at $14C$ one finds
$B_1=-4+4r$, $B_2=56-32r$, whence $c_2=B_2-B_1=60-36r$.
Likewise $c_4=B_4-B_2\equiv48-(56+32r)=56+32r\pmod{64}$.
By Theorem~\ref{thm:finite} these ranges suffice.

The sequences $14A,14B,15A,15B$ are odd at every index by Lucas
factorization. For $14A$, \eqref{eq:prefix} gives $8$ times the
sum of the indicator of odd $n$ and the indicators of the two
residues $2,3$ modulo four. Reducing modulo $16$ gives the assertion.
For $14B$, both $c_2=12$ and $c_3=4$ vanish modulo $4$, and
\eqref{cost} removes all longer blocks at that precision. Thus
$B_m\equiv1$ modulo $4$ for every $m$, yielding $12$ on odd indices.
For $15A$ the only contributing prefix requires $n$ odd, and for
$15B$ it requires $n\equiv2\pmod4$. Their factors $4,16$ require
only the parity of the suffix.

For $14C$ the only nonzero positive-index weights modulo $16$ are
\[
 (m,c_m)=(1,12+4r),(2,12+12r),(3,8),(4,8).
\]
All are divisible by four. A product containing two such blocks
vanishes modulo $16$. For a positive canonical word the last block
must contain the most significant digit, so all preceding blocks
are singleton zeros. Consequently
\[
 B_m\equiv\sum_{j\ge0,\ 2^j\mid m}c_{m/2^j}\pmod{16}\qquad(m>0).
\]
At $m=2$ the sum is $8$ modulo $16$. For $m=2^j$, $j\ge2$, it is
$8+8=0$. Thus the only nonzero cases for $m>0$ are
$B_1\equiv12+4r$, $B_2\equiv8$ and $B_{3\cdot2^j}\equiv8$ for
$j\ge0$. In \eqref{eq:prefix} the prefixes with $u\ge4$ have weights
divisible by $32$ and require a zero suffix to survive. The weights
for $u=2,3$ are divisible by eight and sixteen respectively, so
their suffix must have value at most one. For $n\ge8$ only odd $n$
with $u=1$ remain. The suffix $(n-1)/2$ must then equal $3\cdot2^j$
with $j\ge1$. Its contribution is
$8(60+28r)\equiv32+32r\pmod{64}$. For $1\le n\le7$ substitution
gives, in order,
\[
 60+28r,\quad56+32r,\quad32r,\quad32,\quad0,\quad0,\quad32r .
\]
This proves \eqref{eq:14c} and completes Theorem~\ref{thm:14}.

For $15C$ the only nonzero positive-index weights modulo four are
$c_1=2+2i$ and $c_2=2i$. Again at most one such block contributes
in a product, so $B_1\equiv2+2i$ and $B_{2^j}\equiv2$ for $j\ge1$,
with all other positive terms zero modulo four. In \eqref{eq:prefix}
the weights $c_4,c_6$ require zero suffix and contribute $4$ at
$n=2,3$ respectively. The $c_2$ term contributes $4+6i$ at $n=1$,
$(4+6i)(2+2i)\equiv4+4i$ at $n=3$, and $2(4+6i)\equiv4i$ at
$n=1+2^j$ with $j\ge2$. This yields the binary assertion of
Theorem~\ref{thm:15}.

\subsection{The ternary exceptions}
For $15A$ and $15B$, compute the weights through $26$ by the same
prescription in base three. The only nonzero $c_{3u}$ with $u>0$
modulo $27$, and the only nonzero $c_m$ with $m>0$ modulo $9$, are
\[
\begin{array}{c|l|l}
 B &(u,c_{3u}\bmod27)&(m,c_m\bmod9)\\ \hline
 15A &(1,21),(2,18),(4,9)&(1,3),(2,6),(3,3)\\
 15B &(1,6),(4,9)&(2,6),(3,6)
\end{array}
\]
In both rows $B_m\equiv0\pmod3$ for every $m>0$. Modulo nine
we can use only one positive block. Summing over the possible
preceding zero digits gives $B_1\equiv3,0$ in the two rows, respectively,
and in both rows $B_m\equiv6$ for $m=2\cdot3^j$ with $j\ge0$ or
$m=3^j$ with $j\ge1$. All other positive values vanish modulo nine.
For $n\equiv1\pmod3$ the first term is $21B_{(n-1)/3}$ or
$6B_{(n-1)/3}$, and the $u=4$ term contributes an additional nine
only at $n=4$. At that index the totals are $21\cdot3+9\equiv18$
and $6\cdot0+9=9$ modulo $27$. For the larger surviving suffixes the
products are $21\cdot6\equiv18$ and $6\cdot6\equiv9$ modulo $27$.
For $n\equiv2\pmod3$ only $15A$ can contribute, with $18$ at $n=2$.
This proves both rational ternary formulas.

For $15C$, write $\alpha=2+2i$ in $\F_3[i]$. One has
$B_0=1$, $B_1=\alpha$ and $B_2=\alpha^2+6\equiv\alpha^2$.
For a digit $d<3$, the unit box gives $\Cart_3(g^d)=B_d$.
Reduction of $g^3$ cubes each coefficient and triples each exponent,
so $B_{3m+d}\equiv B_m^3 B_d\pmod3$. Induction gives
$B_n\equiv\alpha^n$. Since $\alpha^2=2i$ and $\alpha^4=-1$,
the eight values of $\alpha^{3n}-\alpha^n$ in order from $n=0$
are $0,2i,2i,i,0,i,i,2i$. This completes Theorem~\ref{thm:15}.

\section{The cubic lattice and Cooper's level 24}\label{sec:level24}

Write $U_n=T_{24}(n)$ for the sequence in \cite[Table~7, equation~(9.1)]{Cooper}.
In this case a shift by two reduces the period to the simple cubic lattice.
We give the reduction explicitly, since both the shape of the Newton polytope
and the value of its constant coefficient enter the congruences.

\begin{theorem}[Cooper's Conjecture 11.6]\label{th:level24}
Put $D_p(n)=U_{pn}-U_n$. For every prime $p$ and every $n\ge1$,
\[
 D_p(n)\equiv nU_{n-1}(U_p-2)\pmod{p^2}.
\]
In particular, $p^2\mid D_p(n)$ for all $n\ge1$ if
$p\in\{2,89,179,643\}$. The two small-prime rules are
\begin{align*}
 D_2(n)&\equiv
 \begin{cases}
  8 & n=1,\\
 16 & n=1+2^j,\quad j\ge0,\\
  0 & \text{otherwise}
 \end{cases}\pmod{32},\\
 D_3(n)&\equiv 6n(-1)^{n-1}\pmod9 .
\end{align*}
Thus every binary exception allowed in the conjecture occurs.
\end{theorem}

\subsection{Identification of the period}
Consider
\[
 g=2+x+x^{-1}+y+y^{-1}+z+z^{-1},\qquad b_n=\CT g^n.
\]
Expanding the exponential and taking constant terms independently in the
three variables gives an identity of formal power series
\[
 Y(t)=\sum_{n\ge0}b_n\frac{t^n}{n!}=e^{2t}h(t)^3,\qquad
 h(t)=\sum_{k\ge0}\frac{t^{2k}}{k!^2}.
\]
Indeed, the constant term in $e^{tx}e^{t/x}$ pairs equal indices.
With $\theta=t\,d/dt$ the coefficient identity
$(2k)^2/k!^2=4/(k-1)!^2$ for $k\ge1$ gives $\theta^2h=4t^2h$.
Set $H_j=h^{3-j}(\theta h)^j$ for $0\le j\le3$. The product rule gives
\begin{align*}
 \theta H_0&=3H_1,&
 \theta H_1&=2H_2+4t^2H_0,\\
 \theta H_2&=H_3+8t^2H_1,&
 \theta H_3&=12t^2H_2 .
\end{align*}
It follows that
\[
 6H_2=(\theta^2-12t^2)H_0,\qquad
 6H_3=\big(\theta^3-t^2(28\theta+24)\big)H_0.
\]
Differentiating the second equality and using the fourth differential
identity yields
\[
 \big(\theta^4-t^2(40\theta^2+80\theta+48)+144t^4\big)H_0=0.
\]
Since $H_0=e^{-2t}Y$, replace $\theta$ by $\theta-2t$ and move every $t$
to the left using $\theta t^j=t^j(\theta+j)$. For instance,
$(\theta-2t)^2=\theta^2-2t(2\theta+1)+4t^2$. Collecting powers of $t$ gives
\[
 \Big(\theta^4-2t(2\theta+1)(2\theta^2+2\theta+1)
        -4t^2\big(4(\theta+1)^2+1\big)+64t^3(2\theta+3)\Big)Y=0.
\]
In degree $n+1$, multiplication by $n!$ gives
\begin{equation}\label{eq:level24rec}
\begin{aligned}
 (n+1)^3 b_{n+1}
  ={}&2(2n+1)(2n^2+2n+1)b_n+4n(4n^2+1)b_{n-1}\\
     &-64n(n-1)(2n-1)b_{n-2}.
\end{aligned}
\end{equation}
Missing terms have value zero. This is Cooper's recurrence with $b_0=1$,
whence $b_n=U_n$ by induction. Since $\supp g\subset[-1,1]^3$,
for $0\le d<p$ the support of $g^d$ lies in $[-d,d]^3$.
Thus $\Cart_p(g^d)=U_d$ and
\[
 U_{pm+d}=\CT\big((g^p)^m g^d\big)
 \equiv\CT\big(g^m\Cart_p(g^d)\big)=U_m U_d\pmod p .
\]
Iteration recovers \cite[Conjecture~9.1]{Cooper} at every prime.

\subsection{The odd primes and the binary exceptions}
\begin{proof}[Proof of Theorem~\ref{th:level24}]
The polytope of $g$ is the unit ball of the $\ell^1$ norm in three
dimensions. Its six nonzero lattice points are precisely its vertices
and have coefficient one. Proposition~\ref{general} therefore gives
the formula for $D_p(n)$. The required residues are
\[
\begin{array}{c|rrrr}
 p&2&89&179&643\\ \hline
 U_p\bmod p^3&2&380210&3556553&135611274\\
 (U_p-2)/p^2\bmod p &0&48&111&328
\end{array}
\]
For an exact reproduction start with $u_{-2}=u_{-1}=0$, $u_0=1$.
For $n=0,\ldots,642$, form the right side of \eqref{eq:level24rec}
using $u$ and divide it in $\Z$ by $(n+1)^3$. The period formula
proves exact divisibility at each step. Reduce $u_p$ only after
the division. The supplementary script \texttt{level24.py} also checks
the table using the product $e^{2t}h^3$.

At $p=3$ the first values are $1,2,10,44$. For the three digits, $U_d\equiv(-1)^d$
modulo $3$. Since $3^j$ is odd, the digit sum has the parity of $n$
and $U_n\equiv(-1)^n\pmod3$. Now $U_3-2=42\equiv6\pmod9$ gives
the stated rule. Substitution of $n=0,1,\ldots,5$ modulo $6$
gives respectively $0,6,6,0,3,3$ modulo $9$.

For $p=2$ apply \eqref{triangular} with $T(m)$ replaced by $U_m$.
Modulo $32$, all canonical weights of length greater than five vanish
by \eqref{cost}. For the shorter words one obtains
\[
\begin{array}{c|rrrrrr|c}
 m&0&1&2&3&4&5&6\le m<32\\ \hline
 c_m\bmod32 &1&2&8&8&16&16&0 .
\end{array}
\]
For example $c_2=10-2=8$, $c_3=44-2\cdot2=40$,
$c_4=250-10=240$, and $c_5=1412-2\cdot10=1392$.
For each $6\le m<32$ the same computation consists of subtracting
from $U_m$ the already computed weights times their suffix values as
in \eqref{triangular}. The script checks all these subtractions.

Modulo $4$ only the single digits contribute, so
$U_m\equiv2^{\wt(m)}\pmod4$, where $\wt(m)$ counts binary ones.
For $2n$, the leading block in units-first order is even. The singleton
zero contributes $U_n$ and the other two possible blocks have values
$2$ and $4$, respectively. Thus
\[
 D_2(n)\equiv
  8\,\ind_{n\ {\rm odd}}\,U_{\lfloor n/2\rfloor}
  +16\,\ind_{n\equiv2\bmod4}\,U_{\lfloor n/4\rfloor}
   \pmod{32}.
\]
For odd $n$ the first term survives exactly when the suffix is zero
or a power of two. These cases give $n=1$ and $n=1+2^j$ with $j\ge1$.
For even $n$ the second term survives only at $n=2$, accounting for $j=0$.
\end{proof}

\subsection{The leading constant in Cooper's Table 8}
The same period proves the level-24 prediction in \cite[Table~8]{Cooper}.
In fact, for positive $n$ tending to infinity,
\begin{equation}\label{eq:level24asymp}
 U_n=\frac{\sqrt8}{\pi^{3/2}}\,\frac{8^n}{n^{3/2}}
 \left(1-\frac{3}{8n}+O(n^{-2})\right).
\end{equation}
To see this, integrate $g^n$ on the unit torus. With
$\phi(u)=(2+2\sum_{j=1}^3\cos u_j)/8$ one has
\[
 \frac{U_n}{8^n}=(2\pi)^{-3}\int_{[-\pi,\pi]^3}\phi(u)^n\,du.
\]
The minimum is $-1/2$, and the unique maximum $1$ occurs at the origin.
Outside a fixed small ball the integral is exponentially small. Near zero,
\[
 \log\phi(u)=-\frac{|u|^2}{8}
       +\frac{\sum_j u_j^4}{96}-\frac{|u|^4}{128}+O(|u|^6).
\]
Set $u=2v/\sqrt n$. On $|v|\le n^{1/12}$ the integrand becomes
\[
 e^{-|v|^2/2}
 \left(1+\frac1n\left(\frac{\sum_jv_j^4}{6}-\frac{|v|^4}{8}\right)
  +O\left(\frac{|v|^6+|v|^8}{n^2}\right)\right).
\]
The Taylor remainder is uniform there since $|v|^4/n$ tends uniformly
to zero. On the rest of the small ball the bound
$\log\phi(u)\le-|u|^2/16$ makes the omitted Gaussian tail smaller
than every power of $1/n$. For a standard Gaussian vector in three
dimensions, $\mathbb E\sum_jv_j^4=9$ and
$\mathbb E|v|^4=9+2\cdot3=15$. The correction is
$9/6-15/8=-3/8$, and the Jacobian times the Gaussian integral gives
$8n^{-3/2}(2\pi)^{-3/2}$. This proves \eqref{eq:level24asymp}.

\section{The asymptotic constants in Cooper's Table 8}\label{sec:asymptotics}

The period models also determine the constants conjectured in
\cite[Table~8]{Cooper}. Two negative growth rates require separate
arguments. At level~14 a change of variables reveals two maxima of the
absolute value. At level~15 the derivative of a modular form at a fixed
point determines the coefficient of a square root.

\begin{theorem}\label{th:table8}
For each row of \cite[Table~7]{Cooper}, with parameters $(a,b,c,d,e)$,
the corresponding sequence $V_n$ satisfies
\begin{equation}\label{eq:table8}
 V_n=C R^n n^{-3/2}\left(1+\frac{\beta}{n}+O(n^{-2})\right),\qquad
 \beta=-\frac{(a+8b)R^2+(6c+4d)R+25e}{8(aR^2+cR+3e)}.
\end{equation}
Write $s=\sqrt2$, let $r>1$ solve $2r^3-2r-1=0$ and put
\[
 H_{11}=4(r+1)^4(r^3+r+1)/r^4,\qquad H_{14}=2(16+11s).
\]
The constants are as follows. The two signs on the $14C$ rows specify
the sign of $\sqrt2$ in the parameters. Complex powers use the principal
branch.
\[
\begin{array}{c|c|c}
 \text{Sequence}&R & \pi^{3/2} C\\ \hline
 11 & 4r+8+4/r+1/r^2 & R^{3/2}/\sqrt{8H_{11}}\\
 14A &5+4s & R^{3/2}/\sqrt{8H_{14}}\\
 14B &9+4s & R^{3/2}/\sqrt{8H_{14}}\\
 14C,\ + &8s & R^{3/2}/\sqrt{8H_{14}}\\
 14C,\ - &-9-4s & |R|^{3/2}/\sqrt{28}\\
 15A &12 &R^{3/2}/20\\
 15B &-12 &12\sqrt3\\
 15C,\ \pm &11\pm2i & R^{3/2}/20\\
 24 &8 &\sqrt8
\end{array}
\]
\end{theorem}

\subsection{Local expansions and the first correction}
Write $F(z)=\sum_{n\ge0}V_nz^n$ and $\theta=z\,d/dz$. Multiplying
Cooper's recurrence by $z^{n+1}$ and summing gives
\begin{align*}
 0={}&\big[\theta^3-z(2\theta+1)(a\theta^2+a\theta+b)\\
 &\hspace{6mm}-z^2(\theta+1)(c(\theta+1)^2+d)
 -ez^3(\theta+2)(2\theta+3)(\theta+1)\big]F .
\end{align*}
The top coefficients in descending powers of $\theta$ are
$G(z)=1-2az-cz^2-2ez^3$ and $\tfrac32 zG'(z)$.
In each row $z_0=1/R$ is the unique root of smallest modulus and it
is simple. For clarity, the reciprocal roots at level~14 are obtained
by adding $b$ to $4\pm4s,-5,-1$, omitting a zero, and at level~15 by
adding $b$ to $9,-3,-2\pm2i$, again omitting zero.
At level~11 the reciprocal polynomial is $R^3-20R^2+56R-44$,
with its real root in $(16,17)$ and a conjugate pair of modulus
$\sqrt{44/R}$. At level~24 the reciprocal roots are $8,4,-4$.

In ordinary derivatives the coefficient of $F'''$ has a simple zero
at $z_0$, and the coefficient of $F''$ there equals $3/2$ times
the derivative of the leading coefficient. The indicial polynomial
is therefore proportional to $\lambda(\lambda-1)(\lambda-1/2)$.
The analytic solutions have two free Taylor coefficients, since
at every integer $\lambda\ge2$ the coefficient determining the next
term is nonzero. The third Frobenius solution is a square root times
an analytic function. Thus the continuation from zero has the form
\begin{equation}\label{eq:local8}
 F(z)=A(z)+(1-z/z_0)^{1/2}B(z),
\end{equation}
where $A,B$ are analytic locally and the square root is positive
on the radial approach $z=t z_0$, $0<t<1$. The differential equation
continues the solution to a slightly larger disc slit outwards at
$z_0$. The regular solution at zero removes the apparent obstruction
there for this branch. Singularity analysis \cite[Chapter~VI]{FStransfer}
gives $C=-B(z_0)/(2\sqrt\pi)$ and a full expansion in powers of $1/n$
when $B(z_0)\ne0$. In the cases proved by torus integration below,
the nonzero leading limit itself forces $B(z_0)\ne0$.

To obtain the correction, divide the recurrence for $n^3V_n$ by
$n^3V_n$ and use, for $j=1,2,3$,
\[
 \frac{V_{n-j}}{V_n}=R^{-j}\left(
 1+\frac{3j}{2n}+\frac{15j^2/8+j\beta}{n^2}+O(n^{-3})\right).
\]
For a direct check put $u=1/n$. In the shifted recurrence the
multipliers of $V_{n-j}/V_n$ after division by $n^3$ are
\[
\begin{array}{c|l}
 j &\text{multiplier through degree two}\\ \hline
1&(2-u)(a-au+bu^2)=2a-3au+(a+2b)u^2+O(u^3)\\
2&(1-u)(c(1-u)^2+du^2)=c-3cu+(3c+d)u^2+O(u^3)\\
3&e(1-u)(2-3u)(1-2u)=2e-9eu+13eu^2+O(u^3).
\end{array}
\]
The constant terms sum to $2a/R+c/R^2+2e/R^3=1$.
For each row the linear coefficient is $-3j/2$ times its
constant, so it cancels the linear term of the ratio.
The three quadratic coefficients, before including $R^{-j}$,
are respectively $a/4+2b+2a\beta$, $3c/2+d+2c\beta$ and
$25e/4+6e\beta$. Their sum with the corresponding factors, after
multiplication by $4R^3$, gives
\[
 0=8\beta(aR^2+cR+3e)+(a+8b)R^2+(6c+4d)R+25e .
\]
The denominator is nonzero since $z_0$ is simple. This recovers the
correction proposed in \cite[Theorem~10.1 and Table~8]{Cooper}.

\subsection{Positive coefficients and a change of radius}
Here $f$ again denotes \eqref{pol}. Let $P(X)=\sum_v p_vX^v$ be one of $f$, $b+Q_{14}$ with $b>0$,
or $3+Q_{15}$, as in Proposition~\ref{prop:models} and the level-11
model. Fix a positive vector $u$ and set
\[
 R=P(u),\qquad \sum_v p_v u^v v=0,\qquad
 M=\sum_v p_v u^v vv^{\mathsf T}.
\]
The middle equation is the condition imposed on $u$. On the torus
$X_j=u_j e^{it_j}$, the constant monomial and the three coordinate
monomials have positive coefficients. Thus $|P(X)|\le R$, with equality
only at $t=0$ modulo $2\pi$. The same monomials make $M$ positive
definite. Expanding the finite sum gives
\[
 P(X)/R=1-t^{\mathsf T}Mt/(2R)+O(|t|^3).
\]
After scaling $t=v/\sqrt n$, the integrand $(P(X)/R)^n$ converges
to $\exp(-v^{\mathsf T}Mv/(2R))$. Its modulus near zero is bounded by
$\exp(-c_0|v|^2)$ for some $c_0>0$ by positive definiteness. Compactness
bounds the remaining contribution exponentially. Gaussian integration
therefore yields
\begin{equation}\label{eq:pos8}
 \CT P^n\sim R^n n^{-3/2}\frac{R^{3/2}}{(2\pi)^{3/2}\sqrt{\det M}} .
\end{equation}

For $f$ the vector $(r,r,r)$ satisfies the middle equation by
$2r^3-2r-1=0$. For example its first coordinate is
$2r-2/r-1/r^2$ and the third is zero by cancellation.
Writing $h=(r+1)^2/r$, one obtains
\[
 M=\begin{pmatrix}
 2r+2+2/r+1/r^2&r+1/r+1/r^2&-h\\
 r+1/r+1/r^2&2r+2+2/r+1/r^2&-h\\
 -h&-h&2h
 \end{pmatrix},\qquad \det M=H_{11}.
\]
In the notation of Cooper's Table~8, $x^2=R/(8H_{11})$. Substitution
of $R$ and $H_{11}$ and reduction by $2r^3=2r+1$ give
$11264x^6+928x^2-11=0$. The left side is strictly increasing on
the positive axis, so the specified positive value is unambiguous.

For $Q_{14}$ and $Q_{15}$ take $(1/s,1,1)$ and $(1,1,1/2)$,
respectively. Summing the exponent vectors with these weights gives
zero. For example the first component for $Q_{14}$ is
$4/s-2s=0$, and for $Q_{15}$ it is $1-1+1/2+1/2-1=0$.
The second-moment matrices are
\[
 M_{14}=\begin{pmatrix}
 4s&2s&2s\\2s&2+2s&3s/2\\2s&3s/2&2+2s
 \end{pmatrix},\qquad
 M_{15}=\begin{pmatrix}
 4&3/2&1\\3/2&4&1\\1&1&4
 \end{pmatrix}.
\]
Their determinants are $H_{14}$ and $50$. The corresponding values of
the centered polynomials are $4+4s$ and $9$. Equation~\eqref{eq:pos8}
proves all the positive cases other than level~24, which was treated
in \eqref{eq:level24asymp}.

For the complex shifts at level~15 let $F_A$ be the series of $15A$,
$\delta=-1\pm2i$ and $R=12+\delta$. The binomial theorem gives
\[
 F_{C}(z)=\frac{1}{1-\delta z}
 F_A\left(\frac{z}{1-\delta z}\right),\qquad
 1-\frac{12z}{1-\delta z}=\frac{1-Rz}{1-\delta z}.
\]
For $z=t/R$, $0\le t<1$, one has $|12+(1-t)\delta|>12t$,
so the argument stays in the convergence disc of $F_A$. The factor
multiplying the square-root coefficient at $z=1/R$ is
$(1-\delta/R)^{-3/2}=(R/12)^{3/2}$. Continuation along this segment
fixes its principal branch. This proves both complex rows.

\subsection{The negative embedding at level 14}
Put $b=-4-4s$ and $S=5-b$. Separate the $x$ terms as
\[
 Q_{14}=x(1+y)(1+z)+x^{-1}(1+(yz)^{-1})+y+y^{-1}+z+z^{-1}.
\]
For fixed $y,z$, replacing $Ax+B/x$ by
$2\sqrt{AB}\cos w$ and averaging in $w$ preserves the constant term
of every power. Indeed, odd powers average to zero and the $2j$th
power gives $\binom{2j}{j}(AB)^j$ on both sides. Parametrize
$y=e^{i(u+v)}$, $z=e^{i(u-v)}$ with
$-\pi/2\le u\le\pi/2$ and $-\pi\le v\le\pi$.
This covers the two-torus once up to boundary identifications, with
Jacobian $2$. Put $a_0=\cos u$, $d_0=\cos v$ and $J=a_0(a_0+d_0)$.
Then $AB=4J$ and the integrand for the threefold average is
\[
 P^n,\qquad P=b+4a_0d_0+4\sqrt J\cos w .
\]
For $J<0$, taking the imaginary square root gives
\[
 |P|^2\le(b-4a_0)^2+16a_0(1-a_0)\le(b-4)^2<S^2.
\]
Here $0\le a_0\le1$ and $-1\le d_0<-a_0$.
For $J\ge0$ the upper bound $P\le b+4+4s=0$ holds, and
\[
 P+S=(2\sqrt J-1)^2+4(1-a_0^2)+4\sqrt J(1+\cos w).
\]
Hence equality $|P|=S$ holds exactly at $u=0$,
$v=v_0=\pm\arccos(-3/4)$, $w=\pi$ modulo $2\pi$. Taking
$w$ in $[0,2\pi]$ places the two points inside the domain.
Since $\partial_vJ=-\sin v_0$ there, the quadratic part of $P+S$ is
\[
 4u^2+\frac74(v-v_0)^2+(w-\pi)^2.
\]
Its Hessian determinant equals $8\cdot(7/2)\cdot2=56$.
The Gaussian limit at each point is the one in \eqref{eq:pos8} with
$R$ replaced by $S$ for $-P$. Both points and the Jacobian contribute
a factor $4$. This yields $R=-S$ and
$\pi^{3/2}C=4S^{3/2}/\sqrt{8\cdot56}=S^{3/2}/\sqrt{28}$.

\subsection{A shifted Fricke involution at level 15}
For $15B$ write $q=e^{2\pi i\tau}$, $\eta_m=\eta(m\tau)$ and put
\[
 w=\frac{\eta_3^2\eta_{15}^2}{\eta_1^2\eta_5^2},\qquad
 E=\eta_1\eta_3\eta_5\eta_{15},\qquad
 X=\frac{w}{(1-3w)^2},\qquad Z=E/X .
\]
Cooper's equations (8.1), (8.3), (8.6) and Theorem~8.1
with $\epsilon=-11$ give $Z=F(X)$ near $q=0$ and
\begin{equation}\label{eq:frickeder}
 (X'(\tau))^2=(2\pi iXZ)^2(1+12X)K(X),\qquad
 K(X)=1+22X+125X^2.
\end{equation}
Here $1/X=1/w+9w-6$ follows from (8.3).

The map $\gamma\tau=(15\tau-8)/(30\tau-15)$ is the composition of
$W\tau=-1/(15\tau)$ with the matrix
$\bigl(\begin{smallmatrix}8&1\\15&2\end{smallmatrix}\bigr)$ acting
after $W$. Its fixed point in the upper half-plane is
$\tau_0=1/2+i/(2\sqrt{15})$. We claim
\begin{equation}\label{eq:Fricke8}
 w(\gamma\tau)=\frac1{9w(\tau)},\qquad
 E(\gamma\tau)=-\frac{(30\tau-15)^2}{15}E(\tau).
\end{equation}
For $W$ these laws with factors $1/(9w)$ and $-15\tau^2 E$
follow by substituting
$\eta(-1/z)=\sqrt{-iz}\,\eta(z)$ in the four factors.
For the second matrix and $m\mid15$ the transformation of $\eta_m$
uses $\bigl(\begin{smallmatrix}8&m\\15/m&2\end{smallmatrix}\bigr)$
acting on $m\tau$. With $k=15/m$ the Dedekind formula
\cite[Theorem~3.4]{ApostolEta} gives the multiplier
\[
 (15\tau+2)^{1/2}\exp\!\left(\pi i
 \left(\frac{10}{12k}-s(2,k)-\frac14\right)\right).
\]
For $k=15,5,3,1$ the Dedekind sums are, respectively,
$7/18,0,-1/18,0$, obtained by summing
$(j/k-1/2)(\{2j/k\}-1/2)$ for $1\le j<k$.
The four exponents in parentheses are $-7/12,-1/12,1/12,7/12$.
Their sum is zero and twice the numerator-minus-denominator
combination for $w$ is $2$. Thus this second transformation fixes
$w$ and multiplies $E$ by $(15\tau+2)^2$, proving \eqref{eq:Fricke8}.

On $\tau=1/2+iy$ the eta products give $w<0$ and $E<0$ because
both products have leading term $q<0$ and all remaining real product
factors are positive. Thus $w(\tau_0)=-1/3$, $X(\tau_0)=-1/12=z_0$.
To check the branch, use
\[
 1+12X=\frac{(1+3w)^2}{(1-3w)^2},\qquad
 X'=\frac{1+3w}{(1-3w)^3}w'.
\]
Cancellation in \eqref{eq:frickeder} gives
$(w')^2=(2\pi iE)^2(1-3w)^4K(X)$, including at $w=-1/3$
by continuity. The quadratic $K$ is strictly positive on the real
axis. Thus $w$ has no turning point along this line, and as $y$
decreases from infinity to $\Im\tau_0$, $X$ approaches $z_0$ through
$(z_0,0)$. Throughout that interval the germ $Z=F(X)$ is the one
defined by the generating series.

Since $\gamma'(\tau_0)=-1$, logarithmic differentiation of the second
identity in \eqref{eq:Fricke8} yields
\[
 \frac{Z'(\tau_0)}{Z(\tau_0)}
 =\frac{E'(\tau_0)}{E(\tau_0)}
 =-\frac{30}{30\tau_0-15}=2i\sqrt{15}.
\]
We used $X'(\tau_0)=0$. Let $\xi=\sqrt{1+12X}=(1+3w)/(1-3w)$
on this approach. The sign of $X'$ in \eqref{eq:frickeder}
is fixed by $X=q+O(q^2)$, so that $X'=2\pi iXZ\xi\sqrt{K(X)}$.
Consequently
\[
 \xi'(\tau_0)=-\pi i Z(\tau_0)\sqrt{K(z_0)},\qquad K(z_0)=5/144.
\]
By \eqref{eq:local8} the square-root coefficient is therefore
\[
 B(z_0)=\frac{Z'(\tau_0)}{\xi'(\tau_0)}
       =-\frac{2\sqrt{15}}{\pi\sqrt{5/144}}
       =-\frac{24\sqrt3}{\pi}.
\]
This gives $C=12\sqrt3/\pi^{3/2}$ and completes the proof of
Theorem~\ref{th:table8}.

\subsection{O'Brien's Conjecture 8.1 and Question 10.2}\label{sec:aq7}
The same modular derivative method evaluates the constant for
$c_7(n)=t_7(n)$ in \cite[Conjecture~8.1 and Question~10.2]{OB}.
Put
\[
 G_7=\prod_{a\in\{1,2,4\}}
   \frac{\Gamma(a/7)}{\Gamma(1-a/7)},\qquad
 C_7=\frac{\sqrt6\,7^{1/4}}{4\pi\sqrt{G_7}} .
\]
\begin{theorem}\label{th:aq7}
There is an asymptotic expansion to all orders whose first terms are
\[
 t_7(n)=C_7\frac{27^n}{n^{3/2}}
 \left(1-\frac{215}{1008n}-\frac{1265}{290304n^2}
          +\frac{4683055}{877879296n^3}+O(n^{-4})\right).
\]
\end{theorem}
\begin{proof}
In the notation of Theorem~\ref{th:113} at level seven,
\eqref{eq:w1curve} gives
\[
 (D\log X)^2=f^4(1-27X)(1+X),\qquad f(\tau)=h(X(\tau)),
 \quad h(x)=\sum_{n\ge0}t_7(n)x^n .
\]
The second identity initially holds near infinity. On $\tau=iy$,
$y>0$, both $f$ and $X$ are positive by their series and product
expressions. The Fricke involution fixes $\tau_0=i/\sqrt7$
and gives $X'(\tau_0)=0$, so $X(\tau_0)=1/27$. This is the first
critical value reached from the cusp. Indeed all critical points on
this line have this same value and are strict local maxima of $X(iy)$.
To verify the latter assertion, write $1-27X(iy)$ locally as a power
of $y-y_0$ times a nonzero analytic factor. The squared derivative
equation forces the order $m$ to satisfy $2m-2=m$, and the factor
is positive by that equation. Two such maxima would force a minimum
between them. Thus the radial branch reaches $\tau_0$ with
$\xi=\sqrt{1-27X}$ positive before arrival.

Write $f_*=f(\tau_0)$. Differentiating
$f(-1/(7\tau))=-i\sqrt7\,\tau f(\tau)$ at its fixed point and
using the derivative equation with its sign fixed at the cusp gives
\[
 f'(\tau_0)=\frac{i\sqrt7}{2}f_*,
 \qquad
 \xi'(\tau_0)=-\pi i f_*^2\sqrt{28/27}.
\]
The local inverse in the variable $\xi$ is analytic, and the coefficient
of $\xi$ in $h$ is $-3\sqrt3/(4\pi f_*)$.
For completeness, the recurrence in \cite[equation~(6.5)]{OB}
translates to
\[
 \big[\theta^2-x(26\theta^2+13\theta+2)
       -3x^2(3\theta+2)(3\theta+1)\big]h=0,\qquad
 \theta=x\,d/dx.
\]
Its leading polynomial is $(1-27x)(1+x)$. Thus $1/27$ is the only
singularity on the first circle, and the same slit-disc transfer as
in \eqref{eq:local8} gives $C_7=3\sqrt3/(8\pi^{3/2}f_*)$ with a full
expansion. To compute the correction terms put $t=1/n$,
$B(t)=1+\sum_{j\ge1}b_jt^j$. The recurrence gives the formal identity
\[
\begin{aligned}
 B(t)={}&\frac{26-39t+15t^2}{27}(1-t)^{-3/2}
           B\left(\frac{t}{1-t}\right)\\
       &+\frac{3(3-4t)(3-5t)}{729}(1-2t)^{-3/2}
           B\left(\frac{t}{1-2t}\right).
\end{aligned}
\]
Using $(1-kt)^{-3/2-j}$ for each shifted term and comparing degrees
$2,3,4$ successively yields
$1008b_1+215=0$, $290304b_2+1265=0$ and
$877879296b_3-4683055=0$.

It remains to evaluate $f_*$. From $X(\tau_0)=1/27$ and eta inversion
we have $f_*=3\eta(i/\sqrt7)\eta(i\sqrt7)=3\,7^{1/4}\eta(i\sqrt7)^2$.
We detail the conversion to gamma values. For $y>0$ consider
\[
 Z_y(s)=y^s\!\!\sum_{(m,n)\in\Z^2\setminus\{(0,0)\}}
                (m^2+y^2n^2)^{-s}\qquad(\Re s>1).
\]
The derivative form of Kronecker's limit formula here is
\begin{equation}\label{eq:kr7}
 Z_y'(0)=-2\log\big(2\pi\sqrt y\,\eta(iy)^2\big).
\end{equation}
Indeed, splitting off $n=0$, using the Mellin integral for the
remaining terms and summing the Gaussian in $m$ by Poisson summation
gives
\begin{align*}
 Z_y(s)={}&2y^s\zeta(2s)
   +2\sqrt\pi\, y^{1-s}\frac{\Gamma(s-1/2)}{\Gamma(s)}\zeta(2s-1)\\
 &+\frac{4\sqrt\pi\, y^s}{\Gamma(s)}
 \sum_{n,k\ge1}\int_0^\infty t^{s-3/2}
                 e^{-n^2y^2t-\pi^2k^2/t}\,dt .
\end{align*}
The integrals sum locally uniformly near zero in $s$. Splitting
the exponent in half gives the summable bound $e^{-\pi nky}$
times an integral bounded using $n,k\ge1$.
At $s=0$ the integral is $e^{-2\pi nky}/(\sqrt\pi k)$ by the
Gaussian integral. The three derivatives are
$-\log y-2\log(2\pi)$, $\pi y/3$ and
$-4\sum_{n\ge1}\log(1-e^{-2\pi ny})$, proving \eqref{eq:kr7}.

Now let $y=\sqrt7$ and $\chi(a)=(\frac a7)$. The field
$\mathbb Q(\sqrt{-7})$ has class number one by the Minkowski
bound $2\sqrt7/\pi<2$, and its only units are $\pm1$.
In its ring of integers $\mathcal O=\Z[(1+\sqrt{-7})/2]$,
the prime $2$ splits since $X^2-X+2$ has distinct roots modulo $2$.
The elements of $\Z[\sqrt{-7}]=\Z+2\mathcal O$ map to the diagonal
in $\mathcal O/2\mathcal O=\F_2\times\F_2$. Their residues are
$(1,1)$, corresponding to odd norm, or $(0,0)$, corresponding to
multiples of $2$. Removing the two Euler factors above $2$ for the
first set and scaling the norm by $4$ for the second gives
\[
 Z_{\sqrt7}(s)=2\,7^{s/2}\zeta(s)L(s,\chi)
   \big((1-2^{-s})^2+4^{-s}\big).
\]
The expression $L(s,\chi)=7^{-s}\sum_{a=1}^{6}\chi(a)\zeta(s,a/7)$
and the classical Hurwitz values $\zeta(0,u)=1/2-u$ and
$\zeta'(0,u)=\log\Gamma(u)-\tfrac12\log(2\pi)$ yield
$L(0,\chi)=1$ and $L'(0,\chi)=-\log7+\log G_7$.
Hence
\[
 Z_{\sqrt7}'(0)=-\log(2\pi)+\tfrac12\log7-\log G_7+2\log2 .
\]
Comparing with \eqref{eq:kr7} gives
$f_*=3\sqrt{G_7}/(2\sqrt{2\pi}\,7^{1/4})$ and the asserted value of
$C_7$.
\end{proof}

\section{A quadratic descent for the six sporadic pairs}\label{sec:cfvz1}

The same symmetric-square mechanism that appeared in the
weight-one calculation has a second consequence in characteristic
$p$. It determines the square classes and the full Galois groups
in the three examples of \cite[Table~1]{CFVZ}, with the
normalizations specified below. The calculation also recovers the
three classical group calculations in that paper. In the alternating
Domb case we specify how the variable change affects the printed
quadratic factor. The entries in the two tables of \cite{CFVZ}
are computational observations posed for proof in the final
discussion. We distinguish them from the theorems proved there. The input transformation
is the Clausen identity of Almkvist, van Straten and Zudilin,
reviewed in \cite[Section~3]{Cooper}. We spell it out to keep
track of a sign in the discriminant.

\subsection{A descent criterion with three free parameters}
Fix integers $a,b,c$, put $B=a-2b$, $C=a^2-4c$, and take the
solutions $v_n,u_n$ with initial values $v_{-1}=u_{-1}=0$ and
$v_0=u_0=1$ of
\begin{align*}
 (n+1)^2 v_{n+1}&=(an(n+1)+b)v_n-cn^2v_{n-1},\\
 (n+1)^3 u_{n+1}&=(2n+1)(an(n+1)+B)u_n-Cn^3u_{n-1}.
\end{align*}
Write $G(t)=\sum u_n t^n$, $V(x)=\sum v_n(-x)^n$. Let $p$ be
odd with $p\nmid cC$. Assume $v_n$ is $p$-integral and satisfies
the Lucas product rule modulo $p$. Denote the reduction of
$\sum_{n=0}^{p-1}v_n(-x)^n$ by $H(x)$, and let $h=v_{p-1}\bmod p$.

\begin{theorem}[Reciprocal descent]\label{th:recdescent}
The coefficients of $G$ are $p$-integral. Set $R(t)=1-2at+Ct^2$,
$e=(p-1)/2$ and $\chi=h(\frac cp)$. Then $h^2=1$ and, over
$\F_p$, one has
\[
 A_p(t)=G(t)^{1-p}=\sum_{n=0}^{p-1}u_nt^n
  =R(t)^{(1-\chi)/2} B_p(t)^2,\qquad B_p(0)=1.
\]
Here $B_p$ is a squarefree polynomial coprime to $R$. The field
$\F_p(t,G)$ is Galois over $\F_p(t)$ with group the subgroup
of squares in $\F_p^\times$ when $\chi=1$, and all of
$\F_p^\times$ when $\chi=-1$.
\end{theorem}

\begin{proof}
\emph{Step 1. The pullback over the rationals.}
Put $S=1+ax+cx^2$, $t=x/S$, $D=x\,d/dx$, $\theta=t\,d/dt$.
The first recurrence reads
$S D^2 V+(DS) DV+(bx+cx^2)V=0$. For $Z=\sqrt S\,V$ the
product rule cancels $DV$ and gives
\[
 D^2Z=J Z,\quad
 J=\frac{D^2S}{2S}-\frac{(DS)^2}{4S^2}-\frac{bx+cx^2}{S}
    =\frac B2t-\frac C4t^2 .
\]
Indeed the terms beyond $(a/2-b)x/S$ have numerator
$cx^2 S-(ax+2cx^2)^2/4=-Cx^2/4$. Differentiating $Z^2$ three
times now gives $D^3(Z^2)=4J D(Z^2)+2(DJ)Z^2$.
For example, writing $Y=Z^2$ gives
\[
 DY=2Z\,DZ,\quad D^2Y=2(DZ)^2+2JZ^2,\quad
 D^3Y=8JZ\,DZ+2(DJ)Z^2 .
\]
Since $D=\rho\theta$ with $\rho=(1-cx^2)/S$ and $\rho^2=R$,
\[
 D^3=\rho\left(R\theta^3+\tfrac32(\theta R)\theta^2+
                           \tfrac12(\theta^2 R)\theta\right).
\]
Indeed $D\rho=\rho\theta\rho=(\theta R)/2$, so
$D^2=R\theta^2+(\theta R)\theta/2$. On differentiating again
the coefficients of $\theta^2$ add to $3(\theta R)/2$.
After division by $\rho$, the coefficients of $\theta^3$,
$\theta^2$, $\theta$ and $1$ in the equation for $Y$ are
\begin{align*}
 R&=1-2at+Ct^2,\\
 \tfrac32\theta R&=-3at+3Ct^2,\\
 \tfrac12\theta^2R-4J&=-(a+2B)t+3Ct^2,\\
 -2\theta J&=-Bt+Ct^2 .
\end{align*}
Collecting like powers of $t$ yields the operator
\[
 \theta^3-t(2\theta+1)(a\theta^2+a\theta+B)+Ct^2(\theta+1)^3 .
\]
Its constant-one power series solution is unique by the second
recurrence. Therefore $G(x/S)=SV(x)^2$. The inverse change
$x=tS(x)$ has integral coefficients by successive substitution,
so $G$ is $p$-integral. Lucas factorization for $V$ gives
$V(x)=H(x)V(x^p)$ modulo $p$ since $p$ is odd. Consequently
\begin{equation}\label{eq:quadratic-descent}
 A_p(x/S)=\left(\frac{H(x)}{S(x)^e}\right)^2 .
\end{equation}

\emph{Step 2. The sign of the rational square root.}
Write $H_j=[x^j]H$, extending it by zero just outside its range.
For $1\le j\le p$ the recurrence gives
\[
 j^2 H_j+(aj(j-1)+b)H_{j-1}+c(j-1)^2H_{j-2}=0.
\]
At $j=p$ the missing coefficient has multiplier zero by
$p$-integrality. The reversed coefficients $c^jH_{p-1-j}$
satisfy the same relation for $1\le j<p$, by using the equation
at $p+1-j$ and multiplying by $c^{j-1}$. Their initial value
is $h$. Explicitly, after reversal the left side is
\[
 c^{j-1}\big(cj^2H_{p-1-j}+(aj(j-1)+b)H_{p-j}
                    +(j-1)^2H_{p+1-j}\big).
\]
Modulo $p$ this is precisely $c^{j-1}$ times the original
equation at the stated index. Successive division by $j^2$
for $1\le j<p$ gives $c^jH_{p-1-j}=hH_j$.
Since $c^{p-1}=1$, the coefficient of $x^j$ in
$x^{p-1}H(1/(cx))$ is $c^jH_{p-1-j}$. Thus
\[
 x^{p-1}H(1/(cx))=hH(x),\qquad h^2=1,
\]
where the second identity follows by comparing the leading terms.
The involution $\iota(x)=1/(cx)$ fixes $t$, and its fixed field
equals $\F_p(t)$ since $ct x^2+(at-1)x+t=0$. Under $\iota$,
$S$ changes to $S/(cx^2)$ and $H/S^e$ changes by the sign
$hc^e=\chi$. The function $\rho$ changes sign and $\rho^2=R$.
It follows that $H/S^e$ descends for $\chi=1$ and
$H/(S^e\rho)$ descends for $\chi=-1$.

\emph{Step 3. Zeros and multiplicities.}
The polynomial $H$ satisfies the same second-order equation as $V$
in characteristic $p$. The only remaining coefficient beyond degree
$p$ is at degree $p+1$ and contains $p^2$. At a root $z$ of $S$,
a zero of $H$ of order $1\le m<p$ would give the nonzero leading
factor $z^2 S'(z)m^2$ times its initial coefficient in degree $m-1$.
This is impossible since $C\ne0$ modulo $p$ and $S(0)=1$.
Away from $0$ and the roots of $S$, a multiple zero would similarly
give $z^2 S(z)m(m-1)\ne0$ in degree $m-2$. Thus all roots are
simple and none lies over $t=\infty$.

In \eqref{eq:quadratic-descent} the only poles are the two simple
roots of $S$, each with pole order $2e$. The point $x=\infty$
is regular by the equal degrees of $H$ and $S^e$.
Hence $A_p$ is a polynomial of degree $p-1$ in $t$. Its coefficients
below degree $p$ equal those of $G$ since $G(t)^p=1+O(t^p)$.
The map $x\mapsto t$ has ramification index two precisely at
$cx^2=1$, above the two distinct roots of $R$. At each of these
fixed points a negative sign forces $H/S^e$ to vanish, whereas
a positive sign forces even vanishing order and hence no zero.
Here one can use $\rho$ as a local parameter at either fixed point.
In detail, a zero of $H$ gives order two on the right of
\eqref{eq:quadratic-descent}. If $z$ is the point of the $x$-line,
this order equals the order of $A_p$ at $t(z)$ times the
ramification index at $z$. Thus the order on the $t$-line is
one at a ramified image and two everywhere else. The two points
over $t=0$ have nonzero value, so no zero is lost at $x=\infty$. This proves the polynomial factorization with the stated
coprimality and multiplicities.

\emph{Step 4. The exact group.}
The equation $G^{p-1}=A_p^{-1}$ splits over $\F_p(t,G)$ since
all $(p-1)$st roots of unity are in the constants. In the case
$\chi=-1$ a simple zero of $A_p$ forces the ramification index
there to be divisible by $p-1$, by taking valuations of the equation.
For $\chi=1$ the identity $G^e=B_p^{-1}$ holds by the constant
terms. The polynomial $B_p$ has degree $e>0$ and a simple zero,
forcing the degree to be at least $e$ in the same way. The upper
bounds from the respective equations coincide with these lower
bounds. Each automorphism acts by multiplication by a constant,
which identifies the asserted groups. Equivalently, for the
applicable exponent $a_0=p-1$ or $e$, take a place above a
simple zero of $A_p$ or $B_p$, respectively. Its ramification
index $i$ satisfies $a_0\operatorname{ord}(G)=-i$.
This argument still works after extending the constant field to
$\overline{\F}_p$, so the geometric groups have the same orders.
\end{proof}

\subsection{The six evaluations and a sign in Table 1}
Use the formulas and naming conventions of
\cite[Tables~1--2 and Theorem~3.1]{MSdigits}. The six $v$ sequences
satisfy the required Lucas rule. The column $d$ means
$\chi=(\frac d p)$ at primes with $p\nmid cC$.
\begin{center}
\begin{tabular}{ccrrrc}
\toprule
$v$&$u$&$(a,b,c)$&$(a,B,C)$&$h$&$d$\\
\midrule
$D$&$\eta$&$(11,3,-1)$&$(11,5,125)$&$1$&$-1$\\
$E$&$\epsilon$&$(12,4,32)$&$(12,4,16)$&$(\frac{-1}p)$&$-2$\\
$B$&$\zeta$&$(9,3,27)$&$(9,3,-27)$&$(\frac{-3}p)$&$-1$\\
$A$&$\delta$&$(7,2,-8)$&$(7,3,81)$&$1$&$-2$\\
$C$&$\alpha$&$(10,3,9)$&$(10,4,64)$&$(\frac{-3}p)$&$-3$\\
$F$&$\gamma$&$(17,6,72)$&$(17,5,1)$&$(\frac{-3}p)$&$-6$\\
\bottomrule
\end{tabular}
\end{center}
To check $h$, use $\binom{p-1}k\equiv(-1)^k$ throughout.
For $D$ the factor $\binom{p-1+k}k$ kills $1\le k<p$.
For $E$ the product of the two central binomials kills all terms
except $k=e$, giving $(-1)^e\binom{2e}e^2=(-1)^e$ modulo $p$.
For $A$ the sum is $\sum_{k=0}^{p-1}(-1)^k=1$.
For $C$ it is $\sum_{k=0}^e\binom{2k}k\equiv
\sum_{k=0}^e(-4)^k\binom ek=(-3)^e$.

For $B$, in the sum of \cite[Table~1]{MSdigits} we have
$\binom{p-1}{3j}\equiv(-1)^{3j}=(-1)^j$, cancelling the
original sign $(-1)^j$. Since $3^{p-1}\equiv1$ when $p>3$,
$3^{p-1-3j}\equiv27^{-j}$. Thus for $m=\lfloor p/3\rfloor$,
\[
 h=\sum_{j=0}^m\frac{(3j)!}{27^j j!^3}
  =\sum_{j=0}^m\frac{(1/3)_j(2/3)_j}{j!^2}
  =\sum_{j=0}^m(-1)^j\binom mj\binom{m+j}j=(-1)^m
       \quad\text{in }\F_p .
\]
Indeed the numerator parameters reduce to $-m,m+1$ in either
order. The last sum is the coefficient of $z^m$ in
$(1+z)^m(1-(1+z))^m$. By the two cases modulo six and quadratic
reciprocity this is $(\frac{-3}p)$.

For $F$, let $W=(1+x)(1+y)(1+1/(xy))$. Expanding the three
factors gives $\CT W^k=\sum_i\binom ki^3$. Thus the formula
for $F$ gives $h=\CT(8-W)^{p-1}$. For any $A_0,B_0,C_0$,
\[
 \CT_y(A_0y+B_0+C_0/y)^{p-1}
 \equiv(B_0^2-4A_0C_0)^e\pmod p .
\]
Indeed the coefficient of $(A_0C_0)^j B_0^{p-1-2j}$ on the
left is $\binom{p-1}{2j}\binom{2j}j\equiv(-4)^j\binom ej$.
Here the discriminant equals
$x^{-2}(x-1)^2(x^2-14x+1)$. Since
$(x-1)^{p-1}=\sum_{i=0}^{p-1}x^i$ over $\F_p$, taking $[x^{p-1}]$
in its product with $(x^2-14x+1)^e$ evaluates the latter at one.
This gives $(-12)^e=(\frac{-3}p)$.

At the excluded odd primes Lucas factorization for $u$ itself
reduces the calculation to the first digits. At $p=3$ these give
$1,1,(1-t)^2,(1+t)^2$ for $\zeta,\delta,\alpha,\gamma$ respectively.
At $p=5$ the digits of $\eta$ give $1$. Thus all five exceptional
extensions are trivial. The last three rows of the table recover
the groups computed in \cite{CFVZ}. To compare conventions, let
$G_\nu$ denote $G$ for the row with $u=\nu$. The series
$f_\alpha(t),f_\delta(t),f_\xi(t)$ of \cite{CFVZ} are
$G_\gamma(t),G_\alpha(-t),G_\delta(-t)$, respectively.
The substitution $t\mapsto-t$ is an automorphism of the base field.
It preserves the order of the Galois group and changes the linear
coefficient of the quadratic. In particular the unalternated
Domb series has $R(t)=1-20t+64t^2$, while the alternating
sequence written in \cite[p.~67, Theorem~1.3]{CFVZ} requires
$R(-t)=1+20t+64t^2$. The same convention issue occurs in
the preprint \arxiv{2510.23298}, Theorem~3.
For a check take $p=11\equiv5\bmod6$. Substituting in
\[
 [t^n]f_\delta=(-1)^n\sum_{k=0}^n
 \binom nk^2\binom{2k}k\binom{2n-2k}{n-k}
\]
gives the digits $(1,7,6,8,10,0,2,10,7,2,1)$. In $\F_{11}[t]$
the resulting polynomial factors as
\[
 (t-2)(t+3)\big((t+1)(t+5)(t^2+5)\big)^2 .
\]
Here $1+20t+64t^2=9(t-2)(t+3)$, whereas division by the
quadratic with the negative linear coefficient leaves remainder
$-1$. Thus the correction concerns the factorization with the
alternating convention. The group in the cited theorem is unchanged.

For the first three rows our normalization is the constant-one
recurrence, as in \cite[Table~2]{MSdigits}. In particular
$\eta_1=5$ and the binomial sum uses $(-1)^k$ and $0\le5k\le n$
for $n>0$. This specifies how we read the first sequence of
\cite[Table~1]{CFVZ}, whose displayed binomial expression differs.
Explicitly, for $n>0$ the normalization used here is
\[
 \eta_n=\sum_{k=0}^{\lfloor n/5\rfloor}(-1)^k\binom nk^3
 \left(\binom{4n-5k-1}{3n}+\binom{4n-5k}{3n}\right),
 \qquad \eta_0=1.
\]
At $n=1$ this gives $1+4=5$. A prefactor $2(-1)^n$ with
summation through $n$, as displayed in the first row of the
cited table, gives $-10$ if negative upper entries are assigned
zero. With generalized binomials the additional two terms are
$\binom{-2}3+\binom{-1}3=-5$ and the result is zero. Neither
choice gives the recurrence normalization. Our statement is for
the specified sporadic sequence.
For the third row the polynomial forced by the recurrence is
$1-18t-27t^2$. The plus sign on $27t^2$ in
\cite[Table~1]{CFVZ} gives a different class. At $p=7$ direct
iteration gives
\[
 A_7=1+3t+6t^2+t^3+6t^4+3t^5+t^6
 =(1+3t+t^2)(1-t^2)^2\quad\text{in }\F_7[t].
\]
Division by $1-18t+27t^2$ leaves $-t-2$. Both quadratics at $p=7$ have nonzero discriminant.
To see the effect on the class, a ratio of squarefree polynomials
with constant terms one is a square precisely when the two
polynomials coincide. Indeed the difference of the multiplicities
of each irreducible factor belongs to $\{-1,0,1\}$ and must be
even. Thus the printed quadratic cannot give the prescribed class. The symbol condition
$(\frac{-1}p)=-1$ is unchanged. The script \texttt{reciprocal.py}
checks all six rows, including the exceptional primes, from the
two integer recurrences.

\section{Square classes from the Atkin--Lehner action}\label{sec:cfvz}

Caruso, F\"urnsinn, Vargas-Montoya and Zudilin \cite[Table~2 and the
closing discussion]{CFVZ} ask why their observed square classes depend
on quadratic symbols of divisors of the level. We give a criterion
that determines the class by a character of a finite group. We then
verify all nine rows of their Table~2. The use of an Eisenstein
series congruent to one is related to \cite{BTY}. Here we project onto
a prescribed character and divide by a power of a logarithmic derivative.
This allows the character of the period itself to be left unspecified.

\subsection{The projection principle}

Write $d\parallel N$ if $d\mid N$ and $\gcd(d,N/d)=1$. On the curve
$X_0(N)$ write $W_d$ for the Atkin--Lehner involutions, including
$W_1=1$. They form a group $G$ under the multiplication law on exact
divisors $d*e=de/\gcd(d,e)^2$. Suppose $t(q)\in q\mathbb Q[[q]]$
is a $G$-invariant modular function with a simple zero at infinity.
Write
\[
 L=D\log t,\qquad L^2=H(t)^2 R(t),\qquad
 H(0)=R(0)=1,\qquad R\in\mathbb Q(t).
\]
For a prime $p$ with integral expansions and invertible leading
coefficient of $t$, the quotient of interest is
\[
 A_p(t)=H(t)/H(t^p)=H(t)^{1-p}\quad\text{over }\F_p.
\]
For Lucas coefficients this is the digit polynomial. In general it
is initially a formal series. For any nonzero rational function $u$
over $\F_p$, write $[u]$ for its class modulo squares in $\F_p(t)$.

\begin{theorem}[Character projection]\label{th:project}
Let $p\nmid 2N$, $e=(p-1)/2$ and
$\lambda_p(W_d)=(\frac d p)$. Suppose the expansions of $t,H,R$
are rational and $p$-integral, and $[q]t$ is a unit.
Suppose the fixed field of $G$ is $\mathbb C(v)$, where $v=t$
or $v=w$ is another rational cusp series, $p$-integral with
$v(0)=0$ and unit linear coefficient. In the second case assume
$t$ is rational in $w$ with good reduction.

For every sign character $\chi$ of $G$ there exists a modular
function $B_\chi$ on $X_0(N)$ defined over $\mathbb Q$ such that
\[
 B_\chi|_0W_d=\chi(W_d)B_\chi,\qquad
 B_\chi^2=S_\chi(v)\in\mathbb Q(v),\qquad
 B_\chi(q)\in 1+q\Z_{(p)}[[q]].
\]
One may use the same construction for all the allowed primes.
For \emph{any} such choice the series $A_p$, after substitution
in $v$ if necessary, is rational over $\F_p$ and satisfies
\begin{equation}\label{eq:project}
 [A_p]=[R^e S_{\lambda_p}]\qquad\text{in }\F_p(v)^\times/
 \F_p(v)^{\times 2}.
\end{equation}
In particular, when $v=t$ the polynomials or rational functions
whose reductions specify the pattern can be fixed independently
of $p$. The selection depends only on $(\frac{-1}p)$ and the
symbols $(\frac{\ell}p)$ for primes $\ell\mid N$.
\end{theorem}

\begin{proof}
\emph{Step 1. A normalized function for every character.}
We use the slash operator
\[
 (f|_k M)(\tau)=\det(M)^{k/2}(c\tau+d)^{-k}f(M\tau),
 \quad M=\begin{pmatrix}a&b\\c&d\end{pmatrix}.
\]
For $d\parallel N$ choose an Atkin--Lehner matrix of determinant
$d$. Its factorization
\[
 \begin{pmatrix}da&b\\Nc&dh\end{pmatrix}
 =
 \begin{pmatrix}a&b\\Nc/d&dh\end{pmatrix}
 \begin{pmatrix}d&0\\0&1\end{pmatrix}
\]
has first factor in $\operatorname{SL}_2(\Z)$. Thus the $W_d$
translate of a level-one form of weight $k$ is
$d^{k/2}f(d\tau)$. On forms of level $\Gamma_0(N)$ and trivial
character these translates obey the group law of $G$. In particular
for the modular invariant $j=q^{-1}+744+\cdots$ the translates
are $j(d\tau)$. The expansion has integral coefficients, as follows
also from $j=E_4^3/\Delta$. Write $v_1=[q]v$. Then
\[
 B_\chi=\chi(W_N)\,(v/v_1)^N
            \sum_{d\parallel N}\chi(W_d)j(d\tau)
\]
has the desired properties. Indeed right translation permutes the
terms, multiplying their signed sum by the character. The term
$d=N$ is the only one of pole order $N$ at the cusp. Its
leading coefficient in the sum is $\chi(W_N)$, giving constant
term one after multiplication by the displayed prefactor. Every
factor used for normalization is $p$-integral. Invariance of
$B_\chi^2$ gives a rational function of $v$ over $\mathbb C$.
The descent of its coefficients is detailed in Step 3.

\emph{Step 2. A modular form reducing to one.}
For $p\ge5$ let $F=E_{p-1}$, the normalized Eisenstein series of
level one. For $p=3$ take $F=E_6/E_4$. A meromorphic form suffices,
since the argument takes quotients in the function field.
In both cases $F$ has weight $2e$ and $F\equiv1\bmod p$ at the cusp.
For $p\ge5$ this follows from the Bernoulli denominator formula
in the coefficient $-2(p-1)/B_{p-1}$. For $p=3$ the nonconstant
coefficients of $E_4$ and $E_6$ are respectively multiples of
$240$ and $504$, and $E_4(0)=1$ in the cusp expansion.
This also covers the trivial character at three.

The Legendre symbols define a character since $d*d'$ differs
from $dd'$ by a square. Set
\[
 \mathcal E=\frac{1}{|G|}
 \sum_{d\parallel N}\lambda_p(W_d)d^e F(d\tau).
\]
As $d^e\equiv\lambda_p(W_d)\bmod p$, each summand reduces to
one before averaging. The group order is a power of two, so
$\mathcal E\equiv1\bmod p$. The same permutation argument as
in Step 1 gives $\mathcal E|_{2e}W_d=\lambda_p(W_d)\mathcal E$.
Differentiating $t(W_d\tau)=t(\tau)$ gives $L|_2W_d=L$, since
the derivative of a linear fractional map is its determinant
divided by the square of its denominator. Therefore
\[
 C=\frac{\mathcal E}{L^e B_{\lambda_p}}
\]
is invariant of weight zero. Note that $L=1+O(q)$ since $t$
has a simple zero. The denominator is a unit in the ring of
$p$-integral series at the cusp.

\emph{Step 3. Descent and reduction.}
Each of $B_\chi^2$ and $C$ is rational in $v$ over $\mathbb C$.
Each has a series in $v$ with coefficients in $\Z_{(p)}$ by
reversion. For a reduced fraction with denominator normalized at
zero, every automorphism of $\mathbb C$ fixing $\mathbb Q$
fixes that series and hence the fraction and its normalized
coefficients. This gives a fraction over $\mathbb Q$.
Scale both polynomials by the same constant to make the
denominator integral at $p$ with at least one unit coefficient.
The product of the denominator with the integral series gives an
integral numerator. Reduction therefore gives a rational function
whose expansion agrees with the reduced series, even if a common
power of $v$ must be cancelled. The same reasoning applies to
other rational expressions regular with integral expansion at
the cusp. Finally
\[
 \overline C^{\,2}=L^{-2e}S_{\lambda_p}^{-1}
       =H^{-2e}R^{-e}S_{\lambda_p}^{-1}.
\]
Since $H^{-2e}=A_p$, this gives \eqref{eq:project}. For $v=t$,
the parity of $e$ and the character $\lambda_p$ are determined
by the listed symbols. Indeed for an exact divisor $d$ only
its odd prime exponents in the factorization of $d$ matter,
including the exponent of the prime two when $2\mid N$.
\end{proof}

The preceding construction makes precise the character dependence
suggested after the two tables of \cite{CFVZ}. It requires a
generator of the invariant field with the indicated cusp behavior.
A further descent can be necessary for another coordinate $t$,
as the level-eighteen computation below illustrates. We will also
show that under the weight-two hypothesis on $\Gamma_0(N)$ the
characters give an exact test for the Galois group.

\subsection{The nine cases}

For each row use the series $H$ of \cite[Table~2]{CFVZ}, normalized
to have constant term one. Number the displayed factors $R_i$ from
left to right. The pairs $(R_i,d_i)$ are given below, with
$R=\prod_i R_i$. The positive integers $d_i$ also index a basis of $G$.
\[
\begin{array}{c|l|l}
 N & (R_i) & (d_i)\\ \hline
 5&1-44t-16t^2 &5\\
 6&1+4t,\ 1-32t &3,6\\
 7&(1+t)(1-27t)&7\\
 10&1+4t,\ 1-16t&5,10\\
 11&1-20t+56t^2-44t^3&11\\
 17&1-16t-66t^2-48t^3-127t^4&17\\
 18&1-12t,\ 1-16t&9,18\\
 20&1-4t,\ 1-12t+16t^2&4,20\\
 23&(1-3t+2t^2+t^3)(1-11t+22t^2-19t^3)&23
\end{array}
\]

\begin{theorem}\label{th:cfvz}
For every row and every odd prime $p\nmid N$ one has
\begin{equation}\label{eq:cfvz}
 A_p(t)=\prod_{i:\,(\frac{-d_i}{p})=-1}R_i(t)\ \cdot B_p(t)^2,
 \qquad B_p\in\F_p(t),\qquad B_p(0)=1.
\end{equation}
When $A_p$ is a polynomial and the selected product is squarefree,
$B_p$ is a polynomial. In particular this proves the predicted
square classes for these levels. The restriction on further powers is established in
Theorem~\ref{th:galtwo}.
\end{theorem}

\begin{proof}
We give the coordinate checks because the signs of the individual
factors matter. For $5,6,7,10,11,18,20$ take the corresponding
parameters $X,Z$ of \cite[Tables~3 and 4]{Cooper}, using $6(C)$, so
$t=X$, $H=Z$ and $(D\log t/H)^2=R$. At level $23$ use the first
coordinate of Section~\ref{sec:BTY23} with $t=1/P$ and $H=f^2$.
Then $F^2/g^6=P^6(L/H)^2$, giving precisely the displayed sextic.
At level $17$ take $t=x$ and $H=z/2$ of
\cite[Proposition~3.2 and Corollary~3.6]{HSY17}.
Their $w=2D\log x/z$ has square $R$. Their product expressions
(1.7)--(1.8) have $z=2+O(q)$ and $x=q/2+O(q^2)$.
Indeed $r=q^2(1-q+O(q^2))$ and $s=q^2(1+3q+O(q^2))$
in that notation, so the leading coefficients in the numerator
and denominator of $x$ are $-2$ and $-4$. Thus only powers of two
enter the denominators under reversion. At the other levels $t=q+O(q^2)$
with integral coefficients. The identities $H=L/\sqrt R$ give
$p$-integrality at every odd prime by successive comparison of
coefficients of the square, starting at one.

\smallskip\noindent\emph{Prime levels.}
Here $G$ is generated by $W_N$. At $7,11,23$ the quotient coordinate
was proved above. The form $H=f^2$ has eigenvalue $-1$ under $W_N$,
hence $L/H$ changes sign. The same assertions at $17$ are
\cite[Propositions~3.1 and 3.2]{HSY17}.
At $5$ put $u=(\eta(5\tau)/\eta(\tau))^6$. The eta transformation
gives $W_5 u=1/(125u)$, and $u$ is a coordinate on $X_0(5)$ by
its single simple pole. The fixed field is generated by
$t=u/(1+22u+125u^2)$, and
\[
 \sqrt R=(1-125u^2)/(1+22u+125u^2)
\]
changes sign. Thus take $B=1$ when $(\frac Np)=1$ and
$B=\sqrt R$ otherwise. This yields the factor $R$ precisely when
$(-1)^e(\frac Np)=-1$. For an independent check at $p=3,N=7$, the
Lucas rule for $H$ and its first three coefficients $1,4,48$ give
$A_3=1+t$ and $R\equiv1+t$ as required.

\smallskip\noindent\emph{Levels $6,10,18$.}
Write $\eta_j=\eta(j\tau)$. For each row let $x=\prod_{j\mid N}\eta_j^{a_j}$
and $w=\prod_{j\mid N}\eta_j^{b_j}$, with divisors ordered increasingly.
The following data include $t=w/(1+aw+bw^2)$.
\[
\begin{array}{c|r|r|r|r}
 N&(a_j)&(b_j)&a&b\\ \hline
 6&(-5,1,-1,5)&(-4,-4,4,4)&14&81\\
 10&(-3,1,-1,3)&(-4,4,-4,4)&8&16\\
 18&(-2,1,1,-1,-1,2)&(2,2,-4,-4,2,2)&6&9
\end{array}
\]
The eta quotient criterion gives modular functions on $X_0(N)$.
In detail both exponent sums are zero, both weighted sums
$\sum j a_j$ and $\sum(N/j)a_j$ are divisible by $24$, and
$\prod j^{a_j}$ is a square, with the same checks for $b_j$.
The order at a reduced cusp of denominator $c\mid N$ is
\[
 \frac{N}{24c\gcd(c,N/c)}
 \sum_{j\mid N}\frac{\gcd(c,j)^2}{j}a_j .
\]
This follows by transforming each eta factor to infinity and using
the width $N/(c\gcd(c,N/c))$. It gives orders $-1$ and $1$ for $x$
at $c=1,N$, respectively, and zero otherwise. Thus $x$ is a coordinate.
For $w$ the corresponding degrees are $2,2,4$, counting
$\varphi(\gcd(c,N/c))$ cusps of each denominator.
Put $h_6=72x^2+16x+1$, $h_{10}=20x^2+8x+1$ and
$h_{18}=6x^2+6x+1$. Then
\begin{align*}
 t_6&=x(8x+1)(9x+1)/h_6^2,\\
 t_{10}&=x(4x+1)(5x+1)/h_{10}^2,\\
 t_{18}&=x(2x+1)(3x+1)(3x^2+3x+1)(12x^2+6x+1)/h_{18}^4 .
\end{align*}
For example, the cusp orders of $x,w$ in increasing
denominator order are
\[
\begin{array}{c|rr}
 N &\operatorname{ord}x&\operatorname{ord}w\\ \hline
 6&(-1,0,0,1)&(-1,-1,1,1)\\
 10&(-1,0,0,1)&(-1,1,-1,1)\\
 18&(-1,0,0,0,0,1)&(1,1,-1,-1,1,1)
\end{array}
\]
Here and below $t_N$ in these coordinate formulas denotes $t$ at
level $N$. To verify the identities, compare the products through
$q^8,q^8,q^{16}$ respectively. Each difference has total pole degree
at most $8,8,16$ respectively. A larger vanishing order forces zero.
For reproducibility, in each product replace $\eta_j$ by
$q^{j/24}\prod_{1\le k\le16/j}(1-q^{jk})$, invert the unit factors
by geometric series and truncate after each multiplication.
The file \texttt{squareclasses.py} implements these finite comparisons.

For $d_i$ in the table, $W_{d_i}$ interchanges the cusp at infinity
with a cusp of denominator $c=N/d_i$. For $c=1$ it interchanges
$x=0,\infty$ and sends $x$ to $K/x$, where $K$ is respectively
$1/72,1/20,1/6$ by inversion of eta. At the other denominators
$c$ coprime to $N/c$, the value has absolute value
$\prod_{j\mid N}(\gcd(c,j)/j)^{a_j/2}$ by the same eta transformation
at the rational cusp. At $c=2$ these absolute values are $1/9,1/5,1/3$.
At $c=N/2$ they are $1/8,1/4,1/2$. Each value is rational since
these are rational cusps and $x$ has rational expansion at infinity.
Each is a zero of $t$ by the cusp orders of $w$.
The displayed factorizations force the negative sign in all six cases.
Consequently for $d_i=N/2$ the involution sends $x$ to
$B_0(x-A_0)/(x-B_0)$ where $A_0=x(1/2)$, $B_0=x(1/(N/2))$.
Indeed it exchanges $0,A_0$ and $\infty,B_0$.
This determines both generators of the action.

In the next display the two entries in each row are the numerators of
$\sqrt{R_1},\sqrt{R_2}$ with common denominator $h_N$ at $6,10$
and $h_N^2$ at $18$.
\[
\begin{array}{c|ll}
6&(6x+1)(12x+1)&1-72x^2\\
10&20x^2+10x+1&1-20x^2\\
18&36x^4+36x^3+18x^2+6x+1&(1-6x^2)(6x^2+4x+1)
\end{array}
\]
Squaring verifies the expressions. Substitution of the two involutions
fixes $t$. Thus each root transforms by a sign, computed by evaluating
at the image of $x=0$. The matrix of signs, with rows the roots and
columns the generators $W_{N/2},W_N$, is
$\left(\begin{smallmatrix}-&+\\+&-\end{smallmatrix}\right)$
at $6,10$, and
$\left(\begin{smallmatrix}+&+\\+&-\end{smallmatrix}\right)$
at $18$. In the last case $W_9$ requires no negative sign since
$(\frac9p)=1$.
At $6,10$ the degree of $t$ is four. Indeed the degree of
$w$ is two and the displayed map from $w$ to $t$ has degree
two. Since $G$ has order four and fixes $t$, the two field
indices agree, so its fixed field is $\mathbb C(t)$.
At $18$, $\sqrt{R_1}=(1-3w)/(1+3w)$ has both signs positive, so
$w$ generates the fixed field by its degree four. For clarity,
the radical determines $w$ since
$w=(1-\sqrt{R_1})/(3(1+\sqrt{R_1}))$. The map $t=w/(1+3w)^2$
has degree two, so this case really requires a further descent.

\smallskip\noindent\emph{Level $20$.}
Use $u,v$ of \cite[(1.5), the table following (1.6), and Theorems~3.2
and 3.3]{HSY20}. Then
\[
 t=\frac{u}{(1+u)^2}=\frac{v}{(1+v)(1+5v)}.
\]
The functions $u,v$ generate the fixed fields of $W_{20},W_4$
respectively. Both expressions for $t$ are of degree two, invariant
under the full group by the Hauptmodul formula there. Thus the
nontrivial substitutions in the two quadratic extensions are
$u\mapsto1/u$ and $v\mapsto1/(5v)$. The roots
\[
 \sqrt{R_1}=\frac{1-u}{1+u},\qquad
 \sqrt{R_2}=\frac{1-5v^2}{(1+v)(1+5v)}
\]
give the same diagonal sign matrix for $W_4,W_{20}$ as at $6,10$.

\smallskip\noindent\emph{Assembly and descent at level $18$.}
Use for $B$ the product of the roots with $(\frac{d_i}p)=-1$.
The sign checks give exactly $\lambda_p$.
The weight-two quotient $E_6/E_4$ in the projection covers
$p=3$ also at $N=7$.
Since $(-1)^e=(\frac{-1}p)$, multiplication by $R^e$ in
\eqref{eq:project} changes the selection to $(\frac{-d_i}p)=-1$.
This proves \eqref{eq:cfvz} except for descent from $w$ at level $18$.

At that level $p\ge5$. The Laurent model for $s_{18}$ in
Appendix~\ref{sec:c51} gives Lucas factorization by the lattice
condition there. Thus $A_p$ is the digit polynomial. Its degree is
\[
 M=\lfloor3(p-1)/4\rfloor .
\]
Indeed, by the formula in \cite[equation (7) in the preprint]{OSS}, a nonzero summand of
$s_{18}(n)$ modulo $p$ for $0\le n<p$ must have
\[
 n-(p-1)/2\le j\le n/3.
\]
The first inequality follows from $\binom{2n-2j}{n-j}$ and the
second from the support of the pair
$\binom{2n-3j-1}{n}+\binom{2n-3j}{n}$, with $0\le 3j\le n$.
At $p=4k+1$ or $4k+3$ the last feasible index is respectively
$n=3k$ or $3k+1$, and $j=k$ is the only choice. The remaining
product $(-1)^j\binom nj\binom{2j}j\binom{2n-2j}{n-j}$ is a unit
since each upper argument is below $p$. For the sum of the last two
binomials, put $a=2n-3j$. Its value is
\[
 \binom an\left(1+\frac{a-n}{a}\right)
   =\binom an\frac{3(n-2j)}a .
\]
Here $a=3k$ or $3k+2$, respectively, so $n\le a<p$. The last
factor is $1$ or $3(k+1)/(3k+2)$ respectively. Both are units since
$p\ge5$ and $k+1<p$. This proves the degree claim.

Now $\F_p(w)=\F_p(t)(\sqrt{1-12t})$. A rational function which
becomes a square in this field is a square or $1-12t$ times a
square over $\F_p(t)$. Indeed the mixed coefficient in
$(a+b\sqrt{1-12t})^2$ must vanish. The second possibility changes
the parity of the order at infinity. But $(-1)^M=(\frac2p)$ by
the four cases modulo eight, and the product of the two prescribed
signs is $(\frac{-9}p)(\frac{-18}p)=(\frac2p)$. Both factors
have degree one. Explicitly the cases $p\bmod 8=1,3,5,7$ give
$M\bmod 6=0,1,3,4$, respectively. Thus $(-1)^M$ agrees with the
parity sign for the number of selected factors. The quotient of
$A_p$ by their product has even order at infinity, whereas
$1-12t$ times a square has odd order there. This proves descent. Finally a denominator of $B_p$ in lowest
terms would force a squared factor in the selected product if
$A_p$ were polynomial. The sign of $B_p$ can be chosen at zero.
\end{proof}

\subsection{A uniform bound on the Kummer index}

The character calculation gives the square class. We now give
an independent bound on the possible proper subgroups of the Galois
group. This step also applies when $A_p$ has a denominator.

\begin{theorem}\label{th:galtwo}
Suppose $H(t(q))$ is the expansion of a meromorphic modular form
of weight two on a principal level prime to an odd prime $p$, and
$t(q)$ is the expansion of a modular function on that same level.
Assume the expansions are defined over a number field and integral
at a place over $p$, with the first coefficient of $t$ a unit,
$t(0)=0$ and $H(0)=1$. Assume $H(t)\bmod p$ belongs to $\F_p[[t]]$
and $A_p(t)=H(t)^{1-p}$ belongs to $\F_p(t)$ after reduction.
Then the extension obtained by adjoining $H(t)\bmod p$ to $\F_p(t)$
is cyclic. Its degree is $(p-1)/2$ when $A_p$ is a square and $p-1$
otherwise. The geometric degree is the same.

In the setting of Theorem~\ref{th:project} with $v=t$, assume
also that $H(t(q))$ is a meromorphic form of weight two and
trivial character on $\Gamma_0(N)$. Define the character $\psi$
by $U|_0 W_d=\psi(W_d)U$, where $U=L/H$. Then the smaller
degree occurs if and only if
\[
 \lambda_p=\psi^e,\qquad e=(p-1)/2 .
\]
For the nine rows of Theorem~\ref{th:cfvz}, the smaller degree
occurs precisely when $(\frac{-d_i}p)=1$ for every $i$.
\end{theorem}

\begin{proof}
Enlarge the principal level to a multiple $M$ of four still prime
to $p$, and adjoin the necessary roots of unity. We use the smooth
modular curve of full level with a fixed Weil pairing, its Hodge
line bundle $\omega$, and the Tate expansion at infinity as in
\cite{KatzMod}. We use here the good reduction and geometric connectedness
of the compactified curve with prescribed pairing at prime-to-level
characteristic, and the algebraic interpretation of modular forms
on this curve \cite{KatzMod}. In detail, the full level $M\ge4$
removes the automorphisms of an elliptic curve preserving a
marked basis, and the choice of the primitive Weil pairing singles
out one geometric component. A fixed-pairing complex fibre is
connected from its upper half-plane description. For a smooth
proper family the number of geometric connected components is
locally constant. Hence the smooth geometric special fibre under
consideration is connected and therefore integral. A
meromorphic modular form with algebraic cusp coefficients is a
rational section over a number field after the indicated extension.
Indeed the curve, cusp, bundle, local parameter and Tate generator
are defined over such a field. An automorphism fixing the field
fixes the Laurent expansion and therefore the section, since a
nonzero rational section has a finite order at the cusp. This
gives descent, or one can express the section in the function
field after choosing a rational generator of the bundle.

\smallskip\noindent\emph{Step 1. Reduction of meromorphic sections.}
Reduction of a meromorphic form with integral expansion gives a rational
section there. To spell out the local justification, trivialize
the bundle at the Tate cusp, with parameter $z=q^{1/M}$, and
write the section as a quotient of elements of the local ring.
Cancel any common powers of the uniformizer. If the denominator
is divisible by the uniformizer, integrality of the series forces
the same divisibility for the numerator in the completion and hence
in the local ring by faithful flatness. Indeed if $a/b$ is a
local fraction and $f$ its integral Tate series in the chosen
trivialization, then $a=bf$ in the completed local ring, which is
a power series ring in $z$ over a complete discrete valuation ring.
If necessary the argument takes place after completing the
valuation ring of the number field first. Thus $b$ divisible
by the uniformizer implies $a$ divisible by the uniformizer.
Common powers can only be cancelled finitely often for a nonzero
denominator. The quotient of the completion by the uniformizer
is a domain, so the denominator remaining after cancellation
reduces to a nonzero series. The resulting rational section has the
given reduced expansion. This argument applies to $t$ as well,
so $\bar t$ is nonconstant by its leading term. Whenever a
second cusp has integral expansion the same argument computes the
same rational reduction, because both local fractions restrict to
the generic point of the single special fibre.

\smallskip\noindent\emph{Step 2. A simple supersingular zero.}
Write $\mathcal A$ for the Hasse invariant, a section of
$\omega^{p-1}$ with Tate expansion one. Its zeros have multiplicity
one. Here are details of the latter assertion at odd primes.
Order the nonzero two-torsion points and use a Legendre equation
$y^2=x(x-1)(x-\lambda)$ locally. Sending the three roots to
$0,1,\lambda$ requires only a square root of a unit to normalize
$y$. Such a choice and the prime-to-$p$ level markings are
\'etale. Equivalently the Legendre family with these ordered
roots is an \'etale chart of the elliptic moduli stack away
from $0,1,\infty$. Thus multiplicities can be checked with
$\lambda$ as local coordinate, even above elliptic values of $j$.
Putting $e=(p-1)/2$, the Hasse coefficient of this equation is
\[
 [x^{p-1}]\big(x(x-1)(x-\lambda)\big)^e
    =(-1)^e h(\lambda),\qquad
 h(\lambda)=\sum_{j=0}^e\binom ej^2\lambda^j .
\]
Indeed the Cartier computation on $dx/y$ writes it as
$y^{-p}(x(x-1)(x-\lambda))^e dx$, whose polynomial factor has
degree $3e<2p-1$. More precisely, over a perfect residue
field the Cartier operator takes
$\sum_i c_i x^i\,dx$ to
$\sum_j c_{pj+p-1}^{1/p}x^j\,dx$. Pulling $y^{-p}$ through
Cartier introduces $y^{-1}$. Only the coefficient at $p-1$
survives, and its $p$th root is the Cartier scalar. Raising this
scalar to the $p$th power gives the Hasse coefficient relative
to $dx/y$. In the displayed formula the coefficient of $x^e$ in
$(x-1)^e(x-\lambda)^e$ selects the terms with exponents
$j,e-j$. Their product is $(-1)^e\binom ej^2\lambda^j$.
The Tate value one follows likewise from Cartier on $du/u$.
We have $h(0)=1$, $h(1)=\binom{2e}e\ne0$ in $\F_p$.
The coefficient ratio $(e-j)^2/(j+1)^2$ gives
\[
 \lambda(1-\lambda)h''+(1+(2e-1)\lambda)h'-e^2h=0.
\]
A root of multiplicity $2\le b\le e<p$ would force
$\lambda(1-\lambda)b(b-1)=0$ there, a contradiction. Since
$e>0$, a simple root exists over the algebraic closure, and its
elliptic curve admits the chosen full level with the given
pairing. Fix one such point $x_0$.

\smallskip\noindent\emph{Step 3. The power obstruction.}
Denote by $\bar H$ the reduced section of $\omega^2$. The equality
of Tate expansions proves an equality of rational functions
\[
 A_p(\bar t)=\frac{\mathcal A^2}{\bar H^{\,p-1}}.
\]
The numerator and denominator both have weight $2(p-1)$.
Their quotient has Tate expansion $1/H(t(q))^{p-1}$,
which is also the expansion of $A_p(\bar t)$. The substitution
of $\bar t$ into the denominator of $A_p$ is legitimate because
$\bar t$ is nonconstant. The difference of the rational functions
would have infinite order at the Tate cusp if it were nonzero,
so the equality of expansions proves the identity globally. In a local generator of $\omega$ at
$x_0$ its valuation is $2-(p-1)\operatorname{ord}_{x_0}\bar H$,
whether $\bar H$ vanishes, is a unit, or has a pole. Thus if
$A_p$ is a $d$th power over $\overline{\F}_p(t)$ with $d\mid p-1$,
then $d\mid2$. Pullback preserves powers, so this deduction does
not require an unramified map $\bar t$ at $x_0$.

\smallskip\noindent\emph{Step 4. Arithmetic and geometric degrees.}
Over either base field the roots of $Y^{p-1}=1/A_p(t)$ are
constant multiples of $H$ by elements of $\F_p^\times$.
The resulting extension is cyclic of order $l$ dividing $p-1$,
and $H^l$ is fixed. Hence $1/A_p$ is a $((p-1)/l)$th power.
The preceding valuation forces $(p-1)/l\mid2$. Conversely if
$A_p$ is a square then $H^{(p-1)/2}$ is in the base field,
since its square is $1/A_p$. A rational function over $\F_p$
which is a square over the algebraic closure is a constant times
a square over $\F_p$ by factorization. The constant is a square
when the value at zero is one. Explicitly, write the rational
function as $a\prod_i f_i^{b_i}$ in monic irreducibles, allowing
negative $b_i$. These polynomials are separable over the finite
field. Even order at every geometric point gives $2\mid b_i$.
The value at zero shows $a=(\prod_i f_i(0)^{-b_i/2})^2$,
since none of these factors vanishes there. This proves both
degree assertions.

\smallskip\noindent\emph{Step 5. The exact character test.}
Suppose first that $v=t$ as in the extra assertion. The function
$U=L/H$ is modular on $X_0(N)$, and $U^2=R(t)$ is invariant.
For each $W_d$ the ratio $(U|_0W_d)/U$ has square one in a
field of characteristic zero. It is therefore a constant sign.
The multiplication law gives the character $\psi$. Write
\[
 J=U^e B_{\lambda_p},\qquad J^2=R(t)^e S_{\lambda_p}(t),\qquad
 \chi=\psi^e\lambda_p .
\]
The cusp series of $J$ is $p$-integral with constant term one
and $J|_0W_d=\chi(W_d)J$. If $\chi=1$, invariance puts $J$
in $\mathbb Q(t)$, and Step 3 of the proof of
Theorem~\ref{th:project} shows that its reduction is rational
as well. Formula \eqref{eq:project} gives $[A_p]=1$.

Conversely suppose $[A_p]=1$. Formula \eqref{eq:project} implies
that $\overline J^{\,2}=Q(\bar t)^2$ for a rational function
$Q$ over $\F_p$. Choosing its sign gives $Q(0)=1$ and
$\overline J=Q(\bar t)$ as series at infinity and hence as
rational functions on the geometric full-level curve. To compare
cusps take $M$ divisible by $4N$, still prime to $p$. For the
factorization $W_d=\gamma_d\operatorname{diag}(d,1)$ from
Theorem~\ref{th:project}, we have in characteristic zero
\[
 t(\gamma_d\tau)=t(\tau/d),\qquad
 J(\gamma_d\tau)=\chi(W_d)J(\tau/d).
\]
Thus at the cusp $\gamma_d\infty$ the two series are integral
series in $q^{1/M}$ with constant terms $0,\chi(W_d)$.
The matrix $\gamma_d$ has determinant one and preserves the
specified pairing. Step 1 therefore permits comparison on the
same geometric special fibre. Because $Q$ is regular at zero,
the identity $\overline J=Q(\bar t)$ evaluated at this cusp
forces $\chi(W_d)=1$ modulo $p$. The prime is odd, so the sign
was already positive. This holds for every $d$, proving
$\lambda_p=\psi^e$. This argument rules out an accidental
collapse of a nontrivial character after reduction.

\smallskip\noindent\emph{Step 6. Application to the nine levels.}
In the nine rows, $\sqrt R$ is a modular function on $X_0(N)$
by the root descriptions in the proof of Theorem~\ref{th:cfvz}.
Consequently $H=L/\sqrt R$ is a meromorphic form of weight two
there. The same descriptions and the expansions already checked
give the required field of definition and cusp integrality.
To verify that the selected product is a square exactly when it
is empty, the absolute discriminants of the full $R$ in the
order of the table are
\[
 2^4 5^3,\quad 2^4 3^4,\quad 2^4 7^2,\quad 2^4 5^2,\quad
 2^4 11^3,\quad 2^{20}17^4,\quad 2^4,\quad
 2^{12}5,\quad 2^{12}23^6 .
\]
These follow from the resultant with the derivative over the
integers. Thus the homogeneous binary form of the indicated
degree has distinct roots modulo each allowed prime, including
a possible simple root at infinity. Every factor selected in
\eqref{eq:cfvz} retains positive degree, as is seen from its
coefficients. A nonempty product therefore has a simple finite
root and cannot be a square. This proves the final assertion.
\end{proof}

\smallskip\noindent\textbf{The weight in the index bound.}
There is a direct generalization of Steps 1--4. Suppose $H$
has positive integral weight $k$ on the principal level and
retain the rationality and integrality hypotheses of
Theorem~\ref{th:galtwo}. On the geometric special fibre the
weight-zero identity becomes
\[
 A_p(\bar t)=\frac{\mathcal A^k}{\bar H^{\,p-1}}.
\]
Its valuation at the same point is
$k-(p-1)\operatorname{ord}_{x_0}\bar H$. If the cyclic
extension has order $l$, the power $(p-1)/l$ divides this
integer and $p-1$. Hence
\[
 \frac{p-1}{l}\ \bigm|\ \gcd(k,p-1).
\]
In fact that index equals the greatest common divisor of
$p-1$ and the signed orders of $A_p$ at all points of the
geometric $t$-line. To see the reverse divisibility, let $g$
be this greatest common divisor. Factorization as in Step 4,
using $A_p(0)=1$, writes $A_p=Q^g$ over $\F_p(t)$ with
$Q(0)=1$. Then $(H^{(p-1)/g}Q)^g=1$ and the constant term
forces $H^{(p-1)/g}Q=1$. The field degree therefore divides
$(p-1)/g$. The reverse inclusion of divisors follows because
$A_p$ is a $((p-1)/l)$th power, as above. These arguments
apply over either constant field. In weight one the group is
automatically the full multiplicative group, and in weight two
the square class decides between the two possibilities. A
general classification of reductions of arbitrary D-finite
series would require additional input.

\appendix
\section{A second proof by a nine-state automaton}\label{automata}

This appendix deduces \eqref{binary} directly from $f$ by the method of congruence schemes \cite{RZ,Straub}. It uses neither the block decomposition nor the list \eqref{weights}. We give both the transition formula and its finite orbit, so the algebraic construction can be checked separately from the interpretation of the binary words.

\subsection{The state representation}
Write $R=(f(X)^2-f(X^2))/2$. A state $P=(P_0,\ldots,P_5)$ consists of Laurent polynomials with
\[
 \supp P_j\subset[-j,j]^3,\qquad
 P_j\ \text{taken coefficientwise modulo }2^{6-j}.
\]
Associate to $P$ the residue-valued function
\begin{equation}\label{state}
 S_P(n)=\sum_{j=0}^{\min(5,n)}2^j\binom nj\CT(P_j f^{n-j})\pmod{64}.
\end{equation}
Changing $P_j$ by a multiple of $2^{6-j}$ does not affect this function since $2^j2^{6-j}=64$. The output at an empty suffix is $S_P(0)=\CT P_0$. In particular $P^T=(1,0,\ldots,0)$ represents $T(n)\bmod64$.

\begin{proposition}\label{transitionprop}
For each digit $d\in\{0,1\}$ define polynomials
\begin{equation}\label{trans}
 A_{d,j,k}=
 \sum_{\substack{0\le h\le d,\ a,b,c\ge0\\
 b+2c=j-h,\ a+b+c=k}}
 2^{j-c}\frac{k!}{a!b!c!}\,R^a f^{b+d-h}
 \qquad (0\le j,k\le5).
\end{equation}
The following formula defines a map on states,
\begin{equation}\label{matrix}
 (\Phi_dP)_k
 \equiv\sum_{j=0}^5\Cart_2(P_j A_{d,j,k})\pmod{2^{6-k}}.
\end{equation}
It satisfies $S_{\Phi_dP}(n)=S_P(2n+d)$ modulo $64$ for every $n\ge0$.
\end{proposition}

\begin{proof}
Use a new commuting variable $t$. The binomial theorem gives
\[
 [t^j](f+t)^{2n+d}=\binom{2n+d}{j}f^{2n+d-j}
\]
when $j\le2n+d$, and the coefficient is zero otherwise. The $j$th summand for $S_P(2n+d)$ can thus be written as
\[
 2^j[t^j]\CT\left(P_j(f+t)^d
  \left[f(X^2)+2R+2ft+t^2\right]^n\right),
\]
since $(f+t)^2=f(X^2)+2R+2ft+t^2$. The constant term here is taken only in $X$.

Choose $h$ copies of $t$ from the first factor. Its binomial coefficient is one because $d\le1$. From the bracket choose $a,b,c$ copies of $2R,2ft,t^2$, respectively, and put $k=a+b+c$. The total power of $t$ is $h+b+2c$, so it must equal $j$. There are
\[
 \frac{n!}{(n-k)!a!b!c!}=\binom nk\frac{k!}{a!b!c!}
\]
choices. Including the original $2^j$, the power of two obtained is
$2^{j+a+b}=2^k2^{j-c}$. The inequality $j=h+b+2c\ge c$ implies that terms with $k\ge6$ vanish modulo $64$. The remaining Laurent expression before constant-term extraction is
\[
 P_jR^a f^{b+d-h} f(X^2)^{n-k}.
\]
Apply \eqref{pair} to extract $f(X^2)^{n-k}$. After summing over $j$, the coefficient of $2^k\binom nk$ in the resulting expression has the form $\CT((\Phi_dP)_k f^{n-k})$ with \eqref{trans} and \eqref{matrix}. These are exactly the terms of \eqref{state}.

It remains to check the restrictions on a state. Since $\supp R\subset[-2,2]^3$, each exponent coordinate before extraction has absolute value bounded by
\[
 j+2a+b+d-h=(h+b+2c)+2a+b+d-h=2k+d.
\]
The largest allowable even absolute value is $2k$. Extraction therefore puts the support inside $[-k,k]^3$. Changing $P_j$ by a multiple of $2^{6-j}$ changes a term of \eqref{matrix} by a multiple of $2^{6-j}2^{j-c}=2^{6-c}$. Since $c\le k$, this is divisible by $2^{6-k}$. Hence the transition is well-defined.
\end{proof}

\subsection{Computing and reducing the orbit}
Linearity shows that $P^\Delta=\Phi_0P^T-P^T$ represents $T(2n)-T(n)$. For instance, in \eqref{trans} with $d=j=0$ the only possibilities have $b=c=h=0$ and $a=k$. Thus $P^\Delta_0=0$ and $P^\Delta_k=\Cart_2(R^k)$ for $1\le k\le5$. After reading a word $w=(d_0,\ldots,d_{r-1})$ from the units end, the resulting state represents
\[
 n\longmapsto \Delta_2(2^r n+[w])\pmod{64}.
\]
This follows by induction since appending $d_r$ replaces $n$ by $2n+d_r$. In particular the output at the end of a word is $\Delta_2([w])$.

There are $\sum_{k=0}^5(2k+1)^3=2556$ coordinates, indexed by $(k,v)$ with $v\in[-k,k]^3\cap\Z^3$. For a source coordinate $(j,u)$ and a target $(k,v)$, \eqref{matrix} gives the matrix entry
\begin{equation}\label{entry}
 M_d[(k,v),(j,u)]=[X^{2v-u}]A_{d,j,k}\pmod{2^{6-k}}.
\end{equation}
Indeed, multiplication by the source monomial shifts the exponent $2v-u$ to $2v$ and Cartier extraction maps $2v$ to $v$. To illustrate the calculation, when $k=0$ one has $a=b=c=0$ and $j=h$. This gives
\[
 (\Phi_0P)_0=P_0,\qquad
 (\Phi_1P)_0=4P_0+2\CT P_1\pmod{64},
\]
using the support bounds for $P_0,P_1$. In particular the output after the digit $1$ from the initial state is
$2\CT\Cart_2(R)=2(28-4)/2=24$.

Form the matrices by \eqref{entry}, always using least nonnegative representatives. Their numbers of nonzero entries are $9095$ for digit $0$ and $22\,841$ for digit $1$. To obtain $R\bmod64$, compute its numerator modulo $128$ before dividing by $2$. All remaining polynomial products can be formed modulo $64$ and then reduced to the indicated smaller moduli. A signed $32$-bit integer suffices for each matrix-vector dot product since $2556\cdot63^2<2^{31}$.

The table gives the full orbit. A representative word is written in reading order, $\eps$ denotes the empty word and $s$ is a raw state number. The column headed \emph{Size} counts the nonzero coordinates of its vector. The final column gives the reduced state number. For reproducibility, assign number $0$ to $P^\Delta$. Visit states in order of discovery, taking digit $0$ before digit $1$. Reduce each product $M_dP$ coordinatewise, compare the entire vector with those already numbered, and append it if new.
\begin{center}
\begin{tabular}{rcrrrrr}
\toprule
$s$ & Word & Size & Output & $\Phi_0$ & $\Phi_1$ & Class\\
\midrule
0 & $\eps$ & 268 & 0 & 1 & 2 & 0\\
1 & $0$ & 77 & 0 & 3 & 4 & 1\\
2 & $1$ & 95 & 24 & 5 & 6 & 2\\
3 & $00$ & 0 & 0 & 3 & 3 & 3\\
4 & $01$ & 1 & 32 & 4 & 3 & 4\\
5 & $10$ & 38 & 24 & 7 & 8 & 5\\
6 & $11$ & 6 & 48 & 9 & 4 & 6\\
7 & $100$ & 37 & 24 & 10 & 8 & 5\\
8 & $101$ & 11 & 32 & 4 & 4 & 7\\
9 & $110$ & 1 & 48 & 9 & 3 & 8\\
10 & $1000$ & 29 & 24 & 10 & 8 & 5\\
\bottomrule
\end{tabular}
\end{center}
Both successors of every row are in the table. Induction on the word length therefore covers arbitrarily large indices. Raw states $5,7,10$ all output $24$, go to this same group under $0$, and go to raw state $8$ under $1$. They give identical outputs for every continuation and may be merged. This gives the following nine-state table.
\begin{center}
\begin{tabular}{rrrr}
\toprule
Class & Output & Digit $0$ & Digit $1$\\
\midrule
0&0&1&2\\
1&0&3&4\\
2&24&5&6\\
3&0&3&3\\
4&32&4&3\\
5&24&5&7\\
6&48&8&4\\
7&32&4&4\\
8&48&8&3\\
\bottomrule
\end{tabular}
\end{center}
The table is minimal among deterministic automata with output on all finite words. Indeed, two states with distinct outputs are distinguished by the empty continuation. Within a group of equal outputs, the output after a single digit $1$ distinguishes all states. In the group $0,1,3$ those outputs are $24,32,0$. They are $48,32$ for classes $2,5$, $0,32$ for classes $4,7$ and $32,0$ for classes $6,8$. Thus any realization must distinguish these nine reachable classes.

\subsection{Recovering the exceptional words}
Start in class $0$ and restrict attention to canonical words of positive integers, which end with a $1$. Class $3$ is absorbing with output zero. Once class $4$ has been reached, any subsequent $1$ enters class $3$.
\begin{enumerate}
\item A word beginning with $0$ must next read $1$ to avoid class $3$. This reaches class $4$. Thus $01$, of value $2$, is the only nonzero case among even integers, with output $32$.
\item The words $1$ and $11$ reach classes $2$ and $6$, giving $24$ and $48$. After $11$, a digit $0$ reaches class $8$, where any later $1$ forces zero. A digit $1$ immediately after $11$ gives class $4$. Thus the only longer word with prefix $11$ and nonzero output is $111$, of value $7=1+3\cdot2$.
\item After the prefix $10$, class $5$ loops on $0$. If the second $1$ occurs in position $k\ge2$, the state becomes $7$. The word can stop, giving $1+2^k$, or take one further $1$ immediately, giving $1+3\cdot2^k$. Any zero followed later by a $1$ from class $7$ forces zero, as does any $1$ after class $4$. Both allowed endings output $32$.
\end{enumerate}
The initial output at zero is zero. The listed words prove \eqref{binary} for all indices a second time.

\section{The exceptional primes in Cooper's 2012 conjecture}\label{sec:c51}

Write $s_7(n)=a_n$ as in Section~\ref{sec:obrien} and let
$s_{18}(0)=1$, $s_{18}(1)=6$, with
\begin{multline*}
 (n+1)^3s_{18}(n+1)=(2n+1)(14n^2+14n+6)s_{18}(n)\\
 -n(192n^2-12)s_{18}(n-1)\qquad(n\ge1).
\end{multline*}
These are the two sequences in \cite[Conjecture~5.1]{Cooper12}.
Osburn, Sahu and Straub \cite[Theorems~1.2 and 1.3]{OSS} prove the
assertions for $p\ge5$ and explain the additional small-prime questions
in their introduction. Theorem~\ref{th:obrien} handles $s_7$ at three.
We give the other three defects, including the exact exceptions.

\begin{theorem}\label{th:c51}
For every $n\ge0$,
\begin{align*}
 s_7(2n)-s_7(n)&\equiv12\ind_{\{n=1\}}\pmod{32},\\
 s_{18}(2n)-s_{18}(n)&\equiv16\ind_{\{n=1\}}\pmod{32},\\
 s_{18}(3n)-s_{18}(n)&\equiv18\ind_{\{n=1\}}+9\ind_{\{n=2\}}\pmod{27}.
\end{align*}
Consequently every clause of \cite[Conjecture~5.1]{Cooper12} holds.
\end{theorem}
\begin{proof}
The model for $s_7$ was given in Section~\ref{sec:obrien}. By
\cite[Proposition~3.3]{Gorodetsky}, $s_{18}(n)=\CT g^n$, where
\[
 g=-\frac{(x^2+y^2+z^2-xy-yz-zx-x+y-z)
 (x^2+y^2+z^2+xy+yz-zx+x+y+z)}{xyz}.
\]
All coordinates of an exponent are at least $-1$ and their sum is
at most $1$. Under dilation by $0\le\lambda<1$, any lattice point
has nonnegative coordinates and sum less than one. Thus
Theorem~\ref{thm:finite} applies to both models.

Here are all positive indices $m$ with $c_m\not\equiv0\pmod{p^h}$.
In each row evaluate the defining sum or recurrence through $p^h-1$
over the integers and apply \eqref{triangular} in ascending order.
Equation~\eqref{cost} discards every $m\ge p^h$.
\[
\begin{array}{c|c|l}
 \text{sequence}&p^h&(m,c_m\bmod p^h)\\ \hline
 s_7&2^5&(1,4),(2,12),(3,8),(6,16),(7,16)\\
 s_{18}&2^5&(1,6),(2,16),(3,16)\\
 s_{18}&3^3&(1,6),(3,18),(4,9),(6,9)
\end{array}
\]
For instance, the first row gives $c_2=48-4\equiv12$ and
$c_6\equiv24-24-12\cdot4\equiv16\pmod{32}$.
The script \texttt{check\_cooper51.py} reproduces all three rows.

For $s_{18}$, every positive-index value vanishes modulo $p$ in the
corresponding row by \eqref{split}. Since the positive weights with
$p\mid m$ already contain $p^{h-1}$, only an empty suffix contributes
in \eqref{eq:prefix}. This proves both assertions for $s_{18}$.

For $s_7$ we obtain
\[
 s_7(2n)-s_7(n)\equiv12\ind_{\{n\ {\rm odd}\}}s_7(\lfloor n/2\rfloor)
 +16\ind_{\{n\equiv3\bmod4\}}s_7(\lfloor n/4\rfloor)\pmod{32}.
\]
Modulo eight the only positive weights are $c_1=c_2=4$.
A contributing partition of a positive word must have exactly one
positive block, so it represents a power of two. At $2^j$ for $j\ge1$
there are two choices for that block, of value $1$ or $2$, with
singleton zeros preceding it. Their sum is zero modulo eight.
Thus $s_7(m)\equiv0\pmod8$ for $m\ge2$. In the last display only
$n=1,3$ can contribute. At $3$ the sum $12\cdot4+16$ vanishes
modulo $32$, leaving the stated exception at $1$.
\end{proof}

This completes the one-step argument. For the distinct
higher-power proposals (15)--(18) in \cite{OSS}, see
Section~2\,\cite{P06}. The one-step theorem just proved supplies
initial values for the higher-power argument.

\clearpage
\section{Explicit Euler certificate for the recurrence}\label{certificate}

\subsection{How to read the coefficients}
Each pair of columns in the table gives a triple $u$ and a triple $(a,b,c)$ representing the term $X^u(a+bn+cn^2)$. The first two pairs together specify the $56$ terms of $B_1$. Set $B_2(x,y,z)=B_1(y,x,z)$. For $B_3$, start with the $35$ terms in the last pair and add the term with exponent $(u_2,u_1,u_3)$ whenever $u_1\ne u_2$. There are $21$ such additions and no duplicates. All omitted coefficients vanish.

\begin{center}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rr@{\hspace{5mm}}rr@{\hspace{5mm}}rr@{}}
\toprule
\multicolumn{2}{c}{\(B_1\)}&\multicolumn{2}{c}{\(B_1\) (continued)}&\multicolumn{2}{c}{\(B_3\)}\\
\cmidrule(r){1-2}\cmidrule(lr){3-4}\cmidrule(l){5-6}
\(u\)&\((a,b,c)\)&\(u\)&\((a,b,c)\)&\(u\)&\((a,b,c)\)\\
\midrule
\(-2,-2,0\)&\(-1,-2,-1\)&\(0,-1,1\)&\(203,3,37\)&\(-2,-2,0\)&\(10,28,18\)\\
\(-2,-2,1\)&\(93,71,7\)&\(0,-1,2\)&\(61,-7,36\)&\(-2,-2,1\)&\(200,358,158\)\\
\(-2,-2,2\)&\(94,163,69\)&\(0,0,-2\)&\(0,1,1\)&\(-2,-2,2\)&\(190,330,140\)\\
\(-2,-1,0\)&\(-3,1,15\)&\(0,0,-1\)&\(9,26,1\)&\(-2,-1,0\)&\(-37,-57,-14\)\\
\(-2,-1,1\)&\(45,-77,25\)&\(0,0,0\)&\(68,-70,-30\)&\(-2,-1,1\)&\(109,34,11\)\\
\(-2,-1,2\)&\(48,-15,41\)&\(0,0,1\)&\(25,-12,52\)&\(-2,-1,2\)&\(146,91,25\)\\
\(-2,0,0\)&\(-2,-4,-2\)&\(0,0,2\)&\(12,43,31\)&\(-2,0,0\)&\(-37,-58,-21\)\\
\(-2,0,1\)&\(-68,-96,-25\)&\(0,1,-2\)&\(8,12,4\)&\(-2,0,1\)&\(-101,-173,-72\)\\
\(-2,0,2\)&\(-66,-119,-53\)&\(0,1,-1\)&\(37,40,-9\)&\(-2,0,2\)&\(-64,-115,-51\)\\
\(-1,-2,0\)&\(-9,-29,-20\)&\(0,1,0\)&\(-63,56,-3\)&\(-1,-1,-1\)&\(8,10,-8\)\\
\(-1,-2,1\)&\(84,60,-40\)&\(0,1,1\)&\(7,4,-21\)&\(-1,-1,0\)&\(128,138,40\)\\
\(-1,-2,2\)&\(123,172,49\)&\(0,2,-2\)&\(7,11,4\)&\(-1,-1,1\)&\(584,384,128\)\\
\(-1,-1,-1\)&\(-1,-8,-12\)&\(0,2,-1\)&\(13,16,6\)&\(-1,-1,2\)&\(104,12,80\)\\
\(-1,-1,0\)&\(80,-49,-55\)&\(0,2,0\)&\(1,1,0\)&\(-1,0,-1\)&\(-34,-32,-28\)\\
\(-1,-1,1\)&\(347,109,52\)&\(1,-1,-1\)&\(-1,0,0\)&\(-1,0,0\)&\(-34,-109,-78\)\\
\(-1,-1,2\)&\(109,-22,77\)&\(1,-1,1\)&\(31,-5,10\)&\(-1,0,1\)&\(-116,-170,-15\)\\
\(-1,0,-1\)&\(5,24,1\)&\(1,0,-2\)&\(-2,-1,1\)&\(-1,0,2\)&\(-62,-33,35\)\\
\(-1,0,0\)&\(27,-59,-48\)&\(1,0,0\)&\(48,0,0\)&\(-1,1,-1\)&\(-32,-17,-10\)\\
\(-1,0,1\)&\(-168,-173,-8\)&\(1,0,1\)&\(14,45,10\)&\(-1,1,0\)&\(-128,-63,-30\)\\
\(-1,0,2\)&\(-54,-76,-22\)&\(1,1,-2\)&\(8,12,4\)&\(-1,1,1\)&\(-96,-46,-20\)\\
\(-1,1,-1\)&\(5,25,-4\)&\(1,1,-1\)&\(22,8,-6\)&\(0,0,-2\)&\(-2,-4,-2\)\\
\(-1,1,0\)&\(-81,35,-18\)&\(1,1,0\)&\(16,12,4\)&\(0,0,-1\)&\(-80,0,0\)\\
\(-1,1,1\)&\(-91,-21,-46\)&\(1,2,-2\)&\(8,13,5\)&\(0,0,0\)&\(-32,0,0\)\\
\(0,-2,0\)&\(-8,-27,-19\)&\(1,2,-1\)&\(8,13,5\)&\(0,0,1\)&\(-132,58,122\)\\
\(0,-2,1\)&\(-9,-11,-47\)&\(2,0,-2\)&\(-2,-2,0\)&\(0,0,2\)&\(2,4,2\)\\
\(0,-2,2\)&\(29,9,-20\)&\(2,0,0\)&\(2,4,2\)&\(0,1,-2\)&\(-6,-8,-3\)\\
\(0,-1,-1\)&\(-2,-8,-12\)&\(2,1,-1\)&\(3,0,0\)&\(0,1,-1\)&\(-48,0,0\)\\
\(0,-1,0\)&\(69,-86,-70\)&\(2,2,-2\)&\(1,2,1\)&\(0,1,0\)&\(-107,0,0\)\\
&&&&\(0,1,1\)&\(-4,-8,-25\)\\
&&&&\(0,2,-2\)&\(-4,-6,-2\)\\
&&&&\(0,2,-1\)&\(-10,-16,-6\)\\
&&&&\(0,2,0\)&\(-6,-10,-4\)\\
&&&&\(1,1,-2\)&\(-8,0,0\)\\
&&&&\(1,1,0\)&\(2,0,0\)\\
&&&&\(1,2,-2\)&\(-3,0,0\)\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Construction and verification}
The certificate may be sought by linear algebra. In the ansatz $b_{i,u}(n)=a_{i,u}+b_{i,u}n+c_{i,u}n^2$ one may initially allow every $u\in[-2,2]^3\cap\Z^3$. Impose the two symmetries just described, substitute into \eqref{check} and equate the coefficients of $n^0,n^1,n^2,n^3$ with those in $2[X^w]H_n$ for each $w$. This is a linear system over $\mathbb Q$. To verify the displayed solution it suffices to multiply the polynomials, independently of how that linear system is solved.

For example, at $w=(-3,-3,0)$, the only contributing pair in the table is $u=(-2,-2,0)$ and $v=(-1,-1,0)$. For $i=1,2$ the entry of $B_i$ is $-(1+n)^2$ and the factor $u_i+(n-1)v_i$ is $-(1+n)$. The third factor is zero. The result $2(1+n)^3$ agrees with \eqref{H}, since $[X^w]f^3=1$ and all lower powers have coefficient zero there.

For completeness the following finite comparison specifies the check at every exponent. Initialize $F_0(0)=1$ and $F_0(w)=0$ for $w\ne0$. Compute
\[
 F_{j+1}(w)=\sum_{v\in\supp f} a_v F_j(w-v),\qquad 0\le j<3.
\]
Thus $F_j(w)=[X^w]f^j$. For each $n=0,1,2,3$ initialize the $343$ entries
\begin{align*}
 D_n(w)={}&-2(n+1)^3F_3(w)+4(2n+1)(5n^2+5n+2)F_2(w)\\
 &-16n(7n^2+1)F_1(w)+44n(2n-1)(n-1)F_0(w).
\end{align*}
For each $i$, each term $u$ of $B_i$ and each $v$ of $f$, add
\[
 a_v b_{i,u}(n)\big(u_i+(n-1)v_i\big)
 \quad\text{to the entry }D_n(u+v).
\]
The following are the results of this integer calculation. The middle column records the coefficient at zero on the right side of \eqref{tel} before the subtraction of $2H_n$.
\begin{center}
\begin{tabular}{rrr}
\toprule
$n$ & Constant coefficient & $\sum_w |D_n(w)|$\\
\midrule
0&312&0\\
1&768&0\\
2&0&0\\
3&$-3336$&0\\
\bottomrule
\end{tabular}
\end{center}
Each zero in the last column forces equality in all $343$ entries. Polynomial interpolation of degree at most three, as in Proposition~\ref{ct}, proves \eqref{tel}.

\section{Reproduction and scope of the calculations}\label{repro}

Run the following commands in the accompanying \texttt{reproducibility} directory with Python 3.10 or later, with assertions enabled. The first three require only the standard library. The last uses NumPy and SciPy.
\begin{center}
\begin{minipage}{.8\linewidth}
\small
\begin{verbatim}
python -B verify_identity.py
python -B analysis.py
python -B analysis.py --sweep
python -B cooper64.py
\end{verbatim}
\end{minipage}
\end{center}

\subsection{Certificate and congruences}
The first command checks \eqref{tel} from the $250$ nonzero scalar coefficients listed in \texttt{identity\_certificate.json} before applying the two symmetries. A record $(u,i,k,a,b)$ represents $2a/b$ at $X^u n^k$ in $B_{i+1}$, with $i=0$ or $2$. The denominator $b$ is $1$ or $2$. This convention accounts for the factor $2$ on the left of \eqref{tel}.

The second command also computes the weights in \eqref{weights}, checks the three branches of \eqref{ternrule} and compares the conclusions at $p=2,3,5$ with the integral recurrence for $1\le n\le1000$. It reproduces all $26$ counts of \cite[Table~9]{Cooper} using \eqref{linear}, and it checks the $737$ primes up to $5581$. The comparisons in a finite interval test the implementation. Equations~\eqref{first} and~\eqref{binary} for unrestricted indices follow, respectively, from the Cartier identity and the divisibility of all longer blocks together with the finite list \eqref{weights}.

\subsection{Enumeration of primes}
The third command extends the enumeration to $100\,000$. The three columns of \texttt{primes.tsv} are $p$, the least residue of $T(p)$ modulo $p^3$, and the least residue of $q_p$ modulo $p$. Recomputing the entire table checks all $9592$ primes. The modular calculation in the proof of Theorem~\ref{main1} separately reproduces the three rows with $q_p=0$. The upper limit of this search enters only the assertion about primes in that finite interval.

\subsection{Automaton}
The last command forms the two sparse matrices from \eqref{matrix}, explores their orbit and verifies the reduced transition table. As an additional check it takes the product with an automaton for the exceptional words in \eqref{binary} and checks the nonzero-output condition at every reachable pair. It also compares all residues with the recurrence for $0\le n\le512$. The proof for arbitrary $n$ is the closure of the orbit and the analysis of its words in Appendix~\ref{automata}. The reference calculations used integer arithmetic on a CPU.

\subsection{An independent check of the typeset data}
The optional command \texttt{python -B P4\_check\_article.py} reads the archived parent \LaTeX{} file in its original directory layout. It reconstructs the Euler certificate from the printed table, verifies the prime residues, recomputes the binary weights and checks the ternary digit formula. It also regenerates the raw orbit by multiplying Laurent polynomials directly in \eqref{matrix}, without constructing the sparse matrices. It compares the result with both transition tables and checks the distinguishing outputs. This check needs only the Python standard library and depends on the archived filename and table layout. It does not parse this reorganized edition.

\subsection{The other periods}
The files \texttt{check\_level7.py} and \texttt{check\_ram11.py}
verify the finite weight-one tables. The file \texttt{obrien7.py} verifies the 53 Fourier comparisons needed at the ramified prime seven.
For level eleven, \texttt{ramified11.py} uses \texttt{python-flint}
version 0.9.0 to check both finite coefficient lists of
Theorem~\ref{th:rameleven}. The separate
\texttt{weight\_one.py} tests the eta expansions, trace identities
and higher congruences on finite ranges. The program
\texttt{weight\_one\_extra.py} tests \eqref{eq:composition} and
the three displayed corrections in Theorem~\ref{th:aq7}, as well as four
rational instances of the parameterized Clausen identity.
The program \texttt{level23.py} uses SymPy to check both sextic
identities and their discriminants at level~23.
The file \texttt{levels14\_15.py} checks the Euler identities against
the two supplied integer arrays. It verifies the separating inequalities,
the prime residues, and all block weights used for levels 14 and 15.
The file \texttt{level24.py} checks the cubic-lattice period against
its recurrence and verifies the finite binary calculation and prime
residues. Both require only Python's standard library. The separate
\texttt{verify\_table8.py} uses SymPy to check the algebraic substitutions
and Dedekind sums in Section~\ref{sec:asymptotics}.

\clearpage
\subsection{The additional structural computations}
\begingroup\raggedright
Run the scripts in the adjacent \texttt{new\_checks} directory
with assertions enabled. The accompanying README identifies package
versions, reference outputs and the scope of each calculation.

The symbolic check in \texttt{obrien\_fixed.py} verifies the cubic
discriminant, the two change-of-variable identities, the coefficient
$E$ and the polynomial differential certificate of
Theorem~\ref{th:fixedOB}. It compares the finite binomial formula
with the recurrence through index seventy and checks the convolution
against the independent weight-two sum over the same range.

The computations in \texttt{squareclasses.py} verify the modular
rational functions and the character signs. The examples in
\texttt{translate.py} check the weight-one translation formulas
in finite ranges.
\par\endgroup

\section{Joint residue laws for several levels at all heights}\label{sec:jointdigits}

The count in Corollary~\ref{count} discards the value of each nonzero
defect. We retain that value, allow the same index in several
sequences, and keep all the heights together. The arithmetic inputs
are the Lucas factorization and the leading digit formula. We give
the elementary finite group calculation because two correlations
survive passage to long strings. All levels use the same units
digit, and all heights of a given level use the same residue.

\subsection{A simultaneous digit calculation}
Fix a prime $p$ and a nonempty finite family $B^{(i)}$ of integral
sequences with $B^{(i)}_0=1$. Suppose that for $0\le d<p$,
\[
 B^{(i)}_{pn+d}\equiv B^{(i)}_n B^{(i)}_d\pmod p .
\]
For $s\ge0$ and $p\nmid m$, assume the quotient on the left below is
integral and satisfies, in $\F_p$,
\begin{equation}\label{eq:jointdigitinput}
 D_{i,s}(m):=\frac{B^{(i)}_{p^{s+1}m}-B^{(i)}_{p^sm}}{p^{s+1}}
 \bmod p = c_{i,s}m B^{(i)}_{m-1}.
\end{equation}
Zero constants are allowed. For odd $p$ in Theorem~\ref{intro:all}
take
\[
 c_{i,s}=\big((B^{(i)}_p-B^{(i)}_1)/p\bmod p\big)
               (B^{(i)}_{p-1}\bmod p)^s
 \qquad(0^0=1).
\]
Indeed division of that theorem's congruence by $p^{s+1}$ leaves
modulus $p$. To see the Lucas hypothesis directly, let $P$ denote
the Newton polytope. If $0\notin P$, every positive moment is zero.
Otherwise for $0<d<p$ a nonzero lattice point of $(d/p)P$ would
lie strictly between zero and some point of $P$, contrary to the
vertex condition. Thus extraction at multiples of $p$ from $g^d$
retains just its constant, as in \eqref{Lucas}. For $d=0$ the
polynomial is one.

Put $b(n)=(B^{(i)}_n\bmod p)_i$ with coordinatewise multiplication,
and define
\[
 S=\{0\le d<p:\text{all entries of }b(d)\text{ are units}\},
 \quad E=S\setminus\{p-1\},\quad a=|S|,\quad e=|E|.
\]
Let $H$ be the subgroup generated by $b(d)$ for $d\in S$ in the
product of the multiplicative groups. In particular $0\in E$ and
$b(0)=1_H$. For each complex character $\chi$ of $H$ set
\[
 \lambda_\chi=a^{-1}\sum_{d\in S}\chi(b(d)),\qquad
 \rho=\max_{\chi\ne1}|\lambda_\chi|
\]
with empty maximum zero.

\begin{theorem}[Joint law and arbitrary upper limits]\label{th:jointdigits}
Choose $m$ uniformly in $[1,p^L]$ for $L\ge1$, conditional on
$p\nmid m$ and all entries of $b(m-1)$ being nonzero. There are
$e a^{L-1}$ admissible indices. For $d\in E$ and $h\in H$,
\begin{equation}\label{eq:jointdigitlaw}
 \Pr(m-1\equiv d\bmod p,\ b(m-1)=h)
 =\frac{1}{e|H|}\sum_{\chi\in\widehat H}
       \chi(b(d)h^{-1})\lambda_\chi^{L-1}.
\end{equation}
On this event the entire array of defects equals
$((d+1)c_{i,s}h_i)_{i,s}$. The total variation distance from the
law obtained by taking $d$ and $h$ independently uniform on $E$
and $H$ and using this same formula for the array is at most
$(|H|-1)\rho^{L-1}/2$, with $\rho<1$.

For a uniform index up to any integer $X$ with the same conditioning
the same limit holds. If $a>1$ and $k=\lfloor\log_p(X/p)\rfloor\ge0$,
the error in total variation is
\[
 O_{p,H}\big((k+1)\max(a^{-1},\rho)^k\big).
\]
If $a=1$, the only admissible index is one.
\end{theorem}

\begin{proof}
Write $m-1=d+pu$. The units digit of $m$ is $d+1$ modulo $p$.
The product formula gives $b(m-1)=b(d)b(u)$, so precisely the
$e$ choices of $d$ and the $a$ choices at each of the other $L-1$
positions are allowed. For fixed $d$ these other positions are
independent and uniform on $S$. Consequently
\[
 {\mathbb E}(\chi(b(m-1)h^{-1})\mid d)
       =\chi(b(d)h^{-1})\prod_{j=1}^{L-1}
            \left(a^{-1}\sum_{r\in S}\chi(b(r))\right).
\]
Orthogonality gives $|H|^{-1}\sum_\chi\chi(x)=\ind_{\{x=1_H\}}$.
Indeed decomposition into cyclic groups reduces the sum to a
product of geometric sums. Averaging this identity proves
\eqref{eq:jointdigitlaw}. Equality in $|\lambda_\chi|\le1$ requires
all summands to agree, hence to equal one by the digit zero.
They generate the character values on $H$, forcing $\chi=1$.
Subtract the trivial character term, sum the absolute errors
over all $e|H|$ pairs and divide by two. Equation~\eqref{eq:jointdigitinput}
is deterministic given the pair, so retaining every height adds
no error.

For the assertion about $X$, put $M=\lfloor X/p\rfloor$. All
$d\in E$ allow $0\le u<M$, and some also allow $u=M$. This last
choice adds at most $e$ indices to at least $ea^k$, since the
first $p^k$ integers contain $a^k$ permitted words. On $[0,M)$
split the words according to the first digit from the left
where they fall below the expansion of $M$. When $j$ positions
remain free, there are at most $p-1$ such prefixes. A forbidden
prefix contributes zero. Each permitted prefix gives a factor
of absolute value one times $(a\lambda_\chi)^j$ in the character
sum. For nontrivial $\chi$ the sum is bounded in absolute value by
\[
 (p-1)\sum_{j=0}^k(a\rho)^j
 \le (p-1)(k+1)\max(1,a\rho)^k .
\]
Divide by at least $a^k$ and apply orthogonality as before. Restoring
the possible final words costs at most $a^{-k}$ in total variation.
For $a=1$ only the all-zero word remains.
\end{proof}

\begin{corollary}[Cosets and simultaneous vanishing]\label{cor:jointcosets}
Keep a set of coordinates $i$ and choose one height $s_i$ in each
with $c_{i,s_i}\ne0$. Write $H'$ for the projection of $H$ on these
coordinates. The limiting conditional distribution of their defects
is the average over $d\in E$ of uniform measures on
\[
 ((d+1)c_{i,s_i})_i H' .
\]
It is uniform on the full product of the selected multiplicative
groups exactly when every coset of $H'$ occurs equally often,
including cosets with zero occurrences. At an odd prime in
Theorem~\ref{intro:all}, a level with nonzero initial defect on
a given word either vanishes at every positive height or has
exact period $\operatorname{ord}_{\F_p^\times}(B^{(i)}_{p-1})$
in the normalized digits, according as $B^{(i)}_{p-1}$ vanishes
or is nonzero modulo $p$.
\end{corollary}

\begin{proof}
Each fibre of the projection has the size of its kernel. Uniform
measure therefore projects to uniform measure, and multiplication
by the fixed vector for $d$ translates its support. Each point in
a coset occurring $r$ times has probability $r/(e|H'|)$, proving
the criterion. Finally the successive digits multiply by
$B^{(i)}_{p-1}$ at each step. Starting from a nonzero value, a
return after $j>0$ steps is equivalent to the $j$th power of
that multiplier being one.
\end{proof}

For an exact count allowing zero coordinates, fix prescribed nonzero
values on positions $J$ of $b(m-1)$ and require zeros on its
complement $K$. Sum over $R\subseteq K$ with sign $(-1)^{|R|}$.
In each term use the theorem for $J\cup R$, sum out the unspecified
entries on $R$ and multiply by the corresponding number of
admissible indices. For the empty family take all $p$ digits.
This is the expansion of $\prod_{i\in K}(1-\ind_{\{b_i(m-1)\ne0\}})$.
Keeping $d$ at every step recovers all defect arrays, even if a
coefficient $c_{i,s}$ is zero.

\begin{example}[Levels eleven and twenty-four]\label{ex:jointdigits}
At $p=7$ the recurrences \eqref{rec} and \eqref{eq:level24rec}
give the following joint unit digits.
\[
\begin{array}{c|rrrrr}
 d&0&1&3&4&5\\\hline
 T(d)\bmod7&1&4&2&1&6\\
 U_d\bmod7&1&2&2&5&5
\end{array}
\]
The digits $2,6$ are excluded by $T$. The vector $(1,5)$ generates
the second factor since $5^2=4$ and $5^3=-1$ modulo seven.
The first projection contains $2$ and $-1$, of orders three and two.
Thus $H=(\F_7^\times)^2$. The initial coefficients are $3,4$ by
the same recurrences. Among the $5^L$ indices where both first
defects are nonzero, each of the $36$ ordered pairs therefore
has limiting frequency $1/36$. In contrast, the level-eleven digit
at every positive height is zero because $T(6)\equiv0\bmod7$.
The script \texttt{joint\_cooper.py} checks the first-height counts
by integer recurrence and independent digit convolution for
$p=3,5,7$ through $L=3$ and $p=11,13,17,19$ through $L=2$.
\end{example}

\section*{Code and reproducibility}

The version-specific computational supplement, including all twelve
English manuscripts (PDF and LaTeX source), executable scripts, input
data and recorded outputs, is archived on Zenodo at
\doi{10.5281/zenodo.25705791}. The complete source-to-file correspondence for this
article is listed under \texttt{P05} in
\texttt{ScriptMap.csv}. Extract the earlier computational programs from
\path{Archive/Five_Papers_R14_Programs_EN.zip} and enter
\path{IV_Frobenius_Defects_EN}.
Selected files in that directory are
\path{additions/P4_check_article.py},
\path{reproducibility/cooper64.py},
\path{new_checks/squareclasses.py}.
Additional entry points are \path{Verification/joint_cooper.py}.
Run with assertions enabled, following the corresponding README files.
The recorded computations have the ranges and roles specified in the
text. They do not certify every proof or settle unrestricted conjectures.

Appendix~\ref{repro} describes the recurrence certificate, digit tables,
modular identities and finite prime enumeration. The archived
level-eleven computations use exact integer arithmetic. The program
\texttt{joint\_cooper.py} compares direct counts with the joint
distribution at seven primes. The first-order equivalence and
the unrestricted digit formulas have separate algebraic proofs.

For the earlier scripts, unpack the R14 archive and start in
\texttt{IV\_Frobenius\_Defects\_EN}. See \texttt{reproducibility}, \texttt{additions}, \texttt{new\_checks} and \texttt{current\_checks}.

\section*{Provenance}
This manuscript is part of a series on periods, congruences and
arithmetic obstructions. OpenAI ChatGPT and Codex assisted with
mathematical drafting, literature comparisons, computational
checks and the reorganization of the proofs. The accompanying
review records which checks were performed. No formal verification
or independent review of every proof is claimed.


\begin{thebibliography}{99}\raggedright

\bibitem{Cooper} S. Cooper,
\emph{Ap\'ery-like sequences defined by four-term recurrence relations},
Contemp. Math. \textbf{818} (2025), 137--179.
\doi{10.1090/conm/818/16373}.
Numbering follows \arxiv{2302.00757}, pp.~34--42.

\bibitem{OB} L. A. O'Brien,
\emph{Modular forms and two new integer sequences at level 7},
MSc thesis, Massey University, Albany, 2016, Chapters~7--10.
\href{https://mro.massey.ac.nz/items/ad1bd663-2b56-4eed-ad1a-f130bb7fe757}{Massey Research Online}.

\bibitem{BTY} F. Beukers, W.-L. Tsai and D. Ye,
\emph{Lucas congruences using modular forms},
Bull. Lond. Math. Soc. \textbf{57} (2025), 69--78.
\doi{10.1112/blms.13182}.

\bibitem{OSS} R. Osburn, B. Sahu and A. Straub,
\emph{Supercongruences for sporadic sequences},
Proc. Edinburgh Math. Soc. (2) \textbf{59} (2016), 503--518.
\doi{10.1017/S0013091515000255}. See also \arxiv{1312.2195}.

\bibitem{CFVZ} X. Caruso, F. F\"urnsinn, D. Vargas-Montoya and W. Zudilin,
\emph{Galois groups of Ap\'ery-like series modulo primes},
Bull. Aust. Math. Soc. \textbf{114} (2026), 65--78.
\doi{10.1017/S0004972725100932}.

\bibitem{Cooper12} S. Cooper,
\emph{Sporadic sequences, modular forms and new series for $1/\pi$},
Ramanujan J. \textbf{29} (2012), 163--183.
\doi{10.1007/s11139-011-9357-3}.

\bibitem{Bajaj} \texttt{rbajaj5},
\emph{Cooper's level-11 rare-prime supercongruence},
\href{https://github.com/rbajaj5/a183068-supercongruence/blob/main/related-results/CooperLevel11RarePrimes.md}{GitHub research note, \texttt{a183068-supercongruence}}, 26 July 2026.

\bibitem{Przy} V. Przyjalkowski,
\emph{On Landau--Ginzburg models for Fano varieties},
Commun. Number Theory Phys. \textbf{1} (2007), 713--728.
\doi{10.4310/CNTP.2007.v1.n4.a4}. \arxiv{0707.3758}.

\bibitem{Fei} J. Fei,
\emph{Mahler measure of 3D Landau--Ginzburg potentials},
Forum Math. \textbf{33} (2021), no.~5, 1369--1401.
\doi{10.1515/forum-2020-0339}.

\bibitem{Campbell} J. M. Campbell,
\emph{On a problem on Ramanujan--Sato series of level 11},
preprint (2026). \arxiv{2610.00551}.

\bibitem{MV} A. Mellit and M. Vlasenko,
\emph{Dwork's congruences for the constant terms of powers of a Laurent polynomial},
Int. J. Number Theory \textbf{12} (2016), 313--321.
\doi{10.1142/S1793042116500184}. \arxiv{1306.5811}.

\bibitem{RZ} E. Rowland and D. Zeilberger,
\emph{A case study in meta-automation: automatic generation of congruence automata for combinatorial sequences},
J. Difference Equ. Appl. \textbf{20} (2014), 973--988.
\doi{10.1080/10236198.2013.876422}. \arxiv{1311.4776}.

\bibitem{Straub} A. Straub,
\emph{On congruence schemes for constant terms and their applications},
Res. Number Theory \textbf{8} (2022), no.~3, paper 42.
\doi{10.1007/s40993-022-00337-6}. \arxiv{2205.09902}.

\bibitem{PMGL15} S. Pineda Montoya,
\emph{Higher Gessel--Lucas congruences and logarithmic columns for the fifteen sporadic Ap\'ery-like sequences},
preprint (2026). \arxiv{2612.16252}.

\bibitem{PMAT15} S. Pineda Montoya,
\emph{Analytic transfer matrices for the fifteen sporadic Ap\'ery-like sequences},
\href{https://hexagonmath.org/2612.08735v1}{HexagonMath 2612.08735v1} (2026).

\bibitem{PMDV15} S. Pineda Montoya,
\emph{Digital valuation laws and ramified limits of Ap\'ery-like sequences},
\href{https://hexagonmath.org/2612.08745v1}{HexagonMath 2612.08745v1} (2026).

\bibitem{CCS} H.~H. Chan, S. Cooper and F. Sica,
\emph{Congruences satisfied by Ap\'ery-like numbers},
Int. J. Number Theory \textbf{6} (2010), 89--97.
\doi{10.1142/S1793042110002879}.

\bibitem{DSmod} F. Diamond and J. Shurman,
\emph{A First Course in Modular Forms}, Graduate Texts in Mathematics
\textbf{228}, Springer, 2005.

\bibitem{SturmW} J. Sturm,
\emph{On the congruence of modular forms}, in
\emph{Number Theory (New York, 1984--1985)},
Lecture Notes in Math. \textbf{1240}, Springer, 1987, 275--280.
\doi{10.1007/BFb0072985}.

\bibitem{OS23} R. Osburn and B. Sahu,
\emph{Congruences via modular forms},
Proc. Amer. Math. Soc. \textbf{139} (2011), 2375--2381.
\doi{10.1090/S0002-9939-2010-10771-2}.

\bibitem{FStransfer} P. Flajolet and R. Sedgewick,
\emph{Analytic Combinatorics},
Cambridge University Press, Cambridge, 2009.

\bibitem{ApostolEta} T. M. Apostol,
\emph{Modular Functions and Dirichlet Series in Number Theory},
second edition, Graduate Texts in Mathematics \textbf{41},
Springer, New York, 1990.

\bibitem{MSdigits} A. Malik and A. Straub,
\emph{Divisibility properties of sporadic Ap\'ery-like numbers},
Res. Number Theory \textbf{2} (2016), article 5. \arxiv{1508.00297}.

\bibitem{HSY17} T. Huber, D. Schultz and D. Ye,
\emph{Level 17 Ramanujan--Sato series},
Ramanujan J. \textbf{52} (2020), 303--322.

\bibitem{HSY20} T. Huber, D. Schultz and D. Ye,
\emph{Series for $1/\pi$ of level 20},
J. Number Theory \textbf{188} (2018), 121--136.
\doi{10.1016/j.jnt.2017.12.010}.

\bibitem{KatzMod} N. M. Katz,
\emph{$p$-adic properties of modular schemes and modular forms},
in \emph{Modular Functions of One Variable III},
Lecture Notes in Math. \textbf{350}, Springer, 1973, 69--190.

\bibitem{Gorodetsky} O. Gorodetsky,
\emph{New representations for all sporadic Ap\'ery-like sequences, with applications to congruences},
Exp. Math. \textbf{32} (2023), 641--656. \doi{10.1080/10586458.2021.1982080}. \arxiv{2102.11839}.

\bibitem{P06} S.~Pineda Montoya, \emph{Uniform limits and finite tests for prime-power differences of binomial sums}, companion manuscript (2026).

\end{thebibliography}
\end{document}